\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=24mm,top=24mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,array,xcolor}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\definecolor{ink}{HTML}{154F5D}
\usepackage[unicode,colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Meng (contributor)},
 pdftitle={Stability and optimal transient growth of pipe Poiseuille flow},
 pdfsubject={Axial fluctuations, the induced mean flow and departure from the laminar profile},
 pdfkeywords={Navier-Stokes equations, pipe flow, enhanced dissipation, lift-up effect}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\n}[1]{\left\|#1\right\|}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Om}{\Omega}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}
\newcommand{\nn}{P_{\ne}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Up}{U_P}
\newcommand{\CM}{\textup{\cite{CMWZ}}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[1]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\pr}{\mathbb P}
\newcommand{\St}{\mathcal A}
\newcommand{\Ht}{\mathcal L}
\newcommand{\Opipe}{\mathcal O}
\newcommand{\id}{\operatorname{id}}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}

\newcommand{\Dr}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}
\newcommand{\cC}{\mathcal C}
\newcommand{\cV}{\mathcal V}
\newcommand{\wt}[1]{|#1|_w}
\newcommand{\rh}[1]{|#1|_\rho}
\newcommand{\co}[1]{\cC(#1)}

\newcommand{\D}{\mathrm D}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\trc}{\mathfrak t}
\makeatletter
\newcommand{\shortcontents}{%
  \begingroup
  \small
  \renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.4em}}
  \tableofcontents
  \endgroup}
\makeatother
\newcommand{\HH}{\mathfrak H}

\newcommand{\ZZ}{\mathfrak Z}
\newcommand{\LL}{\mathcal G_{\mathrm{flat}}}
\newcommand{\OO}{\mathcal O}

\newcommand{\Vb}{v^b}
\title{\vspace{-1.7em}Stability and optimal transient growth\\of pipe Poiseuille flow}
\author{Wentao Meng \\ {\small Contributor \quad \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Consider pipe Poiseuille flow at viscosity $\nu$ with fixed axial period,
prescribed pressure gradient and no slip. We prove global stability for
$H^2$ perturbations whose axial mean has norm at most $c\nu$ and whose
fluctuation has norm at most $c\nu^{7/8}$. There is no logarithmic factor
or frequency restriction. The argument uses the linear estimates of
Chen, Masmoudi, Wei and Zhang, a first-order identity for the radial
Bessel operator, and a decomposition of the mean and the coordinate
map into two parts with different time scales. For zero initial mean
and radius $d\le c\nu^{7/8}$, the greatest $L^2$ departure of the mean
over all time is $(C_*+o(1))d^2\nu^{-4/3}$. We identify $C_*>0$ by an
inviscid scattering problem and prove attainment in one axial frequency
pair. On subspaces of waves supported in an interior annulus with fixed
finite spectra, we derive a nonlinear disk limit at size $\nu^{2/3}$.
It gives order-one departure for a fixed direction and a sharp exponent
on the indicated subspaces. For general data of zero initial mean the
threshold exponent remains in $[2/3,7/8]$. When an initial mean is allowed,
every optimizer on a sufficiently small $H^2$ ball of radius $d\nu$
is axially independent.
\end{abstract}

\noindent\textit{2020 Mathematics Subject Classification.}
Primary 35Q30, 76E05. Secondary 35B35, 76D05.\\
\textit{Keywords.} Pipe Poiseuille flow, transition threshold, enhanced
dissipation, Reynolds stress, lift-up effect, optimal perturbations.

\shortcontents
\clearpage
\section{Introduction}
A transverse current of size $\nu$ can move a particle across a pipe
in one viscous time. Since the axial speed of the laminar flow varies
by one across the section, this transport can change the axial velocity
by an amount independent of $\nu$. What happens when the initial
velocity perturbation has zero average along the pipe? Then the current
has to be generated by the fluctuations themselves.

There are two time scales in this question. In an annulus away from
the axis, shear creates radial frequencies of order $t$ and the
fluctuations are damped on the scale $\nu^{-1/3}$. The axial average
of a wave times its conjugate loses the rapid phase. Integrating this
stress in time gives an impulse of order $d^2\nu^{-1/3}$ for a wave
of amplitude $d$. Transport by the resulting mean on the scale
$\nu^{-1}$ suggests an axial velocity change of order $d^2\nu^{-4/3}$.
At the axis the shear vanishes, and nonzero modes may live for a time
of order $\nu^{-1/2}$. One issue is whether the longer time can
produce a larger effect. We will obtain the annular prediction uniformly
on a full $H^2$ ball, including data concentrating near the axis.

\subsection{Setting and results}
Let $D$ be the unit disk and $\T_{L_z}=\R/(L_z\mathbb Z)$.
Write $(y,z)\in\Opipe=D\times\T_{L_z}$, with fixed axial period $L_z>0$.
Consider
\[
 u_t+u\cdot\nabla u-\nu\Delta u+\nabla p=4\nu e_3,\qquad
 \dv u=0,\qquad u|_{\partial D}=0
\]
with periodic pressure. Set $W=1-|y|^2$, $\Up=W e_3$ and $u(0)=\Up+h_0$.
The operator $P_0$ averages the entire vector along the pipe, $\nn=1-P_0$.
We use the full-period $H^2$ norm with all ordered derivatives.
Write $\delta_a=\n{P_0 h_0}_{H^2}$, $\delta_n=\n{\nn h_0}_{H^2}$, and
let $u^a$ start with $\Up+P_0h_0$ alone. All velocity departures
in the theorem statements use the full pipe $L^2$ norm unless a
disk norm is explicitly indicated. In particular a mean is extended
constantly in $z$ for this purpose.

\begin{theorem}\label{main}
There are $c,C,b_0,\nu_0>0$ depending only on the period such that, for
solenoidal $h_0\in H^2\cap H^1_0$, the conditions
\begin{equation}\label{size}
 0<\nu\le\nu_0,\qquad \delta_a\le c\nu,\qquad \delta_n\le c\nu^{7/8}
\end{equation}
give a unique global strong solution. It returns to $\Up$ in $L^2$ at fixed $\nu$ and
\begin{equation}\label{comparison}
 \n{\nn u(t)}_2\le C e^{-b_0\sqrt\nu t}\delta_n,\qquad
 \sup_{t\ge0}\n{P_0u(t)-u^a(t)}_2\le C\nu^{-4/3}\delta_n^2 .
\end{equation}
In particular, for $P_0h_0=0$ and $\delta_n\le c\nu^{7/8}$ the departure from the
fixed parabola is $O(\nu^{5/12})$ uniformly in the data and time.
\end{theorem}

Here $H^1_0$ imposes the lateral trace, and a strong solution has the
usual local-in-time regularity $C H^2\cap L^2 H^3$, with a time derivative
in $L^2 H^1$. We take the pressure modulo functions of time. For disk
fields in the proofs $\|\cdot\|_p$ denotes the $L^p(D)$ norm.
Our initial norm is
\[
 \n{h_0}_{H^2}^2=\int_{\Opipe}
 (|h_0|^2+|\nabla h_0|^2+|\nabla^2h_0|^2)\,\dd y\,\dd z,
\]
including both orders of each mixed derivative. The constants in
the paper may depend on $L_z$, which stays fixed as $\nu\downarrow0$.
There are no conditions in Theorem~\ref{main} on the initial radial
velocity, support or spectrum. The radius in \eqref{size} includes the
endpoint with a constant independent of viscosity.

\begin{theorem}[Optimal response at zero initial mean]\label{sharp}
For $0<\delta\le c\nu^{7/8}$ take suprema over the solenoidal no-slip
data with $P_0h_0=0$, $\n{h_0}_{H^2}\le\delta$, and over $t\ge0$.
Uniformly as $\nu\downarrow0$,
\begin{align}
 \sup_{h_0,t}\n{P_0u(t)-\Up}_2 &\asymp \delta^2\nu^{-4/3},\label{sharpmean}\\
 \sup_{h_0,t}\n{u(t)-\Up}_2 &\asymp \delta+\delta^2\nu^{-4/3}.\label{sharpall}
\end{align}
\end{theorem}

Theorem~\ref{constant} identifies the leading constant $C_*$ in
\eqref{sharpmean} and the limiting quadratic response of every direction.
The variational problem for $C_*$ has a maximizer in one axial pair.
There is also a test at a single time. For any fixed direction and any
$s_0>0$, the leading mean axial departure at $t=s_0/\nu$ vanishes
exactly when the outgoing intensity \eqref{Ifinal} is radial
(Corollary~\ref{diagnosis}). The full departure changes from the size of the initial perturbation to
the quadratic scale at $\delta\asymp\nu^{4/3}$. The power $5/12$ in
Theorem~\ref{main} is therefore sharp for the stated ball.

\begin{theorem}[Departure in a fixed direction]\label{example}
Let $l>0$ be an allowed axial frequency, $\chi$ a nonzero real smooth
function supported in a closed subinterval of $(0,1)$, and
$F=\chi(r)(1+e^{i\theta})$. In polar components set
\[
 H=\Re\left[e^{ilz}\left(0,F,\frac{i}{lr}\partial_\theta F\right)\right].
\]
There are $s_{\rm dep},c_*,\eps_0,\nu_0>0$ depending only on this choice and
the period such that, for $0<\eps\le\eps_0$, $0<\nu\le\nu_0$, data
$h_0=\eps\nu^{2/3}H+g$ with a solenoidal no-slip remainder
$P_0g=0$, $\n g_{H^2}\le\eps\nu$ give global strong solutions satisfying
\[
 \n{P_0u(s_{\rm dep}/\nu)-\Up}_2\ge c_*\eps^2 .
\]
\end{theorem}

Theorem~\ref{finite} gives the nonlinear limiting evolution at this
larger amplitude, including finite angular spectra for which the
limiting transverse impulse has nonzero tangential trace at the wall.
For clarity, call an exponent $\beta$ sufficient on a class if every
family in it of size $o(\nu^\beta)$ gives global solutions for small
$\nu$ with $\sup_t\n{u(t)-\Up}_2\to0$, as in \CM{}, Definition 1.2.
Theorem~\ref{example} rules this out for every $\beta<2/3$ on the full
zero-mean space. Theorem~\ref{main} gives sufficiency at $7/8$.
These statements leave the infimum in $[2/3,7/8]$.
On the subspaces specified in Theorem~\ref{finite} both bounds meet
at $2/3$. A fixed positive departure can occur even for a solution
that returns to $\Up$ as $t\to\infty$ at each fixed viscosity.

There is a different optimization problem when the initial mean
is allowed to vary.

\begin{theorem}[Optimal data with unrestricted mean]\label{opt}
Fix $0<\nu\le\nu_0$, $0<d\le c$ and $\nu\le\lambda\le\nu^{7/8}$,
reducing $c,\nu_0$ in Theorem~\ref{main} if necessary.
The maximum of $\sup_{t\ge0}\n{u(t)-\Up}_{L^2(\Opipe)}$ subject to
\[
 (\delta_a/\nu)^2+(\delta_n/\lambda)^2\le d^2
\]
exists. Every maximizer has $\delta_n=0$ and $\delta_a=d\nu$.
This includes the ordinary $H^2$ ball of radius $d\nu$.
\end{theorem}

Theorem~\ref{unique} gives uniqueness of the data and time up to
rotation for this last problem. The limiting linear gain $K_*$ there
is distinct from the quadratic constant $C_*$ in Theorem~\ref{constant}.

\subsection{Background and method}
Linear energy growth in a pipe was studied by Schmid and Henningson
\cite{SH}. They found the greatest growth for streamwise-independent
perturbations of angular order one. Pringle, Willis and Kerswell
\cite{PWK} studied nonlinear energy optimization at prescribed flux.
Our objective is the largest velocity norm over all time for an
$H^2$ constraint and a prescribed pressure gradient. We use the
same geometry for all Reynolds numbers.

Chen, Wei and Zhang \cite{CWZ} established high Reynolds number linear
stability. For the same periodic pipe and pressure convention, Goel
\cite{Goel} gives sufficient power-law conditions in $H^3$ and $H^1$.
The preprint of Chen, Masmoudi, Wei and Zhang
\cite{CMWZ} gives nonlinear stability for perturbations of size $c\nu$
in $H^2$ and sharpness of exponent one when the mean is unrestricted.
As noted there on p.~9, their axially varying examples contain a
nonzero initial mean crossflow. Theorem~\ref{main} separates the two
initial sizes, and Theorems~\ref{sharp} and \ref{example} concern the
subspace with the entire initial vector average set to zero.
A related question asks whether a perturbation decays as
$t\to\infty$ at fixed viscosity. Bian, Grenier, Iooss and Yang
\cite{BGIY} study that question by constructing travelling waves at
relative $L^2$ distance of order $\nu$ in a pipe. Here the initial
constraint is in $H^2$ and we measure the largest $L^2$ departure,
including transient growth followed by decay.

We cite version~1 of \CM{} throughout. References to results or
equations with two-part numbers, such as Lemma~19.4 or (23.1), refer
to that version unless a different source is specified. Our own results
and equations are numbered consecutively.
We rely on its flat modal estimates, the forced linear evolution in
moving coordinates, the linear coordinate inverse and local existence
theory. We indicate the inputs at each use. In particular we require
the graph bounds in the proofs of the linear estimates, in addition to
the velocity decay. We do not reprove the underlying resolvent theory.

\paragraph{Where the powers come from.}
Write $\Dr$ for initial fluctuation size plus $\nu^{-1/2}$ times the force norm.
The quadratic fluctuation force will cost $C\nu^{-3/8}\Dr^2$.
Closing the original mean estimate directly would need the stronger
bound $C\nu^{-1/4}\Dr^2$ in its force norm. Our direct bound there is only
$C\nu^{-1/3}\Dr^2$. The solution of a damped problem with this force has
an acceptable lower-order norm, even though its gradient bound can be
larger than $\nu$ by $\nu^{-1/12}$. We keep its short time dependence
in products containing a large derivative. The undamped remainder
has small energy in the original sense. Both parts are defined causally.

More precisely, the damped mean is estimated twice. The first bound
controls its gradient at cost $O(\nu^{11/12})$ at the endpoint.
The second bounds the velocity in a weighted space-time norm by
$O(\nu^{25/24})$. Multiplication by the damping rate $O(\sqrt\nu)$
then gives a source of size $O(\nu^{37/24})$ for the remaining mean,
smaller than the required $\nu^{3/2}$. A corresponding decomposition
of the displacement keeps the coefficients small enough to apply
the linear theory. The same lower order bounds allow comparison
with the flat linear flow even at the largest radius in \eqref{size}.

\paragraph{Organization.}
Sections~\ref{coords}--\ref{physical} prove Theorem~\ref{main}.
The frequency summation in Section~\ref{products} uses a first-order
Bessel identity at the axis to avoid a logarithm. The weighted adjoint
estimate in Section~\ref{damped} avoids a second borderline integral in
time. Sections~\ref{flat}--\ref{snap} prove the quadratic law, characterize
maximizing sequences and show what one observation at positive slow
time determines. The proof of Theorem~\ref{finite} uses a separate
wave expansion and does not require the inviscid limit in
Section~\ref{scatt}. The final optimization argument uses only the
stability and comparison estimates and a disk spectral calculation.
Only the selection results in Section~\ref{selection} use a
finite interval computation.

\section{Coordinates, norms and the linear equation}\label{coords}
Write $\D=D_y$ for disk derivatives, $\nabla=(\D,\partial_z)$,
$\Om=\partial_\theta$ on Cartesian entries,
$r=|y|$, $w=r^{-1/2}$, $\rho=\sqrt r$. For disk fields set
\[
 \wt f=\n{(1,\Om)f}_{L^2(\dd r\,\dd\theta)},\qquad
 \rh f=\n{\rho f}_{L^2(D)},\qquad \co f=\sup_r\n{f(r)}_{H^1_\theta}.
\]
In particular $\rh f$ is the norm of $rf$ in flat measure.
Use $\wt{\cdot}$ also on arrays. In space-time norms a subscript $w$ or $\rho$
on a space denotes the corresponding spatial norm. Set
\[
 I(f)=\n f_{L^2(D)}+\n{w\Om\D f}_{L^2(D)},\qquad
 B_d(f)=\n f_{L^2(D)}+\wt{\D^2 f}.
\]
We use $\wt{\D f}+\co f\lesssim I(f)$, and
$\wt f+\wt{\D f}+\co{\D f}\lesssim B_d(f)$
from Lemmas~20.1 and 23.3 of \CM{}. In particular the first of these
controls the Cartesian angular mean of the gradient.

Use the actual coordinates (23.1) of \CM{} starting from the identity. Thus
$x=X(\tau,y)=y-\eta(\tau,y)$, $\dd\tau/\dd t=a=1+\alpha$, and
\[
\begin{gathered}
 M=\D\eta,\quad B_X=I-M,\quad A_X=B_X^{-1},\quad J=\det A_X,\\
 C_X=JB_X,\quad G=A_XA_X^T,\quad H_p=(aJ)^{-1}\operatorname{diag}(G,1).
\end{gathered}
\]
Here $I$ as a matrix means the identity. With $\sharp$ denoting
composition with $X$, write
\[
 u_h^\sharp=C_X(v+V_h),\qquad u_3^\sharp=aW+h+JV_3,\qquad P_0 V=0.
\]
The disk field $v$ and pipe field $V$ are solenoidal in their respective variables.
The fields $v,V,h,\eta$ vanish on the wall. With $g=\operatorname{tr}G$,
$\cT g=\int_0^1(\D g)(q y)\,\dd q$ and center values indicated by $(0)$,
\begin{equation}\label{xeq}
 a_\tau=4\nu/a-2\nu g(0),\quad
 \gamma=(\nu/a)[\cT g+(g(0)-2/a)y],\quad
 \eta_\tau-(\nu/a)G:\D^2\eta=B_X\gamma-C_Xv/a.
\end{equation}

We work on finite intervals of coordinate time with constants independent of
their length. Write $L^p_\sigma$ for time $L^p$ of the function multiplied by
$e^{\sigma\tau}$, and omit $\sigma$ when zero. In the pipe use flat measure
$\dd r\,\dd\theta\,\dd z$, with norm $\|\cdot\|_m$. Let $H^{i,j}=H^i_\theta H^j_z$,
and put
\begin{align*}
 \n{U}_{\X}&=\n{(r^{-1}\Om^2 U_h,\partial_z U_h,r\partial_z^2U_h,
                         (1,\Om,r\partial_z)\partial_z U_3)}_m,\\
 \n{U}_{\Y}&=\n{((1,\Om)U_h,r\partial_z U)}_m,\qquad
 A=\n V_\X,\qquad B=\n{\nabla V}_\X .
\end{align*}
The velocity index determines the weights on tensors. In the notation of
(23.7)--(23.10) of \CM{} the fluctuation equation is
\begin{equation}\label{veq}
 V_\tau+W\partial_zV-2(y\cdot V_h)e_3-(\nu/a)(G:\D^2+\partial_z^2)V
       +H_p\nabla p=F=S_c+S_m+Q.
\end{equation}
Fix $b=b_1\sqrt\nu$ as in Section~22 of \CM{}, decreasing $b_1>0$ if necessary.
Set
\begin{equation}\label{ddef}
 \Dr=\delta_n+\nu^{-1/2}\n F_{L^2_{2b}\Y}.
\end{equation}

\paragraph{Disk energies.}
Use the coordinate energy $E_1$ on p.~326 of \CM{}, with the two extra scalar
terms of Appendix~C. Explicitly, for a displacement-amplitude pair $(\eta,\alpha)$ set
\begin{align*}
 E_X={}&\nu^{-1}\n{\wt{M_\tau}+|\alpha_\tau|}_{L^\infty}
 +\nu^{-1/2}\n{\wt{\D M_\tau}+|\alpha_\tau|}_{L^2}\\
 &+\n{\n\eta_{L^2(D)}+\wt{\D^2 M}+|\alpha|}_{L^\infty}
 +\sqrt\nu\n{\n\eta_{L^2(D)}+\wt{\D^3 M}+|\alpha|}_{L^2}.
\end{align*}
This is an equivalent norm by Lemma~20.1. Define
\begin{align*}
 E_v(v,\pi)&=\n{I(v)}_{L^\infty}+
       \sqrt\nu\n{B_d(v)}_{L^2}+
       \nu^{-1/2}\n{\wt{v_\tau}+\wt{\D\pi}}_{L^2},\\
 E_h(h)&=\n{\rh{\D h}}_{L^\infty}+\sqrt\nu\n{\rh{\D^2 h}}_{L^2}.
\end{align*}
Here $\pi$ is the mean pressure. We shall use the decomposition
\[
 (\eta,\alpha)=(\eta_g,\alpha_g)+(\eta_f,\alpha_f),\qquad
 (v,\pi,h)=(v_g,\pi_g,h_g)+(v_f,\pi_f,h_f).
\]
Subscript $f$ denotes the damped, fast part, initially zero and constructed below.
Subscript $g$ always denotes subtraction of that part.
Table~\ref{inputs} lists the main external estimates used below.

\begin{table}[t]
\centering\small
\caption{Use of the linear and local theory in \CM{} (version~1).
The middle column gives the numbering in that work.}\label{inputs}
\medskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}%
  >{\raggedright\arraybackslash}p{.32\linewidth}%
  >{\raggedright\arraybackslash}p{.36\linewidth}@{}}
\toprule
Input & Location in \CM{} & Use here\\
\midrule
Polar reconstruction & Lemmas~5.9, 5.10, 17.6 &
Data compatibility and Cartesian derivatives in Section~\ref{modes}\\[2pt]
Stationary estimates & Lemmas~14.1--14.5, 14.14--14.15 and Proposition~14.6 &
Wall correction, toroidal weights and modulated sources in
Sections~\ref{modes}, \ref{scatt} and \ref{special}\\[2pt]
Flat evolution & Propositions~17.1, 18.1 and Lemmas~19.1--19.7 &
Integrated radial bounds, initial layers and inviscid limit\\[2pt]
Moving coordinates & Lemmas~20.8--20.9, Proposition~21.1 and Lemmas~22.2--22.4 &
Comparison of projected operators in Sections~\ref{coords}, \ref{flat} and
\ref{moving}\\[2pt]
Mean and pressure & Equations (23.7)--(23.10) and Lemmas~23.1--23.8 &
Transformed forces and disk Stokes estimate in Sections~\ref{products}--\ref{closing}
and \ref{boot}\\[2pt]
Coordinate inverse & Proposition~C.1, Lemmas~C.7--C.9, Proposition~C.10 and Lemma~C.11 &
Fast displacement, restart and the modified drift in
Sections~\ref{fastx}--\ref{continue} and \ref{lift}--\ref{tangent}\\[2pt]
Physical solution & Lemmas~D.9--D.10 and p.~344 &
Positive-time approximation and continuation\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Two coordinate maps]\label{linlem}
Suppose $E_X(\eta_g,\alpha_g)\le k$, that this pair starts at zero,
and, with $M_j=\D\eta_j$,
\begin{equation}\label{xsmall}
 \wt{M_f}+|\alpha_f|\le k\nu^{13/24},\qquad
 \co{M_f}\le k\nu^{17/48},\qquad \co{\D M_f}\le k .
\end{equation}
Fixed constant multiples are allowed for sufficiently small $k$. Suppose both
displacements have zero wall values. Then
\begin{equation}\label{lin}
 \n A_{L^\infty_b}+\sqrt\nu\n B_{L^2_{2b}}+
 \nu^{5/6}\n{\nabla^2V}_{L^2_{2b}\Y}
 +\n{r V_r}_{L^2_{2b}L^2_r H^{1,1}}\lesssim\Dr ,
\end{equation}
where $V_r=e_r\cdot V_h$. We use $l\in (2\pi/L_z)\mathbb Z$
for the axial frequency, $\partial_z=il$ and $\nabla_l=(\D,il)$
on this component. The subscript $l$ on a norm denotes its restriction
to that frequency. At low axial frequencies $0<\nu L^2\le2$, $L=|l|$,
one can use the full flat estimates with weight $b$ and summed squared data
cost $O(\Dr^2)$.
\end{lemma}

\begin{proof}
The maps $X$ and $X_g$ are diffeomorphisms for $k$ small.
Indeed the first derivatives of the displacements are bounded in
$\co\cdot$ by the hypotheses and the disk embeddings. The maps fix
the boundary and their derivatives differ from the identity by less
than one in operator norm. Only $X_g=\id-\eta_g$,
$a_g=1+\alpha_g$ will be used as the reference coefficients in the
low-frequency linear estimate. They meet (16.1) of \CM{}.
For each $l$ let $\Pi,\Pi_g$ denote the projections of Section~20.3 for
the two pressure matrices, and $\mathsf A,\mathsf A_g$ the projected operators.
Write $\Phi_l=-iy\cdot V_{h,l}$ and let $Z_l$ denote the flat
$L^2$ norm with multipliers $(1,\Om,Lr)$ as in (20.6).
Both projections are bounded in $\Y_l$. To see this for the actual
matrix, let $P_l^\nabla$ be the flat gradient projection, bounded
from $\Y_l$ to $Z_l$ by (4.3). The pressure equation reads
\[
 \nabla_l p=P_l^\nabla F_l+P_l^\nabla((I-H_p)\nabla_l p).
\]
The second operator on gradients has $Z_l$ norm at most $Ck$ by
$\co{H_p-I}\lesssim k$ and angular multiplication. Thus the Neumann
series of Step~1 of Lemma~20.8 applies, even when the axial force
is only in the weighted space. Subtracting $H_p\nabla_l p$ from $F_l$
gives the projection, and both projections fix exactly the solenoidal
fields with zero weak normal trace. The graph at low
frequencies is
\[
 \mathcal G_l(V_l)=\nu\n{\nabla_l V_l}_{\X_l}
  +\nu(\nu L^2)^{1/3}\n{\nabla_l^2 V_l}_{\Y_l}
  +\sqrt\nu L\n{\Phi_l}_{Z_l}.
\]
As in Lemma~20.9, project the equation written with the reference pressure
onto the actual range. The difference of operators is $\Pi$ applied to the
difference of the diffusion operators plus the difference of the pressure
matrices times the reference pressure gradient. The viscous part of that
gradient is bounded in $Z_l$ by $C\nu\n{\nabla_l^2 V_l}_{\Y_l}$.
The shear part has $L^\infty_r H^1_\theta$ norm, and $L^\infty_r L^2_\theta$
norm after multiplication by $Lr$, at most $CL\n{\Phi_l}_{Z_l}$ by p.~289.
The latter pressure estimate uses the reference coefficients only.
Consequently
\begin{align}
 \n{(\mathsf A_g-\mathsf A)V_l}_{\Y_l}
 &\lesssim k\big(\nu^{17/48}\nu\n{\nabla_l^2 V_l}_{\Y_l}
                  +\nu^{13/24}L\n{\Phi_l}_{Z_l}\big)
 \lesssim k\nu^{1/48}\mathcal G_l(V_l). \label{opdiff}
\end{align}
Here the shear term uses $\wt{M_f}+|\alpha_f|$ against the radial
supremum of the reference pressure gradient. The diffusion and shear
multipliers relative to the graph are bounded, respectively, by
$Ck\nu^{17/48-1/3}$ and $Ck\nu^{13/24-1/2}$.
This is why a weighted lower-order estimate on the fast displacement is needed.

Apply Lemma~22.4 to $(\partial_\tau+\mathsf A_g)V_l=\Pi F_l+
(\mathsf A_g-\mathsf A)V_l$. Absorb \eqref{opdiff} in the $L^2_{2b}$ graph
estimate. Summing this estimate gives \eqref{lin} at low frequencies.
In particular the last graph term after division by $\sqrt\nu$
is $L\n{\Phi_l}_{Z_l}$ and controls the required tangential
derivatives of $rV_{r,l}$. The Hessian has coefficient
$\nu^{5/6}L^{2/3}$ after that division. Steps~1--3 of that lemma
also represent $V_l$ on the interval as a flat solution with the same data
and a flat force of $L^2_b\Y_l$ norm bounded by
$C(\sqrt\nu\n{V_l(0)}_{H^2_l}+\n{F_l}_{L^2_{2b}\Y_l})$.
At high frequencies the actual coefficients meet Proposition~21.1 directly,
since $|\Om M|\le r|\D M|$ and $\co{\D M}\lesssim k$.
Use (21.2)--(21.3) and
$\n{r V_{r,l}}_{L^2_r H^{1,1}}\lesssim\n{V_l}_{\X_l}
 \le L^{-1}\n{\nabla_l V_l}_{\X_l}$.
Sum squares over $l$. In these applications one extends the reference map by
its endpoint values and the right side by zero, as on p.~314.
The projected equations apply to the existing solution by finite-interval
uniqueness (Lemma~22.3 and Proposition~21.1).
\end{proof}

\section{Radial estimates with frequency weights}\label{modes}
We give details of the frequency and axis estimates. All constants may
depend on the smallest positive axial frequency. For a polar mode $(n,l)$ set
\[
 N=|n|,\quad L=|l|,\quad K=1+N+Lr,\quad
 |q|=\n q_{L^2(\dd r)},\qquad
 [q]=\n{e^{b\tau}q}_{L^2(\dd\tau\,\dd r)} .
\]
For low axial modes let $E_{n,l}$ be the right side of Lemma~19.4 of \CM{}
or the axisymmetric data bound of Proposition~18.1, after the reduction just
proved. We take these data bounds at weight $3b/2$, leaving a time
margin for integration of a supremum. Indeed Step~3 of Lemma~22.4
still works with $3b/2$ in place of $b$ on the flat force and $2b$
on the graph, since $(1+x)e^{-b_1 x/2}$ is bounded on $x\ge0$.
By Lemma~17.6 and the summation on pp.~319--321,
$\sum E_{n,l}^2\lesssim\Dr^2$. In modal arguments write $E=E_{n,l}$.
For high axial modes use \eqref{lin} directly. All tangential Sobolev
spaces below are inhomogeneous.

\subsection{The radial velocity}
We have
\begin{align}
 \sup_r\big(\n{V_r}_{H^{1,0}}+\sqrt r\n{\partial_z V_r}_{H^{0,0}}\big)
   &\lesssim A, \label{easy}\\
 \n{\sup_r\big(\sqrt r\n{V_r}_{H^{1,1/2}}
               +r\n{\partial_z V_r}_{L^\infty_\theta L^2_z}\big)}_{L^2_b}
   &\lesssim\Dr . \label{vrtr}
\end{align}
Indeed (23.3) of \CM{} gives, for $U=V,\nabla V$,
\begin{equation}\label{angular}
 \n U_{L^2_r H^{1,1}}+\n{r\partial_z^2 U}_m+
 \n{r^{-1}\Om U_h}_{L^2_r H^{1,0}}\lesssim\n U_\X.
\end{equation}
Use $\partial_r V_r=-r^{-1}e_\theta\cdot\Om V_h-\partial_z V_3$,
where $\Om$ acts on Cartesian components, and integrate from the wall.
In the second term of \eqref{easy} use the derivative of
$r\n{\partial_z V_r}_{H^{0,0}}^2$, with the derivative on $r$ favorable.

If $v_*=(V_r)_{n,l}$, the integrated modal estimate is
\begin{equation}\label{vrmodal}
 \sum_{n,l} L[\sqrt K(r v_*',K v_*)]^2\lesssim\Dr^2.
\end{equation}
For $N\ge1$ at low axial frequency put
$\kappa=(n^2+L^2 r^2)^{1/2}\asymp K$, $k_r=\kappa/r$, $D_k=(\partial_r,k_r)$.
Use $v_*=i\Phi/r$ and $\sqrt L[\sqrt\kappa D_k\Phi]\lesssim E$ on p.~249
and in Lemma~19.4. For $N=0$ use $v_*=i\psi$, $k_r^2=r^{-2}+L^2$, and
$\sqrt L[r\sqrt K D_k\psi]\lesssim E$ on p.~258.
For high frequencies the spatial expression is controlled by the corresponding
$\X$ norm. In fact $\sqrt{LK}\lesssim K/r$, and the divergence formula reduces
the multipliers to $\sqrt L K^{3/2}$ on the horizontal components and at most
$CLK$ on $V_3$. Use $K^2/r\lesssim (1+N)^2/r+L^2r$ on nonconstant Cartesian
orders, and $\sqrt L K^{3/2}\lesssim L+L^2r$ for $N=1$ on order zero.
On this range $A_{\rm high}\lesssim\sqrt\nu B$. Lastly
\[
 \sup_r r L K^2|v_*(r)|^2
 \le 2L|K^{3/2}v_*|\,|\sqrt K r v_*'|
\]
by the wall and monotonicity. This proves the first trace in \eqref{vrtr}.
For the second, at fixed $l$ sum the angular series by Cauchy--Schwarz using
$\sum_n Lr/(1+|n|+Lr)^2\lesssim1$, then use Parseval in $z$.

\subsection{A splitting for general data}
For a zero-mean vector $Z$ set, at fixed $r$,
\[
 Y(Z)=\n{Z_h}_{H^{1,0}}+\n{r\partial_z Z}_{H^{0,0}},\qquad
 T(Z)=\n Z_{H^{1,1}}+\n{r\partial_z^2 Z}_{H^{0,0}} .
\]
Write $\Lambda_z$ for the multiplier $|l|$. We use polar components for the
splitting. Multiplication by the polar frame preserves the tangential norms
up to fixed factors. The axis is treated by estimates on $0<r<1$.

\begin{lemma}\label{split}
There are decompositions $V=U+S$, $S_r=0$, and
$\partial_r V=Z^a+Z^b$ satisfying
\begin{align}
 \n{U_h}_{L^2_b L^2_r H^{1,0}}&\lesssim\Dr,\qquad
 \n{\partial_r U_h}_{L^2_b L^2_r H^{1,0}}\lesssim\nu^{-1/4}\Dr,\label{weak}\\
 \n{r^{-2/3} S_\theta}_{L^2_b L^2_r H^{2,0}}
  +\n{r^{1/3} V_3}_{L^2_b L^2_r H^{1,0}}&\lesssim\nu^{-1/6}\Dr,\qquad
 \n{S_\theta/r}_{L^2_b L^2_r H^{2,0}}\lesssim\nu^{-1/4}\Dr,\label{weights}\\
 \n{Y(Z^a)}_{L^2_b L^2_r}&\lesssim\nu^{-1/4}\Dr,\qquad
 \n{T(Z^a)}_{L^2_b L^2_r}\lesssim\nu^{-1/2}\Dr,\label{za}\\
 \n{r^{-1/2}Y(\Lambda_z^{1/6} Z^b)}_{L^\infty_b L^2_r}
 +\n{\Lambda_z^{2/3} Z^b}_{L^\infty_b L^2_m}
 &\lesssim\nu^{-1/3}\Dr .\label{zb}
\end{align}
In addition $U_\theta=U_\theta^0+U_\theta^1$, where
\begin{equation}\label{thetas}
 \n{U_\theta^0}_{L^2_b L^2_r H^{2,0}}\lesssim\Dr,\qquad
 \n{r^{-2/3}U_\theta^1}_{L^2_b L^2_r H^{2,0}}\lesssim\nu^{-1/6}\Dr .
\end{equation}
Here $L^2_m$ means the flat pipe space.
\end{lemma}

\begin{proof}
All high axial frequencies go into $U,U_\theta^0,Z^a$ by
$A_{\rm high}\lesssim\sqrt\nu B$ and
$Y(\partial_r V_{\rm high})\lesssim \sqrt\nu\,T(\partial_r V_{\rm high})$.
For all modes together $\n{T(\partial_r V)}_{L^2_r}\lesssim B$ by
\eqref{angular}. Thus for the second estimate in \eqref{za} it suffices to
bound $T(Z^b)$ in the same time norm. In what follows $L$ is low.

\paragraph{Poloidal velocity.}
For $N\ge1$ the polar components are
$(i\Phi/r,-n\Phi'/\kappa^2,-lr\Phi'/\kappa^2)$.
Their norm with multiplier $\sqrt L\kappa^{3/2}$ in $[\cdot]$ is at most $CE$
by Lemma~19.4. Put this part in $U$. Its radial derivative belongs to
$Z^a$ by (5.14) and $(\nu L)^{1/4}[T_p\Phi]\lesssim E$,
where $T_p$ is the operator $T$ of Section~17 of \CM{}.
For $N\le3$ put the angular component in $U_\theta^0$.
For $N\ge4$ the bound on the $\X$ norm of its gradient from (5.15) is
$C[k_r T_p\Phi]\lesssim\nu^{-1/2}E$ in time norm.
The horizontal part of that gradient has only Cartesian orders of absolute value
at least $N-2$. Thus
$[N^3 r^{-2}U_\theta^{\rm pol}]\lesssim\nu^{-1/2}E$ by the
$r^{-1}\Om^2$ term and the angular derivative in the gradient.
Interpolation with $[N^{3/2}U_\theta^{\rm pol}]\lesssim E$
gives \eqref{thetas} for $U_\theta^1$ with exactly one third of the first bound.

For $N=0$, put the meridional velocity in $U$.
Here $l V_3=-(\psi'+\psi/r)$, so $[rV_3]+[\psi]\lesssim E$ by p.~258.
The $3b/2$ bound also holds at high frequencies by (21.3).
Thus $\n A_{L^\infty_{3b/2}}\lesssim\Dr$ and
$\n A_{L^2_b}\lesssim\nu^{-1/4}\Dr$.
Interpolation gives the required estimate on $r^{1/3}V_3$.
For $\mathcal B=\partial_r^2+r^{-1}\partial_r-r^{-2}-L^2$, $w_*=\mathcal B\psi$,
use $|K\psi'|+|rL^2\psi|\lesssim |r w_*|$ (Step~1 of Lemma~5.10),
$l V_3'=-w_*-L^2\psi$ and $(\nu L)^{1/4}[r w_*]\lesssim E$.
This places the radial derivative in $Z^a$.

\paragraph{Toroidal equations for $N\ge1$.}
With $u=\kappa o$ the toroidal velocity is
$(0,lr,-n)u/\kappa$. Write
\[
 A_N=-\partial_r^2-r^{-1}\partial_r+N^2/r^2,\qquad
 P=L^2(2N^2+L^2 r^2)/\kappa^4,\qquad \mathcal H=A_N+L^2+P .
\]
The scalar equation is
$(\partial_\tau+ilW+\nu\mathcal H)u=g_*$ with zero wall value.
For its velocity $V^o$ one has
\begin{equation}\label{torpt}
 |\partial_r V^o|\lesssim |D_k u|,\qquad
 K|\partial_r V_\theta^o|+rL|\partial_r V^o|\lesssim Lr|D_k u|.
\end{equation}
These are pointwise inequalities. In particular the modal cost in $T$ of
$\partial_r V^o$ is at most $CL\kappa |D_k u|$.
We separate the three contributions in Lemmas~19.1--19.4.

\emph{Ordinary sources.}
Here we include the applied force, viscous coupling and the correction
to the initial lift. For all three the initial value is zero and
$[r g_*]\lesssim \sqrt\nu E/L$. For the applied force use the
$Lr\kappa$ term in Lemma~14.5. The coupling is
$2\nu nl T_p\Phi/\kappa^3$, and
$N L^2 r/\kappa^3\lesssim k_r$, so the claim follows from
$\sqrt\nu[k_rT_p\Phi]\lesssim E$. The lift error is estimated
in Step~3 of Lemma~19.2.
Lemma~19.1 gives
\[
 \sqrt{\nu L}[ru]+\nu[r\mathcal H u]\lesssim[r g_*],
 \qquad [\kappa D_k u]\lesssim\nu^{-1/2}L^{-1}E.
\]
By the real part with measure $r^2\dd r$,
$[rD_k u]^2\lesssim[ru][r\mathcal H u]$.
Thus these terms enter $U,Z^a$ since $L[ru]\lesssim E$ and
$L[rD_k u]\lesssim \nu^{-1/4} E$.

We need a further spatial weight. In the proof of Lemma~19.1 the stationary
estimate also bounds
$\nu^{1/3}L^{2/3}|r^{5/3}\widehat u|\lesssim |r\widehat g_*|$
on the shifted time Fourier line. Indeed Step~3 bounds
$\Gamma |r\widehat u|+|ry_*\widehat u|$ by the right side,
where $y_*=\omega+lW$, $\Gamma\gtrsim\sqrt{\nu L}$.
Use $r^2\lesssim(R+\eta_*)^2+|y_*|/L$ and
$\Gamma^{3/2}=\sqrt\nu L(R+\eta_*)$ in the notation of that proof.
The term $\nu^{1/3} L^{1/3}|y_*|^{1/3}$ is bounded by
$C(\Gamma+|y_*|)$. Hence
\[
 [r^{5/3}u]\lesssim\nu^{1/6}L^{-5/3}E,\qquad
 [r^{1/3}\kappa u]\le [r^{5/3}u]^{1/2}[\kappa^2 u/r]^{1/2}
 \lesssim \nu^{-1/6}L^{-4/3}E .
\]
This gives the desired bounds on $V_3$ and $U_\theta^1$.

\emph{The explicit lift.}
Put the lift $u=G_0 u_0$ in $S$ and its whole derivative in $Z^b$.
Lemma~19.2 gives $|\kappa D_k u_0|+L|\kappa u_0|\lesssim E$
and the $T$ bound by its first derivative estimate. Both its phase factor
$G_0$ and the axisymmetric factor $G$ on p.~262 satisfy, with $G_*$ denoting either,
\begin{align}
 |e^{b\tau}G_*| &\lesssim e^{-c\sqrt{\nu L}\tau},\quad
 \n{e^{b\tau}G_*(\cdot,r)}_{L^2_\tau}
    \lesssim \nu^{-1/6}(Lr)^{-1/3},\nonumber\\
 |e^{b\tau}\partial_r G_*| &\lesssim\nu^{-1/3}(Lr)^{1/3}. \label{gauss}
\end{align}
For $\sqrt{2\nu L}\tau\le1$ use the Gaussian
$\exp(-c\nu L^2 r^2\tau^3)$ with derivative factor $CLr\tau$.
After this time the Gaussian is $\exp(-c\sqrt{L/\nu}\,r^2)$, the derivative
factor is $C\sqrt{L/\nu}\,r$ and there is exponential decay in time.
This proves \eqref{gauss}. Accordingly
$L[r^{1/3}\kappa u]\lesssim\nu^{-1/6}L^{-1/3}E$,
$L[\kappa u]\lesssim\nu^{-1/4}E$, proving \eqref{weights}.
For \eqref{zb}, use \eqref{torpt} and
\[
 \sup_\tau e^{b\tau}|D_k u|\lesssim (1+\nu^{-1/3}L^{-2/3})E,\qquad
 L^{7/6}\sup_\tau e^{b\tau}|\sqrt r D_k u|\lesssim\nu^{-1/3}E .
\]
Indeed $\sqrt r/\kappa\lesssim L^{-1/2}$ for the term with $D_k u_0$,
and $L^{1/2}r^{5/6}/\kappa\lesssim 1$ for the phase term. Here
$L^{2/3}\lesssim\nu^{-1/3}$.

\emph{The zero-trace source.}
It remains to take $g_*=-2in\Phi/\kappa$ with zero initial data.
Assign this response to $S$ and its derivative to $Z^b$.
The bounds needed from \CM{} are
\begin{align}
 L\sup_\tau e^{b\tau}|\kappa u|+\sqrt\nu L[\kappa D_k u]
 &\lesssim E,\qquad
 L[r^{1/3}\kappa u]\lesssim \nu^{-1/6}L^{-1/3} E, \label{tor1}\\
 [D_k g_*]&\lesssim L^{-1/2} E,\qquad
 [\sqrt r D_k g_*]\lesssim L^{-1}E. \label{tor2}
\end{align}
For the first two terms use Lemma~19.3. For the spatial weight we retain the
penultimate display in the proof of Lemma~14.14 (p.~238).
With $R$ the scale there, $h_*=(\nu/(LR^4))^{1/3}$,
$K_b\ge N$, it gives on the shifted Fourier line
\[
 \sqrt{L h_*}\,\big|(R+r)\kappa^{3/2}\widehat u\big|
 \lesssim (LK_b)^{-1/2}\big|\kappa^{3/2}D_k\widehat g_*\big|.
\]
Since $(R+r)R^{-2/3}\gtrsim r^{1/3}$,
$\sqrt{Lh_*}=\nu^{1/6}L^{1/3}R^{-2/3}$ and
$\kappa^{3/2}|D_k g_*|\lesssim N\sqrt\kappa |D_k\Phi|$, Plancherel gives
\[
 \nu^{1/6}L^{1/3}\sqrt N\,[r^{1/3}\kappa u]
 \lesssim \sqrt{N/L}\,[\sqrt\kappa D_k\Phi]
 \lesssim \sqrt N\,L^{-1} E .
\]
Here we used $K_b\ge N$ on the right and $\kappa\ge N$ on the left
before taking the frequency norm. This is the spatial bound in
\eqref{tor1}. For \eqref{tor2}, use $N/\kappa\le1$ and
$\sqrt{r/\kappa}\le L^{-1/2}$ in the pointwise source estimate.
This proves \eqref{weights}, including the last bound by time integration of
the supremum at the slightly larger weight described above. It also proves
the $T$ estimate.

We give two different estimates of the derivative at a fixed time.
First test the equation for $\tilde u=e^{b\tau}u$ against
$\mathcal H\tilde u$ in $r\dd r$. The quadratic form of $\mathcal H$ is
equivalent to $|\sqrt r D_k\tilde u|^2$. The source has zero wall trace.
Integrating it by parts and retaining just the derivative of $W$ in the
skew term gives
\begin{align*}
 \sup_\tau|\sqrt r D_k\tilde u|^2
 \lesssim \big([\sqrt r D_k g_*]+L[r^{3/2}u]+b[\sqrt r D_k u]\big)
             [\sqrt r D_k u].
\end{align*}
Here the factor $\sqrt r$ permits the estimate
$Lr^{3/2}\le r^{1/2}\kappa\le r^{1/3}\kappa$. Also
$r/\kappa^2\le (2NL)^{-1}$. Thus \eqref{tor1} gives
\[
 L[r^{3/2}u]\lesssim\nu^{-1/6}L^{-4/3}E,\qquad
 [\sqrt r D_k u]\lesssim\nu^{-1/2}L^{-3/2}E .
\]
Using \eqref{tor2} and multiplying the energy bound by $L^2$ now gives
\[
 L^2\sup_\tau|\sqrt r D_k\tilde u|^2
 \lesssim E^2\big(\nu^{-1/2}L^{-1/2}
       +\nu^{-2/3}L^{-5/6}+b\nu^{-1}L^{-1}\big)
 \lesssim E^2\nu^{-2/3}L^{-1/3}.
\]
Indeed the first norm of \eqref{zb} for this mode is bounded by
$C L^{7/6}\sup_\tau|\sqrt r D_k\tilde u|$ by \eqref{torpt}.
In its square the extra factor $L^{1/3}$ cancels $L^{-1/3}$ above.

For the second one we need the derivative without the factor $\sqrt r$.
Set $\mathfrak d_N=\partial_r-N/r$ and $p_*=\mathfrak d_N u$.
Direct differentiation gives
\begin{equation}\label{bessel}
 (\partial_\tau+ilW+\nu(A_{N+1}+L^2+P))p_*
  =\mathfrak d_N g_*+2ilr u-\nu P'u,\qquad
 p_*'(1)=-(N+1)p_*(1).
\end{equation}
Indeed $\mathfrak d_N A_N=A_{N+1}\mathfrak d_N$, and the Dirichlet equation
at the wall gives $u''(1)=-u'(1)$. For smooth regular data the raising
operator cancels the first power $r^N$ at zero. In flat measure the real
part of the $A_{N+1}$ form is
\[
 |p_*'|^2+((N+1)^2-1/2)|p_*/r|^2+(N+1/2)|p_*(1)|^2 .
\]
Also $|p_*|^2=|u'|^2+N(N-1)|u/r|^2$, which controls
$|u'|^2+N^2|u/r|^2$ even for $N=1$ by Hardy's inequality at zero.
In fact $P'=-2L^4r(3N^2+L^2r^2)/\kappa^6$, so $|P'|\lesssim L^2/r$.
Using this bound and testing \eqref{bessel} against
$e^{2b\tau}p_*$ yields
\[
 \sup_\tau |e^{b\tau}p_*|^2
 \lesssim ([D_k g_*]+L[ru])[D_k u]+(\nu L^2+b)[D_k u]^2 .
\]
In flat measure the shear term contains $Lr$ with no extra $\sqrt r$.
At $N=1$, $r=1/L$, the ratio $Lr/(r^{1/3}\kappa)$ grows as
$L^{1/3}/\sqrt2$. We keep the factor $L$ outside the spatial weight.
Since $r\le r^{1/3}\kappa$ and $\kappa\ge1$, \eqref{tor1} gives
\begin{align*}
 L[ru]&\le L[r^{1/3}\kappa u]\lesssim\nu^{-1/6}L^{-1/3}E,
 & [D_k u]&\le[\kappa D_k u]\lesssim\nu^{-1/2}L^{-1}E .
\end{align*}
Their product is bounded by $C\nu^{-2/3}L^{-4/3}E^2$.
Substituting these estimates and \eqref{tor2} gives
\[
 \sup_\tau |e^{b\tau}p_*|^2
 \lesssim E^2\big(\nu^{-1/2}L^{-3/2}+\nu^{-2/3}L^{-4/3}
                    +1+b\nu^{-1}L^{-2}\big)
 \lesssim E^2\nu^{-2/3}L^{-4/3}.
\]
For the last inequality use $b=O(\sqrt\nu)$, the positive lower bound
on $L$ and $\nu L^2\le2$. The latter also gives
$L\sup_\tau e^{b\tau}|u|\lesssim E\lesssim\nu^{-1/3}L^{-2/3}E$,
by \eqref{tor1}. Combining the Hardy bound for $p_*$ with this estimate
gives $L^{2/3}\sup_\tau|D_k\tilde u|\lesssim\nu^{-1/3}E$.
This proves the second part of \eqref{zb} by \eqref{torpt}.

Both energy tests follow by approximation. At fixed $n,l$,
approximate the zero-trace source in the time norm of
$|\kappa^{3/2}D_k g_*|$ by smooth sources supported away from the endpoints
and initial time. The $g_*/r$ control makes the cutoff at zero legitimate.
The Dirichlet solutions with those sources are smooth in the order-$N$
sector on the disk. The estimates on differences and Lemma~19.3 give the
stated bounds for the limit.

\paragraph{Axisymmetric swirl.}
Write $K=1+Lr$ here. For the ordinary part, including the correction to
the initial lift, the first estimate in the proof of Lemma~18.3
and the residual bound in Lemma~18.4 give
\[
 \nu[K\mathcal B v_*]+\sqrt{\nu L}[K v_*]\lesssim\sqrt\nu E .
\]
Coercivity with weights $\dd r$ and $r^2\dd r$ gives
$[K D_k v_*]\lesssim \nu^{-1/4}L^{-1/4}E$.
This places the ordinary swirl in $U,U_\theta^0$ and its derivative in $Z^a$.
Put the lift $Gg_*$ of Lemma~18.4 in $S$, now writing $g_*$ for the heat
factor. The vector $g_*e_\theta$ has uniformly bounded $H^2_l$ norm by
heat contraction in the Dirichlet graph norm. Consequently
\[
 |K g_*'|+|K^2 g_*/r|\lesssim E,\qquad |g_*(r)|\lesssim E r^{3/4}.
\]
For the first inequality use the disk slice estimate on the Cartesian
first derivatives and the ordinary graph bound on $Lr g_*'$ and $L^2r g_*$.
The second uses $H^2(D)\subset C^{0,3/4}$ and vanishing at the axis.
In particular \eqref{gauss} bounds $[r^{-2/3}Gg_*]$ by
$C\nu^{-1/6}L^{-1/3}E\|r^{-1/4}\|_{L^2(\dd r)}$.
The $1/r$ bound in \eqref{weights} uses the duration in \eqref{gauss}.
Put $Gg_*'$ in $Z^a$ by the same duration bound. For $G'g_*$ in $Z^b$
use \eqref{gauss} and
\[
 r^{-1/2} L^{1/6}K(Lr)^{1/3}+L^{2/3}(Lr)^{1/3}
 \lesssim K^2/r.
\]
Its $T$ bound follows from the gradient estimate for the lift on pp.~262--263
and the bound for $Gg_*'$ in $T$. For the latter, the $L K$ multiplier costs
$C L(\nu L)^{-1/4}E$ by duration if $L$ is bounded. For all $L$ use
$\sup_\tau |K g_*'|\lesssim E$ and heat decay at rate $\nu L^2$,
giving $C\nu^{-1/2}E$.
Summing all the estimates in squares proves the lemma.
\end{proof}

\section{Quadratic forces}\label{products}
Write
\[
 R=P_0(V_h\otimes V_h),\qquad R_3=P_0(V_h V_3),\qquad
 F_v=-a^{-1}A_X\dv(C_X R),\qquad F_h=-(J/a)\dv(J R_3).
\]
Divergences of matrices are row by row. These are the external forces in
the two disk equations on pp.~338--340 of \CM{}.
The quadratic source in \eqref{veq} is
\[
 Q=-a^{-1}\nn(V\cdot\nabla(JV))
       +((J/a)A_X(\nn(V_h\otimes V_h):\D^2\eta),0).
\]
Throughout this section assume Lemma~\ref{linlem}. In particular all
matrix multipliers and their first derivatives in these expressions are
bounded in $\co\cdot$.

\begin{proposition}\label{quad}
The estimates
\begin{align}
 \n Q_{L^2_{2b}\Y}&\lesssim\nu^{-3/8}\Dr^2,\label{q}\\
 \n{\wt{F_v}+\rh{F_h}}_{L^2_{2b}}
       +(1+|l|)^{-2}\n{Q_l}_{L^2_{2b}\Y_l}&\lesssim\nu^{-1/3}\Dr^2\label{strong}
\end{align}
hold for every $l\ne0$, with a constant independent of $l$. Moreover,
$F_i=\dv D_i+f_i$ for $i=v,h$ with
\begin{align}
 \n{\wt{D_v}+\rh{D_h}}_{L^1_{2b}}&\lesssim\nu^{-1/6}\Dr^2,\label{tens}\\
 \n{\n{f_v}_{L^1_r H^1_\theta}+
          \n{r f_h}_{L^1_r L^2_\theta}}_{L^1_{2b}}&\lesssim\nu^{-1/3}\Dr^2 .
 \label{force}
\end{align}
\end{proposition}

\begin{proof}
We estimate the differentiated products before taking their axial averages.

\paragraph{Radial convection.}
Set $M_*=\n{V_r}_{H^{1,0}}+\sqrt r\n{\partial_z V_r}_{H^{0,0}}$ at each radius.
For $Z=Z^a$, one-dimensional interpolation on the tori gives
\[
 Y(V_r Z)\lesssim M_*\big(Y(Z)T(Z)\big)^{1/2}.
\]
In fact $\n{Z_h}_{L^\infty_z H^1_\theta}$ and
$\n{r\partial_z Z}_{L^\infty_z L^2_\theta}$ are bounded by the square root
on the right by interpolation in $z$.
For the derivative on $V_r$ use
$\sqrt r\n Z_{L^\infty_{\theta,z}}\lesssim(Y(Z)T(Z))^{1/2}$ by
interpolation in $\theta$ with values in $H^1_z$ and axial Poincar\'e.
Use the algebra property of $H^1_\theta$ for the horizontal part throughout.
The cost in $L^2_{2b}L^2_r$ is at most
$C(\nu^{-1/4}\nu^{-1/2})^{1/2}\Dr^2$ by \eqref{easy} and \eqref{za}.

For $Z=Z^b$, the terms with no axial derivative on $V_r$ cost at each radius
\[
 C\sqrt r\n{V_r}_{H^{1,1/2}}\,r^{-1/2}Y(\Lambda_z^{1/6}Z).
\]
Use $H^{1/2}_z\subset L^6_z$ and $H^{1/6}_z\subset L^3_z$, with Hilbert
space values, then the angular multiplication estimates.
For the remaining term use
\[
 \n{r(\partial_z V_r) Z}_{H^{0,0}}
 \le r\n{\partial_z V_r}_{L^\infty_\theta L^2_z}
       \n Z_{L^2_\theta L^\infty_z}
 \lesssim r\n{\partial_z V_r}_{L^\infty_\theta L^2_z}
       \n{\Lambda_z^{2/3}Z}_{H^{0,0}} .
\]
Here $\sum_{l\ne0}|l|^{-4/3}<\infty$. These two bounds cost
$C\nu^{-1/3}\Dr^2$ by \eqref{vrtr} and \eqref{zb}. In particular the
half derivative of the radial velocity is never used for an $L^\infty_z$
embedding.

\paragraph{Tangential terms.}
The trace at the wall and radial interpolation yield
\begin{equation}\label{tr0}
 \sup_r(\n V_{H^{1,1}}+\n{r\partial_z^2 V}_{H^{0,0}})
 \lesssim (AB)^{1/2}=S_* .
\end{equation}
For the weighted term differentiate $r^2\n{\partial_z^2 V}_{H^{0,0}}^2$
from the wall, discarding the contribution from the derivative of $r^2$.
The horizontal terms with $V_\theta r^{-1}\Om V_h$ and $V_3\partial_z V_h$
use this trace on the undifferentiated factor and \eqref{angular} on the
second. After $r\partial_z$, the four products are
\[
 (\partial_z V_\theta)\Om V,\qquad V_\theta\Om\partial_z V,\qquad
 (r\partial_z V_3)\partial_z V,\qquad V_3 r\partial_z^2 V .
\]
Use \eqref{tr0} on the first factor and \eqref{angular} on the second,
with $H^{1,0}H^{0,1}\subset L^2$ or $H^{1,1}\subset L^\infty$.
Undifferentiated products have the same bound. The total cost is
$C\n{A S_*}_{L^2_{2b}}\lesssim\nu^{-3/8}\Dr^2$,
using $\n{e^{-b\tau/2}}_4\lesssim\nu^{-1/8}$. This proves \eqref{q}.

\paragraph{Axial averaging and single outputs.}
For each component $\dv P_0(V_h V_i)=P_0(V\cdot\nabla V_i)$ by solenoidality.
An axial Fourier coefficient of a product pairs two $L^2_z$ factors.
The radial contribution in $H^1_\theta$ horizontally and $rL^2_\theta$
axially therefore costs at most
$C\n{V_r}_{H^{1,0}}Y(Z)$ at each radius, using axial Poincar\'e on $Z$.
For $Z^a$ use \eqref{easy} and \eqref{za}, for $Z^b$ use
\eqref{vrtr} and \eqref{zb}. The other terms use
\begin{equation}\label{tr1}
 \n{\sup_r(\n{V_h}_{H^{1,0}}+r\n{V_3}_{H^{1,0}})}_{L^2_b}
 \lesssim\nu^{-1/3}\Dr .
\end{equation}
Indeed the two spatial $L^2_r$ norms have time cost $C\nu^{-1/6}\Dr$ by
\eqref{weak}--\eqref{weights}, and the corresponding radial derivatives,
with the $r$ left on the axial derivative term, have cost
$C\nu^{-1/2}\Dr$ by \eqref{angular}. Integrate the squares from the wall.
Use $V_\theta$ in this trace against $r^{-1}\Om V_h$ or $\Om V_3$.
In $V_3\partial_z V_h$ move the derivative to $V_3$ and use the horizontal
trace. The axial product $V_3\partial_z V_3$ averages to zero.
For fixed $l$ the two integrations by parts add $il(V_3V_h)_l$
and $il(V_3^2)_l/2$ respectively, with an $r$ weight in the latter case.
These and all products coming from differentiated coefficients are bounded
by \eqref{tr1} and $A$. The integrations by parts cost at most
one factor $1+|l|$, and the multiplier $r\partial_z$ on the output
costs at most one more. This proves \eqref{strong}.

\paragraph{The weaker norms of the sources.}
Split $R=R_d+I_* e_\theta\otimes e_\theta$ with
\[
 R_d=P_0\big(U_h\otimes U_h+
      V_r S_\theta(e_r\otimes e_\theta+e_\theta\otimes e_r)\big),
 \qquad I_*=P_0(S_\theta^2+2U_\theta S_\theta).
\]
Radial interpolation and \eqref{weak} give
$\n{\sup_r\n{U_h}_{H^{1,0}}}_{L^2_b}\lesssim\nu^{-1/8}\Dr$.
For the cross terms use $\sqrt r V_r$ in \eqref{vrtr} against
$r^{-1/2}S_\theta$ in \eqref{weights}. Thus
\[
 \n{\wt{R_d}}_{L^1_{2b}}\lesssim\nu^{-1/6}\Dr^2,\qquad
 \n{I_*/r}_{L^1_{2b}L^1_r H^2_\theta}\lesssim\nu^{-1/3}\Dr^2.
\]
Indeed $H^2_\theta$ is an algebra. For $U_\theta^0S_\theta$ put $1/r$
on $S_\theta$ and use \eqref{thetas}, \eqref{weights}. For the other two
products there is $r^{-2/3}$ available on each factor.
The angular tensor has divergence
$r^{-1}((\partial_\theta I_*)e_\theta-I_* e_r)$.
Put $D_v=-(J/a)R_d$. The remaining terms either use this angular
divergence or one derivative on a coefficient. The latter are bounded in
\eqref{force} by the same estimates since $\D A_X,\D C_X,\D J$ are bounded
in $\co\cdot$.

For $R_3$ put $D_h=-(J^2/a)P_0(V_r V_3)e_r$.
Its estimate follows from $\sqrt r V_r$ in \eqref{vrtr} and
$\sqrt r V_3$ in \eqref{weights}. In the remainder the angular divergence
has its $1/r$ canceled by the scalar weight. Use
\[
 \n{P_0(V_\theta V_3)}_{L^1_{2b}L^1_r H^1_\theta}\lesssim\nu^{-1/3}\Dr^2.
\]
For $U_\theta V_3$ pair \eqref{weak} with $\n A_{L^2_b}\lesssim\nu^{-1/4}\Dr$.
For $S_\theta V_3$ use \eqref{weights}. Terms with one coefficient derivative
are covered as before. All the tensor identities hold distributionally on
the disk. For example, for the separated angular tensor the radial flux
on every circle is zero. The remaining tensors are in the indicated
weighted spaces and can be paired directly with gradients of tests.
\end{proof}

\section{A damped estimate for the mean}\label{damped}
Here $\St$ is the no-slip disk Stokes operator on the solenoidal space
with zero weak normal trace, $\pr$ its orthogonal projection, and
$\Ht=-\Delta_D$ the positive scalar Dirichlet Laplacian.

\begin{lemma}[Weighted parabolic estimates]\label{par}
On an arbitrary finite interval of time $s$, consider zero initial data and
zero wall values for
\[
 (\partial_s+\mu-\Delta)z+\D p=G_*,\qquad \dv z=0,
\]
or the scalar heat problem without pressure or divergence condition.
Let $\xi=r^{1/2}$ or $r^{-1/2}$. For $\mu\ge1$ one has
\begin{align}
 &\sup_s\big(\n{\xi\D z}_2+\sqrt\mu\n{\xi z}_2\big)
  +\n{\xi(\partial_s z,\D^2 z,\mu z,\D p)}_{L^2_s L^2(D)}
 \lesssim \n{\xi G_*}_{L^2_s L^2(D)}. \label{heat}
\end{align}
The same holds with one simultaneous rotation on both sides, including
the estimate without rotation. For the scalar equation at $\mu=0$ one has
the gradient and Hessian bounds with the additional right side
$C\n{z(0)}_{H^1(D)}$ for initial data in $H^1_0$, when $\xi=\rho$.
\end{lemma}

\begin{proof}
First work without the rotation. In unweighted spaces \eqref{heat} follows
by testing with $(\mu+\St)z$ or $(\mu+\Ht)z$, and elliptic regularity,
including the Stokes pressure estimate. We explain the weighted assertion,
especially for the positive power of $r$ needed in duality.

On the plane the projection and pressure gradient are bounded on $L^2(\xi^2\dd y)$.
Indeed their off-diagonal kernels are bounded by $C|y|^{-2}$ as functions
of the difference variable, and they are bounded without weights by
Plancherel. On dyadic annuli indexed by $i,j$ with radii $2^{-i},2^{-j}$
and $|i-j|\ge2$, the operator between the annuli has norm
$O(2^{-|i-j|})$ by the size bound and their areas. Conjugation by $\xi$
costs at most $C2^{|i-j|/2}$, so the sum is bounded. Use the unweighted
bound on neighboring annuli. The argument also applies to operator kernels
between Hilbert spaces in time. For the planar heat kernel $k_t$,
\[
 \int_0^\infty e^{-\mu t}(|\D^2 k_t|+\mu k_t)\,\dd t
 +\left(\int_0^\infty e^{-2\mu t}(|\D k_t|^2+\mu k_t^2)\,\dd t\right)^{1/2}
 \lesssim |y|^{-2}.
\]
This follows by Gaussian scaling, using $\mu e^{-\mu t}\lesssim t^{-1}$.
The first term handles the space-time norms by time convolution and the
second handles the gradient and value at any fixed time. The unweighted
bounds follow as on the disk, and the equation estimates $\partial_s z$.
Projecting first proves the planar Stokes estimates.

To pass to the disk, take the part of the force supported by $r<1/3$
and solve on the plane. On a fixed annulus strictly between $1/3$ and $1$
the solution $Z$ has all the unweighted bounds in \eqref{heat}.
Also $\D Z$ is bounded there in space-time $L^2$ by local interpolation.
Use a cutoff $\chi$ equal to one inside this annulus and zero outside it,
with transition in the annulus. In the scalar case take $\chi Z$.
In the Stokes case let $Z=\D^\perp\psi$, normalizing $\psi$ and the planar
pressure to have mean zero on the annulus. Take
$\D^\perp(\chi\psi)$ and the cutoff pressure. The corrections involving
derivatives of $\chi$ have the required estimates by Poincar\'e there,
applied in particular to $\partial_s\psi$, $\mu\psi$ and the pressure.
Their equation has an error supported in the annulus bounded in ordinary
space-time $L^2$. This construction starts at zero and preserves the divergence.

The remaining disk problem has ordinary $L^2$ forcing supported away from
zero. For $\xi=r^{1/2}$ the unweighted bounds suffice. For $\xi=r^{-1/2}$
localize once more to the interior. The pressure there is harmonic, with
gradient bounded on a smaller disk by its disk $L^2$ norm.
The localized scalar equations for the components have this gradient and
cutoff errors as sources. They are controlled in $L^2(\xi^2\dd y\,\dd s)$,
so the planar estimates apply. All arguments extend from smooth inputs by
density. The estimate with rotation follows by rotating both argument and
values (for a vector the generator is $\Om-J_0$ with $J_0 y=y^\perp$).
The commutators with Cartesian derivatives are constant combinations of
derivatives of the same order. For the last assertion at zero damping, first solve
with damping one
and zero data on the disk. The solution $z_1$ satisfies
$\n{z_1}_{L^2_sL^2}\lesssim\n{\rho G_*}_{L^2_sL^2}$ by the ordinary
energy test, since
$\n{w z_1}_2\le\n w_3\n{z_1}_6\lesssim\n{\D z_1}_2$.
The undamped difference has ordinary $L^2$ source $z_1$ and the
given initial value. Apply the unweighted disk estimate and $\rho\le1$.
\end{proof}

Define the fast mean with zero data by
\begin{align}
 (\partial_\tau+b-\nu\Delta)v_f+\D\pi_f=F_v,\quad
 \dv v_f=0,\qquad
 (\partial_\tau+b-\nu\Delta)h_f=F_h .\label{vf}
\end{align}
Use zero Dirichlet values. Write $b'=3b/4$, $b''=2b/3$ and
\[
 P_*=\nu^{-7/4}\Dr^2 .
\]
The important estimates, with the same constant on all observation intervals, are
\begin{align}
 E_v(e^{b\tau}v_f,e^{b\tau}\pi_f)+E_h(e^{b\tau}h_f)
 &\lesssim \nu^{11/12}P_*,\label{vfhigh}\\
 \n{\wt{v_f}+\rh{h_f}}_{L^2_{b'}}
 &\lesssim\nu^{25/24}P_* .\label{vflow}
\end{align}
For \eqref{vfhigh} remove the damping by conjugation. Apply Lemma~23.8
of \CM{} and the last part of Lemma~\ref{par} with \eqref{strong}.
The cost is $\nu^{-1/2}\nu^{-1/3}\Dr^2=\nu^{11/12}P_*$.

For \eqref{vflow} conjugate at $b'$ and set $s=\nu\tau$,
$\mu=(b-b')/\nu\asymp\nu^{-1/2}$. In slow time test the solution against an
arbitrary unit dual force in space-time. More precisely, take
$u=e^{b'\tau}v_f$ or $e^{b'\tau}h_f$ and put $\xi=\rho$ or $w$,
respectively. For $v_f$ also use $u=e^{b'\tau}(\Om-J_0)v_f$.
The norm to estimate in slow time is $\|\xi^{-1}u\|_{L^2_s L^2(D)}$.
For $\|\xi G_*\|_{L^2_s L^2(D)}\le1$ solve the corresponding backward
problem of Lemma~\ref{par} with source $G_*$ and zero terminal data.
Before rotation the resulting test $z$ satisfies
\[
 \int \langle u,G_*\rangle_D\,\dd s
 =\int e^{b'\tau}\big(-\langle D_i,\D z\rangle_D
                   +\langle f_i,z\rangle_D\big)\,\dd\tau ,
 \qquad i=v,h ,
\]
where $z$ on the right is evaluated at $\nu\tau$. The pressure terms
vanish by solenoidality and zero wall values. The formula follows first
for smooth tests and then by Lemma~\ref{par} and the estimates below.
In particular $\sup_s\|\xi\D z\|_2\lesssim 1$ and
\[
 \sup_{s,r} r\n{z(r)}_{L^2_\theta}\lesssim\mu^{-1/4}
 \quad\text{(Stokes)},\qquad
 \sup_{s,r}\n{z(r)}_{L^2_\theta}\lesssim\mu^{-1/4}
 \quad\text{(scalar)} .
\]
Indeed integrate the derivative of $r^2\n z_{L^2_\theta}^2$ or
$\n z_{L^2_\theta}^2$ from the wall. Test tensor divergences against
$\D z$ and the remaining forces against these traces. The simultaneous
rotation of $\dv D_v$ is the divergence of the correspondingly rotated
tensor, by covariance. All test estimates therefore use just
\eqref{tens}--\eqref{force}. The slow time factor $\nu^{-1}$ in the force
cancels in its $L^1_s$ norm. Returning to $\tau$ on the left gives
\[
 \n{\wt{v_f}+\rh{h_f}}_{L^2_{b'}}
 \lesssim \nu^{-1/2}\big(\nu^{-1/6}+\mu^{-1/4}\nu^{-1/3}\big)\Dr^2
 \lesssim \nu^{-17/24}\Dr^2 .
\]
This use of an adjoint gradient at a fixed time avoids integrating the square
of a $t^{-1/2}$ bound at the origin. It proves \eqref{vflow}.

We record three consequences. The norms in the next display are in coordinate time.
\begin{equation}\label{vfder}
 \n{\wt{\partial_\tau v_f}}_{L^2_{b'}}\lesssim\nu^{17/12}P_*,
 \qquad
 \sup_\tau e^{b'\tau}\wt{v_f}\lesssim\nu^{7/6}P_*,
 \qquad
 \sup_\tau e^{b'\tau}\co{v_f}\lesssim\nu^{25/24}P_* .
\end{equation}
Indeed, undoing the exponential in \eqref{vfhigh} costs
$b\|\wt{v_f}\|_{L^2_{b'}}\lesssim\nu^{37/24}P_*$ by \eqref{vflow},
whereas the differentiated conjugate costs $\nu^{17/12}P_*$.
For the pointwise bound in $\wt\cdot$ integrate $(e^{b\tau}v_f)_\tau$ from zero,
using $\sup_{\tau>0}\sqrt\tau e^{-(b-b')\tau}\lesssim\nu^{-1/4}$.
The last bound follows by radial interpolation with \eqref{vfhigh}.

\section{The fast displacement}\label{fastx}
Write $d=\dv\eta$. Denote the linearization of \eqref{xeq} on the left by
\[
 \mathfrak L(\eta,\alpha)=
 \big((\partial_\tau-\nu\Delta)\eta-2\nu[\cT d+(d(0)+\alpha)y],
          \ \partial_\tau\alpha+4\nu(d(0)+\alpha)\big).
\]
For $\mathfrak L(\eta,\alpha)=(f,q)$ with zero data and zero displacement
wall values we use Proposition~C.1 of \CM{} in the form
\begin{align}
 E_X&\lesssim \cV(f)+\nu^{-1/2}\n q_{L^2}+\nu^{-1}\n q_\infty,\label{inv}\\
 \cV(f)&=\nu^{-3/2}\n{\wt{\partial_\tau f}}_{L^2}
       +\nu^{-1/2}\n{B_d(f)}_{L^2}+\nu^{-1}\n{I(f)}_\infty .\label{invcost}
\end{align}
The two extra amplitude terms use the scalar equation, as on p.~389.
For the a priori estimate the initial value of $f$ must vanish at
the wall. We use it for solutions with the traces in Lemma~C.8 and
$\wt{\eta_{\tau\tau}}\in L^2$. For construction by completion we use
$f(0)=q(0)=0$ and continuity in $I\times\R$, as in Proposition~C.1.
Define
\begin{equation}\label{xfast}
 (\mathfrak L+b'')(\eta_f,\alpha_f)=(-v_f,0)
\end{equation}
with the same zero conditions. Apply \eqref{inv} after multiplication by
$e^{b''\tau}$. Existence follows by the zero-initial-source assertion of
Proposition~C.1. In fact $v_f$ and $\Om v_f$ have two weighted spatial
derivatives and one weighted time derivative in space-time $L^2$ by
\eqref{vfhigh}. The trace embedding in Step~1 of Lemma~C.8 of \CM{}
gives continuity in $I$ up to time zero. In differentiating the input
use $b''<b'$ and \eqref{vflow}. Equations~\eqref{vfhigh}--\eqref{vfder} yield
\begin{equation}\label{xfhigh}
 E_X(e^{b''\tau}\eta_f,e^{b''\tau}\alpha_f)\lesssim \nu^{-1/12}P_* .
\end{equation}
It is essential here to bound the undifferentiated displacement equation
with fewer derivatives as well.

\begin{lemma}[Lower estimate for a solenoidal input]\label{low}
Let $s$ be time, $\mu\ge1$, and let $z,\beta$ have zero data, $z|_{\partial D}=0$.
Suppose
\begin{align}
 (\partial_s+\mu-\Delta)z&=2(\cT d+(d(0)+\beta)y)+f,\quad d=\dv z,\label{loweq}\\
 (\partial_s+\mu)\beta&=-4(d(0)+\beta),\qquad \dv f=0 .\nonumber
\end{align}
For all sufficiently large $\mu$, uniformly in the interval, one has
\begin{align}
 X_0:={}&\sup_s(\wt{\D z}+\sqrt\mu\wt z)
 +\n{\wt{\partial_s z}+\wt{\D^2 z}+\mu\wt z}_{L^2_s}
 \lesssim\n{\wt f}_{L^2_s},\label{lo}\\
 \sqrt\mu\n\beta_\infty+\mu\n\beta_{L^2_s}
 &\lesssim \mu^{-1/4} X_0 .\label{lob}
\end{align}
The estimates apply to energy solutions of the regularity in Proposition~C.1.
\end{lemma}

\begin{proof}
We will show that the feedback on the right in \eqref{loweq} has
$L^2_s$ norm in $\wt\cdot$ at most $o_{\mu\to\infty}(1)X_0$.
This will suffice by Lemma~\ref{par} with one rotation. We give details
of the two different estimates needed at the axis and the wall.

For disk fields the interpolation and trace inequalities used below are
\begin{equation}\label{interp}
 \wt{\D u}\lesssim\wt u^{1/2}(\wt u+\wt{\D^2 u})^{1/2},\qquad
 \co u\lesssim\wt u^{1/2}(\wt u+\wt{\D u})^{1/2}.
\end{equation}
The second follows by one-dimensional interpolation in $r$ with
values in $H^1_\theta$. For the first, work first without
angular derivatives. On the outer annulus use ordinary interpolation.
For the inner cutoff, extend to the plane and mollify on scale $h<1/8$.
The gradient of the mollification costs $Ch^{-1}\|wu\|_2$.
The difference of gradients costs $Ch\|w\D^2u\|_2$ by integrating along
segments. Indeed averages with kernel bounded by
$C R^{-2}\mathbf1_{\{|y|\le R\}}$ are uniformly bounded on $L^2(w^2\dd y)$
by Jensen and the bound of the average of $|x|^{-1}$ over $B_R(y)$ by
$C/|y|$. Absorb the cutoff error $Ch\|w\D u\|_2$, then optimize in $h$.
Apply this also to $\Om u$, commuting derivatives, to obtain \eqref{interp}.

We obtain
$\n{\wt d}_{L^2_s}\lesssim\mu^{-1/2}X_0$ and
$\n{\co d}_{L^2_s}\lesssim\mu^{-1/4}X_0$.
This controls the center value in $L^2_s$ and proves \eqref{lob} by convolution.
For the nonlocal term put $\cS F=\int_0^1 q F(qy)\,\dd q$.
Taking the divergence and using the hypothesis on $f$ gives
\begin{equation}\label{deq}
 (\partial_s+\mu-\Delta-2\cS\Delta)d=4(d(0)+\beta),\qquad
 \cS\Delta d=\frac{d_r}{r}+\frac{1}{r^2}\int_0^r\frac{\Om^2d(t,\theta)}{t}\,\dd t .
\end{equation}

Fix a smooth nonincreasing radial cutoff $\chi$ equal to one on a smaller
disk and zero near the wall. Constants indexed by $\chi$ may grow as its
transition region shrinks. We claim
\begin{align}
 \n{\chi d}_{L^2_sH^2(D)}&\lesssim_\chi X_0,\label{d2}\\
 \n{\chi d}_{L^2_sH^1(D)}+\n{\chi\Om d}_{L^2_sH^1(D)}
 &\lesssim_\chi \mu^{-1/4}X_0 .\label{d1}
\end{align}
For \eqref{d2}, the equation for $\chi d$ has a right side of
$L^2_sL^2(D)$ norm at most $C_\chi X_0$. In the commutator with
$\cS\Delta$ the integral has factor $\chi(r)-\chi(t)$, so $r$ is
bounded away from zero. Use
$|\Om^2d|/t\le|\D\Om d|$ at radius $t$ and
$\n{\wt{\D d}}_{L^2_s}\lesssim X_0$.
The other terms involve at most first derivatives of $d$.
Test with $-\Delta(\chi d)$. We have
for $A_F(r,\theta)=\int_0^r t F(t,\theta)\dd t$ the identity
\[
 \Rea\langle\cS F,F\rangle
 =\tfrac12\n{A_F(1)}_{L^2_\theta}^2+
    \int_0^1 r^{-3}\n{A_F(r)}_{L^2_\theta}^2\,\dd r\ge0 .
\]
Integrate by parts first for smooth $F$, then use the boundedness
of $\cS$ on $L^2(D)$ by dilation and take limits.
Elliptic regularity gives \eqref{d2}.

To prove \eqref{d1} use each angular coefficient $d_n$ in the original
equation \eqref{deq}. The spatial operator on it is
\[
 -d_n''-3d_n'/r+n^2 d_n/r^2+2n^2 r^{-2}F_n,\qquad
 F_n(r)=\int_0^r d_n(t)\,\frac{\dd t}{t}\quad(n\ne0).
\]
The last term is omitted for $n=0$. Test with $\chi^2\overline{d_n}\,r$.
The nonlocal contribution is
$n^2\int_0^1\chi^2(|F_n|^2)'\dd r\ge0$.
The extra drift $-2d_n'/r$ relative to the usual Laplacian contributes
$\chi(0)^2|d_n(0)|^2+\int_0^1(\chi^2)'|d_n|^2\dd r$.
The cutoff error here is at most $C_\chi\|d_n\|^2_{L^2(r\dd r)}$.
For the ordinary Laplacian absorb half the localized gradient energy
and pay the same type of cutoff error. Multiply by $1+n^2$ and sum.
Only $n=0$ sees the forcing. Integration in time, the center estimate and
$\n{\wt d}_{L^2_s}\lesssim\mu^{-1/2}X_0$ give \eqref{d1}.
These calculations require no boundary condition for $d$.
They are valid by finite angular truncation and interior Sobolev integration
by parts. For $n\ne0$, $F_n(0)=0$ follows also from integrability of
$\Om d/r$ in $\dd r$.

Set $p=\chi d$. By $w\in L^3(D)$, interpolation in two space
dimensions and H\"older in time, \eqref{d2}--\eqref{d1} give
\[
 \n{w\D p}_{L^2_sL^2(D)}
 \lesssim \n{\D p}_{L^2_s L^2(D)}^{1/3}
          \n{\D p}_{L^2_s H^1(D)}^{2/3}
 \lesssim_\chi \mu^{-1/12}X_0 .
\]
On $r\ge\delta$ use $|\Om^2p|/r\le|\D\Om p|$ and \eqref{d1}.
On $r<\delta$ use $|\Om^2p|/r\le r|\D^2p|+|\D p|$, with
$wr\le\sqrt\delta$. Taking $\delta=\mu^{-1/4}$ gives
\[
 \n{w\Om^2p/r}_{L^2_sL^2(D)}
 \lesssim_\chi (\delta^{-1/2}\mu^{-1/4}+\sqrt\delta+\mu^{-1/12})X_0
 \lesssim_\chi \mu^{-1/12}X_0 .
\]
The first bound of Lemma~C.7 of \CM{} now gives
$\n{\wt{\cT p+p(0)y}}_{L^2_s}\lesssim_\chi\mu^{-1/12}X_0$.
Equivalently use the radial formula $(p-p(0))/r$ and the tangential formula
$r^{-1}\int_0^r\Om p(t,\theta)\dd t/t$ for $\cT p$ and Hardy's inequality.

Finally take $\chi=1$ up to $1-\epsilon$ and vanishing near one,
$0<\epsilon<1/2$. In $\cT((1-\chi)d)$ the radial part is
$(1-\chi)d/r$. The tangential primitive and its angular derivative are
bounded in flat $L^2$ by $C\epsilon\wt{\D d}$, by the interval length
and $|\Om^2 d|\le r|\D\Om d|$. This constant is independent of $\chi$.
In particular, no derivative of the cutoff enters the wall estimate.
Combining the two regions and \eqref{lob} gives
\[
 \|\wt{\cT d+(d(0)+\beta)y}\|_{L^2_s}
 \le (C\epsilon+C_\chi\mu^{-1/12})X_0 .
\]
Fix $\epsilon$ first and then take $\mu$ large to absorb this term
in the estimate from Lemma~\ref{par}. This proves
\eqref{lo}--\eqref{lob}.
\end{proof}

Apply the lemma to \eqref{xfast} with $s=\nu\tau$, $\mu=b''/\nu$,
$f=-v_f/\nu$. Its right side is bounded by
$C\nu^{-1/2}\nu^{25/24}P_*$ by \eqref{vflow}. It follows that
\begin{align}
 Y_f:={}&\sup_\tau(\wt{M_f}+|\alpha_f|)
    +\sqrt\nu\n{B_d(\eta_f)}_{L^2}
    +\nu^{-1/2}\n{\wt{\partial_\tau\eta_f}+b''|\alpha_f|}_{L^2}
    \lesssim \nu^{13/24}P_*,\label{xflo}\\
 \cV(b''\eta_f)&+\nu^{-1/2}\n{b''\alpha_f}_{L^2}
          +\nu^{-1}\n{b''\alpha_f}_{L^\infty}
 \lesssim\nu^{1/24}P_* . \label{return}
\end{align}
Indeed, $\cV(b''\eta_f)\lesssim\nu^{-1/2}Y_f$ by
$I(\eta_f)\lesssim\wt{M_f}$ and \eqref{invcost}.
In slow time the two scalar terms in \eqref{return} are
$\mu\n\beta_{L^2_s}+\mu\n\beta_\infty
\lesssim(\mu^{-1/4}+\mu^{1/4})X_0$ by \eqref{lob}.
The term $B_d(\eta_f)$ includes the $L^2(D)$ norm of the displacement,
which is covered by the $\mu z$ bound in \eqref{lo}.
Thus subtracting the fast solution introduces small sources in both
equations of the regular pair.

\section{Closing the estimates}\label{closing}
Use the following three nonnegative quantities on the current interval.
In the regular coordinate pair $E_X$ includes the amplitude derivative.
\begin{align*}
 N_f={}&\nu^{-11/12}\big(E_v(e^{b\tau}v_f,e^{b\tau}\pi_f)
                                      +E_h(e^{b\tau}h_f)\big)
       +\nu^{-25/24}\n{\wt{v_f}+\rh{h_f}}_{L^2_{b'}}\\
      &+\nu^{1/12} E_X(e^{b''\tau}\eta_f,e^{b''\tau}\alpha_f)
                              +\nu^{-13/24} Y_f,\\
 N_v={}&\nu^{-1}(E_v(v_g,\pi_g)+E_h(h_g)),\qquad
 N_X=E_X(\eta_g,\alpha_g),\qquad N_*=N_f+N_v+N_X .
\end{align*}
All the fast problems are defined from the actual solution, before any
smallness assumptions on these numbers are used.
Assume temporarily $N_*+\nu^{-7/8}\Dr\le k$ for $k$ sufficiently small.

\subsection{Bounds used in products}
We retain some smallness of the fast contribution in all products.
More precisely, write
\[
 N_0=N_v+N_X+\nu^{1/96}N_f .
\]
We collect estimates with constants independent of the bootstrap size.
Put $\lambda=\min(1,\nu\tau)$, $m=\co M+|\alpha|$,
$h_1=\co{\D M}$ and $h_2=\wt{\D^2 M}$.
Then
\begin{align}
 m&\lesssim N_0(\lambda^{3/4}+\nu^{17/48}),&
 h_1&\lesssim N_0(\lambda^{1/4}+\nu^{1/16}),\label{m1}\\
 h_2&\lesssim N_0(1+\nu^{-3/32}e^{-b''\tau}),&
 \co v&\lesssim\nu N_0,\quad
 \wt{\D v}+\rh{\D h}\lesssim N_0(\nu+\nu^{29/32}e^{-b'\tau}).\label{m2}
\end{align}
Indeed $\wt{M_g}+|\alpha_g|\lesssim N_X\lambda$ by the initial values
and the time derivatives in $E_X$. Apply \eqref{interp} twice to each
$M_j$ using the second derivative supremum.
For the fast part the two powers are
$(3/4)(13/24)-(1/4)(1/12)=37/96$ and
$(1/4)(13/24)-(3/4)(1/12)=7/96$.
Both allow the loss of $1/96$ in passing from $N_f$ to $N_0$.
For the unmodified energy bounds this loss replaces $-1/12$ by
$-3/32$ and $11/12$ by $29/32$.
The velocity bounds follow from \eqref{vfder} with $N_f$ on the right,
which follows from the definition of $N_f$ by the same two integrations.
In particular \eqref{xsmall} holds with a fixed multiple of $N_*$,
so all preceding estimates apply, and
\begin{equation}\label{nf}
 N_f\lesssim P_*=\nu^{-7/4}\Dr^2 .
\end{equation}
A useful consequence of \eqref{m1} is
\begin{equation}\label{discount}
 \sup_\tau e^{-\sigma\tau}m\lesssim N_0\nu^{17/48}
 \quad\text{for every fixed positive multiple $\sigma$ of $b$.}
\end{equation}

Here are further integral bounds for use in the mean and coordinate equations.
All norms below are unweighted in time, unless a weight is indicated.
\begin{align}
 \n{\wt{\D v}+\rh{\D h}+\wt v}_{L^2}&\lesssim\sqrt\nu N_0,
 &\n{\wt{\partial_\tau v_f}+\wt{\D\pi_f}}_{L^2_{b'}}
     &\lesssim\nu^{17/12} N_f,\label{vi}\\
 \n{\wt{\D^2 v_f}+\rh{\D^2 h_f}}_{L^2_b}
 &\lesssim\nu^{5/12}N_f,
 &\n{\sum_{j=0}^2\wt{\D^j M}+|\alpha|}_{L^2}
     &\lesssim\nu^{-1/2}N_0,\label{xi}\\
 \n{\wt{\D^3 M_f}}_{L^2_{b''}}&\lesssim\nu^{-7/12}N_f,
 &\n{\wt{M_\tau}+|\alpha_\tau|}_{L^2}
     &\lesssim\sqrt\nu N_0 .\label{xi2}
\end{align}
For the scalar, $\wt h\lesssim\rh{\D h}\lesssim\rh{\D^2 h}$ for zero
wall values. The first follows by integrating $(r|h|^2)'$ in flat measure
and $|\Om h|\le r|\D h|$. For the second use
$\|\D h\|_2^2\le\|w h\|_2\rh{\Delta h}$ and the first inequality.
For the regular parts use the lower derivative bounds following (23.6).
For the fast parts in \eqref{vi} and the second part of \eqref{xi}
the duration costs at most $C\nu^{-1/4}$ times the corresponding
weighted supremum, with the higher bound
$C\nu^{-1/12}N_f\le C\nu^{-3/32}N_0$ for derivatives of $M_f$ through order two.
For the last bound of \eqref{xi2} the conjugated fast derivatives have
supremum $C\nu^{11/12}N_f$ after removing $e^{b''\tau}$.
For $b''(M_f,\alpha_f)$ interpolate the bound $\nu^{13/24}N_f$
with $C\nu^{-1/12}e^{-b''\tau}N_f$ for the pair before multiplication,
taking one quarter of the latter. The $L^2$ cost after multiplication
is $C\nu^{61/96}N_f\le C\nu^{5/8}N_0$.
For the higher derivatives we use the product estimates
\begin{align}
 \sup_\tau m h_2&\lesssim N_0^2,\qquad
 \n{m\wt{\D^3 M}}_{L^2}\lesssim\nu^{-1/2}N_0^2,\label{tame1}\\
 \n{m(\wt{\D M_\tau}+|M_\tau(0)|)}_{L^2}
 &\lesssim\sqrt\nu N_0^2 .\label{tame2}
\end{align}
For $M_\tau$ each entry has zero disk integral by the wall condition
on $\eta_\tau$. Hence $|M_\tau(0)|\lesssim\wt{\D M_\tau}$ by integrating
along rays and averaging over the disk. The same argument and
$\n{\Om M_\tau}_2\le\n{r\D M_\tau}_2$ give the weighted Poincar\'e
bound $\wt{M_\tau}\lesssim\wt{\D M_\tau}$ used for the regular part
of \eqref{xi2}. In \eqref{tame1}--\eqref{tame2}
use the energy for the regular part. To see explicitly how the large
derivative is handled, write $\widetilde M_f=e^{b''\tau}M_f$. Then
\begin{align*}
 \n{m\wt{\D\partial_\tau M_f}}_{L^2}
 &\le \|e^{-b''\tau}m\|_\infty
           \n{\wt{\D\partial_\tau\widetilde M_f}}_{L^2}
     +b''\|m\|_\infty\n{\wt{\D M_f}}_{L^2}\\
 &\lesssim N_0 N_f
       \big(\nu^{17/48}\nu^{1/2-1/12}+\nu^{13/24}\big)
 \lesssim \sqrt\nu N_0^2 .
\end{align*}
In the first term use \eqref{discount} and the conjugated energy,
in the second use $\sqrt\nu\n{B_d(\eta_f)}_{L^2}\le\nu^{13/24}N_f$.
The two products in \eqref{tame1} have the same gain
$\nu^{17/48-3/32}$ on the fast part and no time derivative of the
exponential.

\subsection{The fluctuation and the regular mean}
For $M_i=A_X\partial_i M$ set
\[
 q_\eta=\sum_{i,j=1}^2 G_{ij}\big(\operatorname{tr}(M_i M_j)
                 -\operatorname{tr}(M_i)\operatorname{tr}(M_j)\big).
\]
The coordinate terms in (23.10) of \CM{} are
\begin{align*}
 S_{c,h}&=-\gamma\cdot\D V_h+(\D\gamma-(\dv\gamma)I)V_h
   +(2\nu/a)\sum_{i,j}G_{ij}C_X^{-1}(\partial_i C_X)\partial_j V_h,\\
 S_{c,3}&=-\dv(\gamma V_3)-(\nu/a)q_\eta V_3+
     (2\nu/a)\sum_{i,j}G_{ij}(\partial_i\log J)\partial_j V_3.
\end{align*}
The first derivative coefficients have $\co\cdot$ norm
$O(\nu(h_1+m))$ and the zeroth order ones have $\wt\cdot$ norm
$O(\nu(h_2+h_1^2+m))$. Indeed
$\co\gamma\lesssim\nu(h_1+m)$,
$\wt{\D\gamma}\lesssim\nu(h_2+h_1^2+m)$ by \eqref{xeq} and dilation.
Here $\wt{\D^j\cT p}\lesssim_j\wt{\D^{j+1}p}$ follows by integrating
$q^{j-1/2}$ in the definition of $\cT$.
The mixed terms in (23.8) are
\[
 S_{m,h}=-2(J/a)C_X^{-1}(\D(C_Xv))V_h-(h/a)\partial_z V_h,\qquad
 S_{m,3}=-(h/a)\partial_z V_3-a^{-1}V_h\cdot\D h .
\]
Use the $H^1_\theta$ algebra, \eqref{angular} and \eqref{tr0}.
In the last term $r\partial_z$ costs
$\rh{\D h}\sup_{r,\theta}\n{\partial_z V_h}_{L^2_z}$.
These give
\begin{equation}\label{mixed}
 \n{S_c+S_m}_\Y
 \lesssim \nu(h_1+m) B+
 \big(\nu(h_2+h_1^2+m)+\wt{\D v}+h_1\wt v+\rh{\D h}\big) S_* .
\end{equation}
For the coefficient of order $\nu N_0$ use $S_*\lesssim B$ from the
wall and \eqref{angular}. For the larger terms use
$\n{S_*}_{L^2_{2b-b''}}\lesssim\nu^{-3/8}\Dr$ by
$S_*=(AB)^{1/2}$, \eqref{lin} and $2b-b''<3b/2$.
The resulting power is $29/32-3/8=17/32>1/2$.
Thus \eqref{ddef} and \eqref{q} give
\begin{equation}\label{bootD}
 \Dr\le\delta_n+C N_0\Dr+C\nu^{-7/8}\Dr^2 .
\end{equation}

For clarity, the mean equations of \CM{}, pp.~338--340, are
\begin{align*}
 (\partial_\tau-\nu\Delta)v+\D\pi
 &=F_v+\nu(G/a-I):\D^2 v+(I-G/(aJ))\D\pi-\gamma\cdot\D v\\
 &\quad +(\D\gamma-(\dv\gamma)I)v
     +(2\nu/a)\sum G_{ij}C_X^{-1}(\partial_i C_X)\partial_j v
     -a^{-1}A_X(\D(C_Xv))v,\\
 (\partial_\tau-\nu\Delta)h
 &=F_h+\nu(G/a-I):\D^2h-\gamma\cdot\D h .
\end{align*}
Subtract \eqref{vf}. The additional forces $b(v_f,h_f)$ cost
$C\nu^{37/24}N_f$ by \eqref{vflow} in $L^2$ of $(\wt\cdot,\rh\cdot)$.
We check the other terms in these norms.
The second derivatives and pressure gradient have factors $O(m)$
after including $\nu$ on second derivatives. Use the energy on the
regular part and \eqref{discount} with \eqref{vi}--\eqref{xi} on the
fast part. Their cost is $C\nu^{3/2}N_0^2$.
All first derivative terms have coefficients bounded by $C\nu N_0$
in $\co\cdot$, using $\co v\lesssim\nu N_0$ also in the convection.
Use \eqref{vi}. For $\D\gamma$ use
$\n{\wt{\D\gamma}}_{L^2}\lesssim\sqrt\nu N_0$ by \eqref{xi},
$\n{h_1^2}_{L^2}\lesssim N_0\n{\wt{\D M}+\wt{\D^2 M}}_{L^2}$
and \eqref{m1}. Pair this with $\co v$.
The remaining quadratic velocity product with derivative on $C_X$ is
bounded by $C h_1\co v\wt v$. Apply Lemma~23.8 of \CM{} and the scalar
estimate of Lemma~\ref{par}, with the actual mean data, to obtain
\begin{equation}\label{bootv}
 N_v\lesssim \delta_a/\nu+\nu^{1/24}N_f+N_0^2.
\end{equation}

\subsection{The regular coordinate equation}
Put $d=\dv\eta$, $e=g-2-2d$, $K_1=C_X/a-I$.
The exact residual in \eqref{xeq} gives
\begin{align}
 \mathfrak L(\eta_g,\alpha_g)&=
  (-v_g-K_1 v+\nu\mathcal R+b''\eta_f,\quad
              4\nu\alpha^2/a-2\nu e(0)+b''\alpha_f),\label{reg}\\
 \mathcal R&=(G/a-I):\D M+
 2(B_X/a-I)[\cT d+(d(0)+\alpha)y]\nonumber\\
 &\hspace{15mm}+(B_X/a)[\cT e+(e(0)-2\alpha^2/a)y].\nonumber
\end{align}
The first contraction denotes $(G/a-I):\D^2\eta$.
We detail the estimates since simply substituting the full coordinate
energy in Lemma~23.10 of \CM{} would give a loss.
For a smooth function of $(M,\alpha)$ vanishing to second order, such as
$e$ or $\alpha^2/a$, its spatial derivatives of orders one through three
cost, in $\wt\cdot$, at most a constant times
\[
 m\wt{\D M},\qquad m h_2+h_1\wt{\D M},\qquad
 m\wt{\D^3 M}+h_1 h_2+h_1^2\wt{\D M}.
\]
These follow by the product rule in $H^1_\theta$ at each radius.
For one spatial and one time derivative the bound is
$C(m\wt{\D M_\tau}+h_1(\wt{M_\tau}+|\alpha_\tau|))$.
The time derivative of a quadratic center value costs
$Cm(|M_\tau(0)|+|\alpha_\tau|)$. For a first-order coefficient
vanishing at zero, remove $m$ on its highest derivative.

It follows that
\begin{equation}\label{rest}
 \n{I(\mathcal R)}_\infty+\sqrt\nu\n{B_d(\mathcal R)}_{L^2}
             +\nu^{-1/2}\n{\wt{\partial_\tau\mathcal R}}_{L^2}
 \lesssim N_0^2 .
\end{equation}
In detail, $I$ uses at most $m h_2$, $h_1^2$ and products of the
lower quantities in \eqref{m1}, by the dilation bound and
$\co{\cT d}\lesssim h_1$. For $B_d$ the highest term is
$m\wt{\D^3 M}$, and derivatives on distinct factors use
$h_1 h_2$ or $(h_1+m)^2(\wt{\D M}+h_1+m)$.
When two derivatives hit the prefactor of a drift, use
$(h_2+h_1^2)(h_1+m)$.
In time the highest terms are bounded by \eqref{tame2} and
$m|\alpha_\tau|$. All other terms use
$(h_1+m)(\wt{M_\tau}+|\alpha_\tau|)$.
Thus \eqref{xi}--\eqref{tame2} imply \eqref{rest}.
The scalar quadratic terms cost $C\nu m^2$ pointwise, with
$\|m\|_{L^2}\lesssim\nu^{-1/2}N_0$ by \eqref{xi}.

For the remaining product, $K_1$ has $\co\cdot$ norm $O(m)$ and
its first spatial derivative has $\co\cdot$ norm $O(h_1)$.
In the supremum of $I(K_1v)$ use $m\wt{\D v}$ and $(m+h_1)\co v$.
In the $B_d$ integral use
\[
 C\big(m(\wt v+\wt{\D^2 v})+h_1\wt{\D v}+(h_2+h_1^2)\co v\big)
\]
and for the time derivative use
$C(m\wt{v_\tau}+(\wt{M_\tau}+|\alpha_\tau|)\co v)$.
In each of the three bounds the factor $m$ on the fast velocity term
absorbs $\nu^{-3/32}$ by \eqref{discount}. Therefore
$\cV(K_1v)\lesssim N_0^2$. The source at $\tau=0$ in \eqref{reg}
is $(-v(0),0)$ with zero wall value as required. Applying \eqref{inv}
and \eqref{return} proves
\begin{equation}\label{bootx}
 N_X\lesssim N_v+\nu^{1/24}N_f+N_0^2.
\end{equation}

\paragraph{Bootstrap.}
Take $k$ small enough in the preceding arguments. Equations
\eqref{bootD}, \eqref{nf}, \eqref{bootv}, \eqref{bootx}, in this order,
give
\begin{equation}\label{closure}
 \Dr\le 2\delta_n,\qquad N_f\lesssim \nu^{-7/4}\delta_n^2,\qquad
 N_0\lesssim \delta_a/\nu+\nu^{1/96}\nu^{-7/4}\delta_n^2 .
\end{equation}
In the last estimate absorb $CN_0^2$ after substitution.
In particular $N_*\lesssim\delta_a/\nu+\nu^{-7/4}\delta_n^2$.
When $\delta_a=0$, the small factor in $N_0$ persists even at
$\delta_n=c\nu^{7/8}$. We will use it in comparing with the flat evolution.
Since $2(7/8)=7/4$, the bootstrap improves strictly for sufficiently
small $c$ in \eqref{size}. Neither the length of the interval nor a
frequency cutoff enters this choice.

\section{Continuation and general initial data}\label{continue}
There is a local issue because \eqref{xfhigh} permits the full $E_X$ to be
large. We give the continuation argument at fixed $\nu$.

\begin{lemma}[Restart of the map]\label{restart}
In physical time let $m_0(t,x)$ be a smooth prescribed horizontal mean
vanishing at the wall, with the regularity of Proposition~C.10 of \CM{}.
A solution of the coordinate equations can be continued past a finite endpoint
if its full $E_X$ is finite up to that time and
$\sup_t(\co M+\co{\D M}+|\alpha|)$ is sufficiently small there.
\end{lemma}
\begin{proof}
In this proof take all time derivatives in physical time. Since $a$ stays
close to one, this changes the norms by bounded factors.
We need the conclusions of Lemma~C.8 of \CM{} beyond its small-energy
hypothesis. Write $H^j_w$ for the space with weight $w$ on each derivative
of order at most $j$ in $L^2(D)$. Finite energy gives
$(\eta,\Om\eta)\in H^1_tH^2_w\cap L^2_tH^4_w$ on the finite interval.
Apply $H^1_tL^2_w\cap L^2_tH^2_w\subset C_tH^1_w$ (Step~1 of that lemma)
to derivatives of orders zero through two to obtain $C_tH^3_w$ traces.
In particular $M$ is continuous in $H^2(D)$, whence the equation
$a_t=4\nu-2\nu a g(0)$ gives $a\in C^1$ up to the endpoint.

Put $R_*=\cT g+(g(0)-2/a)y$. Differentiating the physical-time equation
gives
\begin{align*}
 \eta_{tt}={}&\nu(G_t:\D M+G:\D M_t-M_t R_*+B_X\partial_t R_*)\\
             &-(\partial_t m_0)(t,X)+(\D_x m_0)(t,X)\eta_t .
\end{align*}
Here $\co{R_*}$ is bounded and
\[
 \wt{\partial_t R_*}\lesssim
 \wt{\D M_t}+\wt{M_t}+|M_t(0)|+|a_t|.
\]
Indeed $M\in H^1_t H^1_w$, and evaluation at the center commutes with
the time derivative by the radial trace argument of Step~2 there.
Use the wall condition as in \eqref{tame2} to control $M_t(0)$.
The chain rule and dilation bound now give $\wt{\eta_{tt}}\in L^2_t$.
Applying the same trace embedding to $(\eta_t,\Om\eta_t)$ gives
$C_tH^1_w$ up to the endpoint. Each side of the displacement equation
is continuous in $I$, since $\D\cT g$ uses only second derivatives of $g$.
Taking the wall trace at $t_1$ gives
$(G:\D M+B_X R_*)|_{\partial D}=0$. This derivation used only finiteness
of the higher norms.

For the local contraction write $Z=(\eta,\alpha)$ and use the space
$\mathcal E$ of p.~389, equivalent to $E_X$, and the source norm on the
right of \eqref{inv}, denoted by $\mathcal F$. We include the continuous
traces just described in $\mathcal E$ and require sources to be continuous
in $I\times\R$. Completeness follows as on pp.~388--389 of \CM{}.
In physical time the equation takes the form
\[
 \mathfrak L_t Z=\mathcal N(Z)+(-m_0(t,y-\eta),0)
\]
where $\mathfrak L_t$ uses $\partial_t$. The displacement component of
$\mathcal N$ is $\nu\mathcal R$ in \eqref{reg} with
$G/a-I,B_X/a-I,B_X/a$ replaced by $G-I,B_X-I,B_X$ respectively.
Its scalar component is $-4\nu\alpha d(0)-2\nu a e(0)$.
Continue the old solution provisionally across $t_1$ by
$Z^a(t_1+x)=3Z(t_1-x)-2Z(t_1-2x)$.
The coefficients satisfy $3-2=1$ and $-3+4=1$, so both traces match.
This extension has finite $\mathcal E$ and $\n{\wt{\eta^a_{tt}}}_{L^2}$.
Its defect
$\mathcal N(Z^a)+(-m_0(t,y-\eta^a),0)-\mathfrak L_t Z^a$
vanishes at $t_1$ in $I\times\R$ by the equation for the old traces.
Its $\mathcal F$ norm tends to zero with the length $h_*$ of the new
interval by continuity and absolute continuity of the integral norms.

We verify the contraction constant for corrections of bounded $\mathcal E$
norm and zero initial value and derivative. On the resulting ball let
$K_0$ be any fixed upper bound for $\mathcal E$, possibly large, and
$\epsilon_0$ an upper bound on $m+h_1$ in \eqref{m1}.
For variations $\delta Z$ of unit norm and zero left traces we have
\begin{align*}
 \sup_t(\wt{\delta M}+|\delta\alpha|)&\lesssim\nu h_*,&
 \sup_t\wt{\D^2\delta M}&\lesssim 1,\\
 \sup_t\co{\delta M}&\lesssim(\nu h_*)^{3/4},&
 \sup_t\co{\D\delta M}&\lesssim(\nu h_*)^{1/4}.
\end{align*}
The first line follows by integration and the energy, the second by
\eqref{interp}. Thus $\epsilon_0$ can be kept small on the ball.
For the derivative along any segment in this ball we claim, for $h_*\le1$,
\[
 \|\delta\mathcal N\|_{\mathcal F}
 \le C\epsilon_0+C_{\nu,K_0}\big((\nu h_*)^{1/4}+\sqrt{h_*}\big).
\]
For the supremum of $I$ the top term is a coefficient of size
$O(\epsilon_0)$ times $\nu\wt{\D^2\delta M}$.
For the integral of $B_d$ the corresponding term has
$\nu\wt{\D^3\delta M}$, and for the time derivative it has
$\nu\wt{\D\delta M_t}$, including the center estimate.
Their normalized costs are at most $C\epsilon_0$. The same estimates
apply under $\cT$ by the dilation inequality. A variation on the prefactor
instead gains at least $(\nu h_*)^{1/4}$ multiplying an energy term
bounded in terms of $\nu,K_0$. The remaining differentiated spatial products
in the integral term contain at most $\D^2 M$ on one factor and $\D M$
on the others, so use their supremum bounds and $\sqrt{h_*}$.
In the supremum term they contain at most first derivatives of $M$ and
use the small variation bound. The lower time products have $M_t$ or
$\alpha_t$ times at most first spatial derivatives of $M$ and use
$\sqrt{h_*}$ again. Scalar terms use just the small variation of
$M,\alpha$. This proves the claim.

The variation of $m_0(t,y-\eta)$ has $\mathcal F$ norm
$O_{\nu,K_0,m_0}(\sqrt{h_*}+h_*)$ by the chain rule in Step~2 of
Lemma~C.9. The argument of $m_0$ remains in the disk since the maps
fix the circle and are $C^1$ close to the identity.
On the closed unit ball of corrections define
\[
 z\longmapsto\mathfrak L_t^{-1}
 \big[\mathcal N(Z^a+z)+(-m_0(t,y-\eta^a-z_\eta),0)-\mathfrak L_t Z^a\big],
\]
where $z_\eta$ is the displacement component. The source is continuous
in $I\times\R$ and vanishes at $t_1$ for every such $z$, so
Proposition~C.1 gives both zero traces of the output. First take
$\epsilon_0$ small relative to the inverse bound. Then take $h_*$
small at fixed $\nu,K_0,m_0$ so that the Lipschitz constant is at most
$1/2$ and the image of zero has norm at most $1/2$.
The fixed point extends the solution with the two matching traces.
Local uniqueness follows from the same difference estimate.

\end{proof}

\paragraph{Application to the solution.}
Start with smooth compatible physical data. Proposition~C.10 starts the actual
map since $\|(P_0h_0)_h\|_{H^2}\le c\nu$.
The small initial traces follow from Lemma~23.1 and zero initial values
of the fast fields. On a smooth physical interval the pullbacks have
$C_\tau H^2\cap L^2_\tau H^3$ regularity by the coordinate traces.
The velocity and pressure equations hold in distributions by the
Sobolev chain rule, or by the smoothing of Lemma~C.11, Steps~1--2.
Indeed the full coordinate norm is finite on each such compact interval,
the maps are close to the identity in $C^1$, and inverse matrices stay
bounded. The smoothing preserves the wall, converges in the coordinate
energy and gives the same convergence of the pullbacks in
$C H^2\cap L^2 H^3$ at matched physical times. One uses the projected
linear estimate on the regular map, as in Lemma~\ref{linlem}.
The graph terms are finite already at fixed viscosity by the slice
bound on $H^1$ applied to second derivatives. No bound on a resolvent
for a map with large $E_X$ is being assumed.
The fast velocities are continuous in their energy trace norms by the
weighted heat and Stokes estimates and approximation of the sources.
The coordinate trace argument above and the inverse for the fast pair
give the same assertion for the displacements. This verifies continuity
in the interval endpoint in the bootstrap leading to \eqref{closure}.

If a finite endpoint is approached, \eqref{closure} gives a finite full
coordinate energy at fixed $\nu$ and the small suprema of Lemma~\ref{restart}.
For physical continuation,
$\int\|u(t)\|_\infty^2\dd t<\infty$ up to this endpoint.
Indeed use \eqref{tr0} for $V$ and \eqref{m2} for $v$.
For $h$ one may recover the ordinary $L^\infty H^1\cap L^2 H^2$
bound at fixed viscosity. Indeed
$\n{F_h}_{L^2(D)}\lesssim \n{\dv R_3}_2+\n{R_3}_2\lesssim AB$
by Lemma~23.7 of \CM{} and \eqref{tr0}. Only bounded $J,\D J$ are
needed here. In particular the unweighted space-time norm of $F_h$
is finite since $A\in L^\infty$, $B\in L^2$.
Test the scalar equation with $-\Delta h$,
absorbing the small coefficient of $\nu\D^2h$. The drift has size $O(k\nu)$.
Then use $H^2(D)\subset L^\infty(D)$.
The Stokes continuation argument on p.~344 of \CM{} therefore extends
the physical solution, and Lemma~\ref{restart} extends its coordinates.
The fast linear problems extend uniquely from their original inputs.
This rules out a finite endpoint.

The first estimate of \eqref{comparison} follows from \eqref{lin},
bounded Jacobians and $a\ge1/2$. At fixed viscosity
$v,h$ are square integrable in time in $L^2$ with square integrable
time derivatives there. For $h$ use its unweighted equation just estimated.
The pair $\eta,\alpha$ also has these properties by $E_X$ and the wall
values. They all tend to zero in $L^2$ as $\tau\to\infty$.
The change of variables and the Lipschitz bound on $W$ give the asserted
return.

\section{Returning to the physical disk}\label{physical}
In the rest of the paper, $s=\nu t$ denotes slow time unless specified
otherwise. We use $y$ also for the physical disk argument. Write
$P_0u=(\nu m,W+q)$, $u^a=(\nu m_a,W+q_a)$,
$U'=\nn u$, $T=P_0(U'_h\otimes U'_h)$ and $T_3=P_0(U'_h U'_3)$.
Here $m$ denotes the scaled mean velocity, distinct from the coefficient
size of Section~\ref{closing}. Averaging the equations in divergence form gives
\begin{align}
 (\partial_s+\St)m&=-\pr\dv(m\otimes m)-\nu^{-2}\pr\dv T,\label{mh}\\
 (\partial_s+\Ht)q&=2y\cdot m-\dv(mq)-\nu^{-1}\dv T_3.\label{mq}
\end{align}

\paragraph{The mean-only map.}
The comparison solution starts with the same mean and evolves
with both stresses zero. With the disk operators of Section~\ref{damped},
its equations are
\begin{equation}\label{mean}
 (\partial_s+\mathcal A)m_a=-\mathbb P(m_a\cdot\nabla m_a),\qquad
 (\partial_s+\mathcal L)q_a=-m_a\cdot\nabla(W+q_a).
\end{equation}
We record the elementary regularity and dependence needed later. Both initial
values are small in $H^2$ by \eqref{size} after scaling. For $\alpha=7/8$, the two
fractional domains $D(\mathcal A^\alpha),D(\mathcal L^\alpha)$ embed into
$H^{7/4}(D)$ by interpolation and elliptic regularity, hence into $L^\infty\cap
W^{1,6}$. Denote their product by $Z$. For either operator $L$ the spectral
theorem gives
$\n{L^\alpha e^{-sL}}_{2\to2}\lesssim s^{-\alpha}e^{-\kappa s}$ for some
$\kappa>0$. Products $f\cdot\nabla g$ map $Z\times Z$ boundedly to $L^2$ in the
respective components. Thus in the time norm $\sup_s e^{\kappa s/2}\n{\cdot}_Z$
the Duhamel bilinear maps are bounded, as is the linear map from $m_a$ to the
response to $-m_a\cdot\nabla W$. Eliminate that triangular linear term by
substitution. The resulting equation has the form $Y=L_0Y_0+\mathcal B(Y,Y)$ with
bounded linear and bilinear maps. Contraction gives a small solution, Lipschitz in
the $Z$ data, with quadratic remainder. Differentiating in the data is justified
by the Neumann series for $I-\mathcal B(Y,\cdot)-\mathcal B(\cdot,Y)$. In
particular
\[
 \sup_s\big(\n{m_a}_\infty+\n{\nabla q_a}_6\big)\lesssim c.
\]
In addition, \eqref{m2} and \eqref{closure} imply
\begin{equation}\label{msmall}
 \sup_s\n m_\infty\lesssim N_0
 \lesssim \delta_a/\nu+\nu^{1/96}\nu^{-7/4}\delta_n^2 .
\end{equation}

\paragraph{Two stress bounds.}
Put
\[
 B_h(V)=\n{V_h}_{L^2_r H^{1,0}},\qquad B_r(V)=\n{V_r}_m .
\]
By Lemma~\ref{split}, \eqref{vrmodal} and \eqref{closure},
\begin{equation}\label{horizontal}
 \n{B_r(V)+\nu^{1/6} B_h(V)}_{L^2_b}\lesssim\delta_n .
\end{equation}
Define for disk tensors
\[
 \trc(T)=\sup_{\psi\ne0}\frac{|\langle T,\psi\rangle|}
 {\n{\psi}_{2}^{1/2}\n{\psi}_{H^1(D)}^{1/2}}
\]
using smooth test tensors. Then
\begin{align}
 \trc(T(s))&\lesssim B_h(V(\tau(s/\nu)))^2,\qquad
 \int_0^\infty\trc(T)\,\dd s\lesssim\nu^{2/3}\delta_n^2,\label{dual}\\
 \n{(T,T_3)}_{L^2_sL^2(D)}&\lesssim\nu^{1/8}\delta_n^2 .\label{phys}
\end{align}
For the first bound change variables to the moving disk and use
$H^1_\theta\subset L^\infty_\theta$ and Cauchy--Schwarz in $z$.
Pair the resulting angular product with $\sup_r r\n{\psi\circ X}_{L^2_\theta}$.
For any $f$ this trace satisfies
$\sup_r r^2\n{f(r)}_{L^2_\theta}^2\lesssim\n{f}_{L^2(D)}\n{f}_{H^1(D)}$
by integrating $(r^2\n{f(r)}^2)'$ from zero. Composition with $X$ is
bounded on both spaces. Integrate using $\dd s=(\nu/a)\dd\tau$ and
\eqref{horizontal}. For \eqref{phys} use \eqref{tr0} and
$\n{A S_*}_{L^2}\lesssim\nu^{-3/8}\delta_n^2$ from the proof of \eqref{q}.

\paragraph{Duhamel estimates.}
Define $K_\sigma T=-e^{-\sigma\St}\pr\dv T$ for $\sigma>0$,
and zero otherwise. For some $\kappa>0$ we have
\begin{equation}\label{kernel}
 \n{K_\sigma T}_3\lesssim e^{-\kappa\sigma}\sigma^{-11/12}\trc(T),
 \qquad
 \n{K_\sigma T}_3\lesssim e^{-\kappa\sigma}\sigma^{-2/3}\n T_2 .
\end{equation}
Indeed the dual estimate
$\n{e^{-\sigma\St}\pr g}_2\lesssim
 e^{-2\kappa\sigma}\sigma^{-1/6}\n g_{3/2}$
follows from $\n f_3\lesssim\n f_2^{2/3}\n{\D f}_2^{1/3}$ for zero trace
and the spectral theorem, with $\kappa$ small. Use a further half
semigroup step and elliptic regularity. The gradient of the dual solution
costs powers $2/3$ and $7/6$ in $L^2$ and $H^1$ respectively.
Their half sum is $11/12$. This proves \eqref{kernel} by pairing against
the gradient. This pairing also defines the operator for a distributional stress.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Write $w=m-m_a$, $p=q-q_a$ and $\mathcal B_n=\nu^{-4/3}\delta_n^2$.
Both kernels in \eqref{kernel} are integrable. The convection difference
tensor has $L^2$ norm at most $C c\n w_3$ by \eqref{msmall}, the bound
on $m_a$ and finite area. By Duhamel's formula, \eqref{dual} and absorption
on arbitrary finite intervals,
\begin{equation}\label{w}
 \n w_{L^1_sL^3}\lesssim\mathcal B_n .
\end{equation}
Testing the difference equation with $w$ instead absorbs the convection
by Poincar\'e and gives
\[
 \nu\n w_{L^\infty_s L^2}\lesssim\nu^{-1}\n T_{L^2_s L^2}
 \lesssim\nu^{11/24}\mathcal B_n .
\]
Finally
\[
 (\partial_s-\Delta+m\cdot\D)p=-w\cdot\D(W+q_a)-\nu^{-1}\dv T_3,\qquad p(0)=0 .
\]
Testing with $p$ kills the drift. Taking a supremum after integration gives
\begin{equation}\label{p}
 \n p_{L^\infty_s L^2}+\n p_{L^2_s H^1}
 \lesssim\n w_{L^1_s L^3}\n{\D(W+q_a)}_{L^\infty_s L^6}
       +\nu^{-1}\n{T_3}_{L^2_s L^2}\lesssim\mathcal B_n .
\end{equation}
The full pipe norm of a mean equals $\sqrt{L_z}$ times its disk norm.

For general $H^2$ data shrink the smooth constants by a factor of two.
Start the local strong solution and restart it at positive times tending
to zero as in Lemma~23.13 of \CM{}. At each fixed $\nu$ the two sizes
converge separately in $H^2$ by their Lemmas~D.9--D.10. The restarted
solutions coincide by uniqueness and give global existence and decay.
The comparison solutions converge at each fixed time by the continuity
just proved, also allowing the vanishing time shift. Passing to the limit
gives \eqref{comparison} at every time. To check the stated regularity
at $t=0$, continuity in $H^2$ gives continuity of $u_t$ into $L^2$
by the projected equation. On $[\epsilon,T]$ test the differentiated
equation with $u_t$. Integrating by parts in the stretching term gives
\[
 \frac{\dd}{\dd t}\n{u_t}_2^2+\nu\n{\nabla u_t}_2^2
 \le \nu^{-1}\n u_\infty^2\n{u_t}_2^2.
\]
Letting $\epsilon\downarrow0$ gives $u_t\in L^2(0,T;H^1)$.
The convective term belongs to $L^\infty(0,T;H^1)$ by the $H^2$ bound,
so stationary Stokes regularity yields $u\in L^2(0,T;H^3)$.
The last assertion follows from $2(7/8)-4/3=5/12$.
\end{proof}

\begin{corollary}\label{criterion}
Within \eqref{size}, along any family $\nu\downarrow0$, uniform $L^2$ departure
tends to zero if and only if
\[
 \nu^{-1}\n{e_r\cdot P_0(h_0)_h}_{L^2(D)}\longrightarrow0 .
\]
\end{corollary}
\begin{proof}
The scaled initial transverse means are precompact in $D(\mathcal A^\alpha)$ by
compact resolvent and the uniform $H^2$ bound. The axial data tend to zero in
$D(\mathcal L^\alpha)$. By \eqref{comparison} and the continuity of \eqref{mean},
on any converging subsequence the limiting departure equals
$\sqrt{L_z}\sup_s\n{q_a(s)}_{L^2(D)}$ for the limiting transverse datum $f$ and
zero axial datum. If this vanishes, the scalar equation at zero gives $2y\cdot
f=0$. Conversely such a solenoidal field is a circular swirl $F(r)e_\theta$ by the
divergence equation. It stays a swirl by rotational symmetry, incompressibility
and regularity at zero, so $q_a=0$. The subsequence criterion proves the
assertion.
\end{proof}

\section{A uniform quadratic approximation by the flat evolution}\label{flat}
We now impose $P_0h_0=0$ and write $h_0=d g$ with
$\n g_{H^2}\le1$, $0<d\le c\nu^{7/8}$. Both signs of every nonzero
frequency are retained. All results on this ball are uniform also as
$d\downarrow0$ at fixed $\nu$. Define
\begin{equation}\label{map}
 {\cal R}_s f=2\int_0^s e^{-(s-v)\Ht}\big(y\cdot e^{-v\St} f\big)\,\dd v ,
 \qquad f_I=-\pr\dv (I e_\theta\otimes e_\theta).
\end{equation}
For a rough $I$ use the pairing in \eqref{kernel} at positive $v$.
Thus $I\mapsto{\cal R}_{(\cdot)} f_I$ is bounded from
$L^1(\dd r;L^2_\theta)$ into $C_0([0,\infty);L^2(D))$.
Indeed the tensor has $\trc$ bounded by this norm by the trace in
\eqref{dual}, the Stokes response belongs to $L^1_sL^3$, and the scalar
heat semigroup is strongly continuous and decays exponentially.
Write $V^0$ for the solution with data $dg$ of \eqref{veq} with $F=0$
and identity coordinates. Put
\begin{equation}\label{flatint}
 I_\nu^0[g]=\frac{\nu^{1/3}}{d^2}\int_0^\infty
 P_0((V_\theta^0)^2)(\tau)\,\dd\tau,\qquad \mathcal B=d^2\nu^{-4/3} .
\end{equation}
The intensity is independent of $d$ by linearity.

\begin{proposition}\label{flatthm}
On the indicated ball,
\begin{equation}\label{flatrate}
 \sup_{s\ge0}\left\|\mathcal B^{-1}(P_0u(s/\nu)-\Up)
  -e_3{\cal R}_s f_{I_\nu^0[g]}\right\|_2
 \lesssim \nu^{1/204}.
\end{equation}
\end{proposition}

\begin{proof}
First work with smooth compatible data. We give the powers in the
estimates to keep track of uniformity. We do not optimize the positive
power on the right.

\paragraph{Comparison of the horizontal velocities.}
From the proof of Lemma~\ref{split} we retain
\begin{equation}\label{tails}
 \sum_{l\ne0}L^{2/3}\n{B_h(V_l)}_{L^2_\tau}^2\lesssim\nu^{-1/3} d^2
\end{equation}
and the same estimate for $V^0$, using the single-frequency normalization
from Parseval. Indeed at low axial frequencies even the unweighted
bound $C\Dr$ for $U_h$ in \eqref{weak} suffices since
$L^{1/3}\lesssim\nu^{-1/6}$. For the other part, the bounds on
$r^{-2/3}S_\theta$ in that proof all have $\nu^{-1/6}L^{-1/3}$.
At high frequencies use
$(\sqrt\nu L)^{-1}\lesssim\nu^{-1/6} L^{-1/3}$.

For $0<L\le R$ with $1\le R\le\nu^{-1/2}$ compare at the same numerical
time $\tau$. The projected equations give
\[
 (\partial_\tau+\mathsf A_0)(V_l-V_l^0)
 =\Pi F_l+(\mathsf A_g-\mathsf A)V_l+
       (\mathsf A_0-\mathsf A_g)V_l ,
\]
with zero initial difference. Norms of forces below are in
$L^2_b\Y$ summed in squares over these $l$. The middle term is bounded
by $C\nu^{1/48}\sqrt\nu d$ by \eqref{opdiff}. For the last use (20.8)
of \CM{} on the regular map starting at the identity. With
$x=\sqrt\nu\tau$ the pointwise bound is
$C N_X(x^{3/4}+x)\mathcal G_l(V_l)$.
The gap from $2b$ to $b$ and \eqref{closure} give cost at most
$C\nu^{1/96}\sqrt\nu d$.
The mixed and coordinate terms cost at most $C N_0\sqrt\nu d$
by the proof of \eqref{bootD}. Finally, in \eqref{strong} the cost
of $Q_l$ is at most $C(1+L)^2\nu^{-1/3}d^2$.
One factor $1+L$ comes from integration by parts and one from
the multiplier $r\partial_z$ in $\Y_l$. Summing costs at most
$C R^{5/2}\nu^{1/24}\sqrt\nu d$ since $7/8-1/3-1/2=1/24$.

Apply the flat zero-data version of \eqref{horizontal} to this difference
with data cost $\nu^{-1/2}$ times the force norm. This follows directly
from the flat part of Lemma~\ref{split} at weight zero, keeping $b$ on
the forces. The $\Y_l$ projections are bounded uniformly.
For the remaining frequencies use \eqref{tails}. Thus
\begin{align}
 \frac{\nu^{1/6}}d\n{B_h(V-V^0)}_{L^2_\tau}
 &\lesssim\nu^{1/96}+R^{5/2}\nu^{1/24}+R^{-1/3}
 \lesssim\nu^{1/204},\qquad R=\nu^{-1/68} .\label{flatapprox}
\end{align}

\paragraph{Linearizing the mean.}
Equations~\eqref{w}, \eqref{p} hold for $m,q$ themselves, with bound
$C\mathcal B$. By \eqref{msmall}, $\sup_s\n m_\infty\lesssim\nu^{1/96}$.
Consequently
\[
 \n{m\otimes m}_{L^1_s L^2}+\n{m q}_{L^2_s L^2}
 \lesssim \nu^{1/96}\mathcal B .
\]
Apply \eqref{kernel} and the scalar energy estimate. In $L^1_sL^3$ and
$L^\infty_sL^2$ respectively, $m,q$ may be replaced at this cost by
the linear triangular response to the $T$ source alone, using
$\nu^{-1}\n{T_3}_{L^2_s L^2}\lesssim\nu^{11/24}\mathcal B$.
Also $\nu\n m_{L^\infty_sL^2}\lesssim\nu^{11/24}\mathcal B$.

\paragraph{Concentrating the stress at the initial time.}
Write $T_*=(\nu^2\mathcal B)^{-1}T$ and
$\overline T=\int_0^\infty T_*\,\dd s$. By \eqref{dual} and the
exponential weight in \eqref{horizontal},
\[
 \int_0^\infty (1+s/\sqrt\nu)^j\trc(T_*)\,\dd s\lesssim_j 1
\]
for every fixed $j\ge0$. The kernel $K$ extended by zero obeys
\[
 \int_{\R}\n{(K_{s-\sigma}-K_s)T'}_3\,\dd s
 \lesssim \sigma^{1/12}\trc(T')\qquad(\sigma>0).
\]
Use \eqref{kernel} up to $2\sigma$. Thereafter differentiate the
semigroup in the same proof, gaining a factor $C/s$ in the estimate
for its derivative. It follows by integration against the source that
$K*T_*$ differs from $K_s\overline T$ in $L^1_sL^3$ by $O(\nu^{1/24})$.

Next replace $\overline T$ by $I_\nu e_\theta\otimes e_\theta$, where
\[
 I_\nu=\frac{\nu^{1/3}}{d^2}\int_0^\infty P_0(V_\theta^2)(\tau)\,\dd\tau .
\]
Terms with at least one $V_r$ cost $O(\nu^{1/6})$ in $\trc$ by
\eqref{horizontal}. Changing disk variables in the pairing leaves the
matrix factors $C_X$, the Jacobian $1/J$, the time factor $1/a$ and
the composition of the test $\psi$ with $X$. For the first three use
\eqref{discount} and \eqref{horizontal} to get $O(\nu^{17/48})$ in $\trc$.
For the test difference we have
\[
 \n{\psi\circ X-\psi}_2\lesssim
 \n\eta_\infty\n{\psi}_{H^1},\qquad
 \n{\psi\circ X-\psi}_{H^1}\lesssim\n{\psi}_{H^1}.
\]
Integrate along the maps $\id-t'\eta$, $0\le t'\le1$, with uniformly
bounded inverse Jacobians. Since $\n\eta_\infty\lesssim\co M$,
the trace argument of \eqref{dual} bounds this last error functional,
after integration, by $C\nu^{17/96}\n{\psi}_{H^1}$.
Its $\trc$ norm is also bounded independently of $\nu$.
Apply $K_s$ using \eqref{kernel} for $0<s\le\nu^{1/12}$ and the
$H^1$ gradient estimate $Cs^{-7/6}e^{-\kappa s}$ thereafter. The
$L^1_sL^3$ cost is $O(\nu^{1/144}+\nu^{17/96-1/72})$.

Finally $\n{I_\nu-I_\nu^0[g]}_{L^1_r L^2_\theta}
\lesssim\nu^{1/204}$ by \eqref{flatapprox}, \eqref{horizontal} and
Cauchy--Schwarz. Applying the scalar response proves \eqref{flatrate}.

\paragraph{Passage to the full ball.}
For a positive-time restart at fixed $\nu,d$, allow a nonzero initial
mean of size $\delta_a'$ tending to zero and initial fluctuations $d g'$
with $g'\to g$ in $H^2$. Use a factor-two margin in the constants.
Equation~\eqref{closure} adds $O(\delta_a'/\nu)$ to the relative
bounds on the regular map and on the mixed terms.
The comparison solution has $m_a$ in $L^1_sL^3$ and $q_a$ in
$L^\infty_sL^2\cap L^2_sH^1$ of size $O(\delta_a'/\nu)$ by
\eqref{mean}. Thus the same argument adds only errors tending to
zero at fixed $\nu,d$, including the homogeneous solution of the
linear triangular system from this initial mean.
The flat intensity depends continuously on $g'$ by the linear
estimate \eqref{horizontal}. Pass to the limit first at each $s$
and then take the supremum. This proves the proposition.
\end{proof}

\section{An explicit family of azimuthal waves}\label{waves}
We first exhibit a nonzero response in \eqref{flatrate}. This will also
provide the test functions used to identify the general limiting operator.
A fixed smooth wave admits a larger perturbation and an arbitrary small
remainder. The support in this section stays away from both the axis
and the wall.

\begin{theorem}[Prepared waves and explicit impulse]\label{wave}
Fix $l\in (2\pi/L_z)\mathbb N$, and any smooth complex function $F(r,\theta)$
supported on a closed annulus inside $0<r<1$. Define the real field $P^0$ in polar
components by
\begin{equation}\label{datum}
 (P^0_r,P^0_\theta,P^0_3)=\Re\left[e^{ilz}\left(0,F,\frac{i}{lr}\partial_\theta F\right)\right].
\end{equation}
For $0<d\le c_F\nu^{5/6}$, $h_0=dP^0$ gives a global strong solution and
\begin{align}
 \n{\nn u(t)}_2&\lesssim_F d e^{-b_0\sqrt\nu t},\label{wavefl}\\
 \sup_{s\ge0}\left\|\frac{P_0u(s/\nu)-\Up}{d^2\nu^{-4/3}}
             -e_3{\cal R}_s f_I\right\|_2 &\longrightarrow0,\label{limit}\\
 I(r,\theta)&=\frac{|F(r,\theta)|^2}{2}
 \int_0^\infty\exp\left(-\frac{8l^2r^2}{3}\sigma^3\right)\,\dd\sigma .\label{intensity}
\end{align}
The limit is uniform in $d$ in this range. Global existence and \eqref{wavefl}
persist under adding a solenoidal no-slip zero-mean $H^2$ perturbation of norm at
most $d\nu^{1/6}$, as does \eqref{limit}. Constants can depend on the fixed
profile and period.
\end{theorem}

\subsection{A solenoidal approximation}
We cancel the leading diffusion error of the transported wave while
preserving the divergence exactly.
Set $h=\nu^{1/3}$ in this construction (the mean scalar will enter only via its
energy), $\sigma=h\tau$, $k=-lW'=2lr$, $G_0=\exp(-k^2\sigma^3/3)$ and
$E=e^{il(z-W\tau)}G_0$. All amplitudes below are supported in the fixed annulus of
$F$. Use
\[
 D_\sigma f=i\sigma\left[(k'+k/r)f+2k(\partial_r f+(\partial_r\log G_0)f)\right],
 \quad a_1=\int_0^\sigma D_\xi F\,\dd\xi,\qquad
 b_1=-\frac{2\sigma}{3r^2}\partial_\theta F .
\]
Define $P$ by taking real parts of $E$ times the components
\begin{align}
 p_r&=h^2 b_1,\qquad p_\theta=F+h a_1,\nonumber\\
 p_3&=\frac{i}{lr}\partial_\theta p_\theta
      -h\,\frac{k\sigma}{l}b_1
      +\frac{ih^2}{l}(\partial_r+r^{-1}+\partial_r\log G_0)b_1 .\label{packet}
\end{align}
These formulas impose $\dv P=0$, $P(0)=P^0$, with zero wall values. In particular
the radial term in $p_3$ uses the derivative of the phase as well as that of the
amplitude.

With $\mathcal L_0=\partial_\tau+W\partial_z+W'(\cdot)_r e_3-\nu\Delta$, one has
\begin{equation}\label{def}
 \n{\mathcal L_0 P}_{\cY}\lesssim_F h^3 e^{-c\sigma^3},
 \qquad
 \nu^{-1/2}\n{e^{2b\tau}\mathcal L_0 P}_{L^2_\tau\cY}\lesssim_F h .
\end{equation}
Indeed on a scalar amplitude $f$ the conjugated transport-diffusion operator is
$h\partial_\sigma f-h^2 D_\sigma f$ plus $h^3$ times a differential expression
polynomial in $\sigma$ with smooth coefficients on the annulus. The derivative of
$G_0$ in $\sigma$ cancels the squared radial phase gradient. The polar vector
Laplacian adds only angular and zeroth-order terms at order $h^3$. For the angular
component $\partial_\sigma a_1=D_\sigma F$. For the axial component the $h^2$
coefficient is
\[
 \frac{i}{lr}\partial_\theta D_\sigma F
 -D_\sigma\left(\frac{i}{lr}\partial_\theta F\right)
 -\frac{k}{l}(2b_1+\sigma\partial_\sigma b_1)
 =-\frac{2k\sigma}{lr^2}\partial_\theta F
 -\frac{k}{l}(2b_1+\sigma\partial_\sigma b_1)=0.
\]
The radial defect is already of order $h^3$. All fixed angular and axial
derivatives preserve these orders. Polynomial factors are absorbed by decreasing
$c$. The sign of the radial correction is important here.

All these bounds hold before taking real parts, also for negative $l$.
In particular for the flat solution with initial value $P^0$,
\eqref{def} and the flat version of \eqref{horizontal} give
\begin{equation}\label{packetflat}
 \nu^{1/6}\n{B_h(V^0[P^0]-P)}_{L^2_\tau}\lesssim_F h .
\end{equation}
Here and subsequently $V^0[p]$ denotes the flat linear solution starting at $p$.

\subsection{A neighborhood of each wave}
\begin{proof}[Proof of Theorem~\ref{wave}]
We give a direct argument in the original small coordinate energy.
Use $E_X$ for the full map and let $U=E_v+E_h$ for the full mean.
Set $V=dP+Z$ and define $\Dr_Z$ as in \eqref{ddef}, with the size of
$Z(0)$ and the force obtained on subtracting $dP$ with zero pressure.
Assume provisionally
\[
 E_X+U/\nu\le k_0,\qquad \Dr_Z\le M_* d h^{1/2}
\]
with $k_0$ small. Lemma~\ref{linlem} and Proposition~\ref{quad} apply to
$Z$ with cost $\Dr_Z$, using the actual map as the regular map.
In the following estimates $g_*(\tau)=\exp(-c(h\tau)^3)$, where $c$
may decrease finitely many times. The packet and its fixed tangential
derivatives are bounded by $C_F g_*$, those of its radial component by
$C_F h^2 g_*$. One or two additional radial derivatives cost $h^{-1}$
or $h^{-2}$ respectively. In particular
\[
 \n{(\nu\tau)^\alpha g_*}_{L^2_{2b}}\lesssim_\alpha h^{2\alpha-1/2}
 \quad(\alpha\ge0).
\]
All forces below use $L^2_{2b}$ in time, with $\Y$ on fluctuations,
$\wt\cdot$ on horizontal mean forces and $\rh\cdot$ on scalar ones.

With no fast part, \eqref{m1} bounds the difference of diffusion
coefficients from the flat ones by $C\nu E_X\lambda^{3/4}$ in $\co\cdot$,
where $\lambda=\min(1,\nu\tau)$. Therefore the cost on $P$ is at most
$C_F\nu E_X h^{-2}h^{3/2-1/2}=C_F E_X h^2$.
The first order terms of $S_c$ have coefficients bounded by
$C\nu E_X\lambda^{1/4}$, with cost at most $C_F E_X h^2$ on $P$.
The zeroth order terms have coefficient norm $\wt\cdot$ bounded by
$C\nu E_X$, and $S_m(P)$ costs at most $C_F U h^{-1/2}$ by
\eqref{mixed} or directly on the annulus. The same sources on $Z$
cost at most $C(E_X+U/\nu)\sqrt\nu\Dr_Z$.

In all three equations terms quadratic in $dP$ cost at most
$C_F d^2 h^{-1/2}$. Indeed the only large derivative is radial,
paired with the small radial component. Terms with one packet and
one remainder cost at most
\begin{equation}\label{cross}
 C_F d h^{-1}\Dr_Z .
\end{equation}
For $Z_r\partial_r P$ use the $H^{1,1}$ bound on $rZ_r$ in
\eqref{lin} on this annulus. For $P_r\partial_r Z$ use
$h^2\nu^{-1/2}\Dr_Z$. For tangential convection use the
$L^\infty_\tau\X$ bound with the $L^2_{2b}$ bound on $g_*$.
The derivatives needed are $\Om^2 Z_h,\Om\partial_z Z,\partial_z^2 Z$
and lower derivatives. Averaged products use the same convection
identity as in Proposition~\ref{quad}. The differentiated geometric
factors are bounded in $\co\cdot$.

Using \eqref{q}--\eqref{strong} on the remaining quadratic terms,
and the proof of \eqref{bootv}--\eqref{bootx} without subtraction of
a fast part, gives
\begin{align}
 \Dr_Z &\lesssim_F d\nu^{1/6}(1+E_X+U/\nu)
       +(E_X+U/\nu)\Dr_Z+d^2\nu^{-2/3}
         +d\nu^{-5/6}\Dr_Z+\nu^{-7/8}\Dr_Z^2,\label{bz}\\
 U&\lesssim_F (E_X+U/\nu)U+d^2\nu^{-2/3}
       +d\nu^{-5/6}\Dr_Z+\nu^{-5/6}\Dr_Z^2,\label{bu}\\
 E_X&\lesssim U/\nu+(E_X+U/\nu)E_X.\label{be}
\end{align}
For the last inequality, each term other than the linear velocity source
contains a coefficient of size $O(E_X)$ or a derivative of the map.
For the mean, each term other than the stresses has a factor from $U$.

Choose $k_0$ small, then $M_*$ sufficiently large, then $c_F$ small.
In \eqref{bz} one has $d\nu^{-5/6}\le c_F$ and
$\nu^{-7/8}\Dr_Z\le M_* c_F\nu^{1/8}$. In \eqref{bu} the last three
terms divided by $\nu$ cost at most $C_F c_F^2(1+M_*+M_*^2\nu^{1/6})$.
This improves the bootstrap. The continuation argument of
Section~\ref{continue} applies, using also the displayed packet bounds
on $V$. For positive-time restart permit twice the indicated initial
remainder and add the restarted $\delta_a$ to \eqref{bu}. At fixed
$d,\nu$ the extra term tends to zero. This proves global existence and
\eqref{wavefl}.

It remains to justify the leading mean. Equations~\eqref{horizontal},
\eqref{dual}--\eqref{phys} hold with $C_F d$ in place of $\delta_n$,
by the linear bounds for $Z$ and the packet estimates. For instance
$B_r(P)\lesssim_F h^2 g_*$, $B_h(P)\lesssim_F g_*$, and the packet
costs $O_F(1)$ in the first two terms of \eqref{lin}.
Thus \eqref{w}, \eqref{p} hold for $m,q$ with bound $C_F\mathcal B$
by smallness of $\sup_s\n m_\infty$. Here $\mathcal B=d^2\nu^{-4/3}=o(1)$.
In addition $\n m_{L^p_sL^3}\lesssim_F\mathcal B$ for $1<p<12/11$,
using the first kernel in \eqref{kernel} in $L^p$ on the stress and
the second in $L^1$ on convection. Hence
\[
 \int\n{m\otimes m}_2\,\dd s\lesssim\int\n m_3^{3/2}\,\dd s
 \lesssim_F\mathcal B^p,\qquad
 \n{m q}_{L^2_s L^2}\le\n m_{L^4_s L^4}\n q_{L^4_s L^4}
 \lesssim_F\mathcal B^{1/4}\mathcal B .
\]
Use $\int\n m_4^4\lesssim\int\n m_3$ by the uniform bound,
and $\n q_4^2\lesssim\n q_2\n{\D q}_2$ on the disk.
This supplies the linearization error $o(\mathcal B)$.
Concentrating the stress as in Proposition~\ref{flatthm} uses only
\eqref{horizontal} and the small-time coefficients, which hold here
with $\co M+|\alpha|\lesssim E_X\lambda^{3/4}$ for the displacement
gradient $M$. In the resulting $I_\nu$ all terms involving $Z$
cost $O_F(h^{1/2})$ in $L^1_rH^1_\theta$ by \eqref{horizontal}
applied to $Z$. The packet square gives $G_0^2|F+h a_1|^2/2$ after
axial averaging. Since $\nu^{1/3}\dd\tau=\dd\sigma$, dominated convergence
gives \eqref{intensity}. The same restart argument as for
\eqref{flatrate} completes the proof.
\end{proof}

\subsection{The lower bound and inverse design}\label{inverse}
For any smooth intensity on an annulus, before projection,
\begin{equation}\label{curlforce}
 G_I=-\dv(Ie_\theta\otimes e_\theta)
    =\frac I r e_r-\frac{\partial_\theta I}{r}e_\theta,\qquad
 \operatorname{curl}G_I=-r^{-2}\partial_\theta\partial_r(rI).
\end{equation}
The second term of the force is essential. Radial additions to $I$ change $G_I$
only by a gradient. In particular $f_I$ has no polar order zero. For smooth
compactly supported intensities,
\[
 {\cal R}_{(\cdot)} f_I\equiv0
 \quad\Longleftrightarrow\quad f_I=0
 \quad\Longleftrightarrow\quad I\ \text{is radial}.
\]
In fact $s^{-1}{\cal R}_s f\to 2y\cdot f$ in $L^2$ as $s\downarrow0$. A purely
tangential solenoidal field is a circular swirl, excluded by the absence of order
zero. Finally \eqref{curlforce}, simple connectivity and support imply the last
equivalence.

Choose any nonzero real smooth radial bump $\chi$ in an interior annulus and take
$F=\chi(r)(1+\tfrac12\cos\theta)$. Its intensity is nonradial. Normalize the fixed
perturbation \eqref{datum} to unit $H^2$ norm by rescaling $F$. At some fixed
$s_0>0$ its limiting scalar response has positive norm. For $\delta\le c\nu^{7/8}$
take $d=\delta$ in Theorem~\ref{wave}. This yields the lower bound of
\eqref{sharpmean} uniformly in $\delta$ for small viscosity. At $t=0$ the same
seed gives an $L^2$ norm equal to a positive constant times $\delta$.
Orthogonality of mean and fluctuation, the upper comparison and \eqref{comparison}
prove \eqref{sharpall}. This completes Theorem~\ref{sharp}.

\begin{corollary}[One-frequency design]\label{design}
At any one fixed nonzero axial frequency the set of effective transverse impulses
$f_I$ obtained in Theorem~\ref{wave} is dense in the disk solenoidal $L^2$
subspace with zero polar angular mean. Consequently the resulting normalized
responses approximate $\mathcal R_s f$ for any such $f$, uniformly for all $s\ge0$
in $L^2$. The direction and the constant $c_F$ may depend on the approximation.
\end{corollary}
\begin{proof}
First take a smooth solenoidal target $f$ supported in an interior annulus with no
order zero. Put $\omega=\operatorname{curl}f$ and use the zero-mean angular
primitive $\partial_\theta^{-1}$. Set
\[
 I_0(r,\theta)=-\frac1r\int_0^r t^2\partial_\theta^{-1}\omega(t,\theta)\,\dd t .
\]
Equation \eqref{curlforce} gives $\operatorname{curl}G_{I_0}=\omega$. Thus $\pr
G_{I_0}=f$ since the difference is a gradient. If $\int_0^1
t^2\omega(t,\theta)\,\dd t=0$ this construction is already supported away from the
wall. Otherwise cut off $I_0$ in a shrinking wall collar. There is no radial
derivative in $G_I$, so the force converges in $L^2$ despite the steep cutoff.
Projection is contractive.

For either compactly supported signed intensity $J_0$ choose a smooth radial bump
$\chi$ equal to one on its support and vanishing near the axis and wall. Let
$C>\n{J_0}_\infty$ and let $w_l(r)>0$ denote the factor multiplying $|F|^2$ in
\eqref{intensity}. Then
\[
 F=\chi\sqrt{(C+J_0)/w_l}
\]
is smooth with compact annular support and yields $I=J_0+C\chi^2$. The radial
addition disappears under projection. This realizes the signed design by one real
wave and proves exact realization when the stated moment vanishes.

For density, the stream function of a disk solenoidal field with zero normal trace
lies in $H^1_0$ after fixing its boundary constant. Remove its angular mean and
approximate by smooth compactly supported functions with angular mean removed.
Each vanishes at zero and is $O(r)$ there, so cutting out a shrinking disk changes
its $H^1$ norm by $o(1)$. Taking perpendicular gradients proves the required
approximation. Both semigroups in \eqref{map} have a spectral gap, hence
$\sup_s\n{{\cal R}_s f}_2\lesssim\n f_2$.
\end{proof}

\section{A viscosity-independent prediction and the sharp constant}\label{scatt}
We replace the viscosity-dependent prediction in Proposition~\ref{flatthm}
by an inviscid scalar initial-value problem. In the remainder of this
section $t$ is the time of the flat linear evolution. All Fourier coefficients
here use the convention $g=\sum g_{n,l}(r)e^{in\theta+ilz}$ in polar components,
with both signs retained.

For a real solenoidal no-slip $H^2$ direction $g$ with $P_0g=0$, define complex
amplitudes $F_{n,l}$ for $l\ne0$. For $n=0$ put $F_{0,l}=(g_\theta)_{0,l}$. For a
fixed $n\ne0$ omit subscripts on inputs, and set
\[
 \begin{gathered}
 \kappa^2=n^2+l^2r^2,\qquad k=\kappa/r,\qquad
 T=\partial_r^2+(r^{-1}-2l^2r/\kappa^2)\partial_r-k^2,\qquad c=4n^2/\kappa^2,\\
 w_0=T(-ir g_r),\qquad o_0=(lr g_\theta-n g_3)/\kappa^2.
 \end{gathered}
\]
The subscript $D$ on the elliptic inverse of $T$ means regular at the axis and
zero potential at the wall. Solve
\begin{equation}\label{invODE}
 \partial_t w^E=-il(Ww^E+c\phi),\quad \phi=T_D^{-1} w^E,\quad w^E(0)=w_0 .
\end{equation}
Define the scattering value and the outgoing amplitude by
\begin{equation}\label{scatform}
 w_+=\lim_{t\to\infty}e^{ilWt}w^E(t),\qquad
 F_{n,l}=lr o_0+\frac{r}{2n}(w_+-w_0).
\end{equation}
The limit exists strongly in $L^2(r\,\dd r)$ and preserves the norm of $w_0$. In
particular the second term in $F_{n,l}$ is a correction to the transported
toroidal component. It accounts for the transient radial motion even though the
latter eventually contributes no direct stress at leading order.

Set $h=\nu^{1/3}$, $F_l=\sum_n F_{n,l}e^{in\theta}$ and
\begin{equation}\label{Ifinal}
 I[g]=\sum_{l\ne0}\int_0^\infty
  e^{-8l^2 r^2\sigma^3/3}|F_l(r,\theta)|^2\,\dd\sigma,\qquad
 \mathfrak Q_s(g)=\mathcal R_s f_{I[g]} .
\end{equation}
A real wave in \eqref{datum} has positive-frequency coefficient $F/2$, so both
signs together give \eqref{intensity}.

\begin{theorem}[Limit on the whole ball]\label{constant}
The quadratic map $g\mapsto\mathfrak Q_{(\cdot)}(g)$ is weakly sequentially
continuous on bounded sets into $C_0([0,\infty);L^2(D))$ with the uniform norm.
For $h_0=d g$, $\n g_{H^2}\le1$ and $0<d\le c\nu^{7/8}$ one has uniformly
\begin{equation}\label{balllimit}
 \sup_{s\ge0}\left\|\frac{P_0u(s/\nu)-\Up}{d^2\nu^{-4/3}}-e_3\mathfrak Q_s(g)\right\|_2\longrightarrow0 .
\end{equation}
Consequently the first supremum of Theorem~\ref{sharp} equals
\[
  (C_*+o(1))\delta^2\nu^{-4/3},\qquad
 C_*=\max_{\n g_{H^2}=1,\,s>0}\n{\mathfrak Q_s(g)}_{L^2(\mathcal O)}\in(0,\infty).
\]
Here the maximization uses the same real zero-mean data space as above. A
maximizer exists in a single axial pair, and every limiting maximizer uses only a
fixed finite set of pairs. For any sequence of asymptotically maximizing nonlinear
data and observation times, the normalized directions and slow times are
precompact in $H^2\times(0,\infty)$ and all limits attain $C_*$. No uniqueness of
the limiting direction is presumed.
\end{theorem}

We prove the theorem by identifying the limit of the flat azimuthal velocity after
removing the rapid phase. The key point is that the slope correction at the
no-slip wall can have substantial vorticity while producing a vanishing potential
in the required space.

\subsection{Free clamped evolution}
Throughout the next three subsections fix $n,l\ne0$. Constants may depend on them.
Write $|\cdot|_0$ for $L^2(\dd r)$ in this section, $J(f)=\n{(\partial_r
f,kf)}_{L^2(\dd r)}$ and $X=L^2(\R_+;H^1_0(0,1))$ with spatial norm $J$. This norm
is equivalent to the usual interval gradient norm by Hardy's inequality. Also
$T_D^{-1}:H^{-1}(0,1)\to H^1_0(0,1)$ is bounded for unweighted interval spaces.
Indeed in the form of $-T$, the real part contains the potential
$k^2+\tfrac12(r^{-1}-2l^2r/\kappa^2)' \ge (n^2-1/2)/r^2$, and the first derivative
term is form bounded by Hardy. The variational inverse agrees with the regular
inverse by uniqueness, first for smooth interior sources and then by continuity.

\begin{lemma}\label{free}
For compatible $q$ in $L^2(\dd r)$, meaning $(T_D^{-1}q)'(1)=0$, and $a\in X$, let
\[
 (\partial_t+ilW-\nu T)w_\nu=a,\quad \psi_\nu=T_D^{-1}w_\nu,\quad
 \psi_\nu'(1)=0,\quad w_\nu(0)=q .
\]
Then
\begin{equation}\label{freebd}
 \n{\psi_\nu}_X+\nu^{1/4}\n{w_\nu}_{L^2_t L^2(\dd r)}
 \lesssim |q|_0+\n a_X ,
\end{equation}
and strongly in $X$,
\[
 \psi_\nu\longrightarrow T_D^{-1}\left[e^{-ilWt}q+\int_0^t e^{-ilW(t-v)}a(v)\,\dd v\right].
\]
The conclusions hold also for strongly convergent compatible inputs, using their
limits on the right in the convergence formula.
\end{lemma}
\begin{proof}
The bound is \CM{}, Proposition~17.1 for the initial value, and Proposition~14.6
without curvature on the Fourier line for the source, using Plancherel and the
causal solution from Proposition~17.1. At fixed mode the $J$ norms are equivalent.
Smooth compactly supported compatible data are dense since the slope is one
continuous nonzero moment on $L^2(\dd r)$ by elliptic regularity near the wall. To
preserve the moment, subtract a multiple of one fixed interior test function.
Smooth compactly supported space-time sources are dense in $X$. We prove
convergence for these two dense classes. The formula then passes on finite
intervals by elementary continuity and globally by \eqref{freebd}.

For an interior function $p$ write $K=2lr$, $G=\exp(-K^2\sigma^3/3)$, $\sigma=ht$
and $b_T=r^{-1}-2l^2r/\kappa^2$. Use the approximate propagator
\[
 B_\nu(t)p=e^{-ilWt}G(p+h p_1),\qquad
 \partial_\sigma p_1=i\sigma\big[(K'+b_T K)p+2K(\partial_r+\partial_r\log G)p\big],\quad p_1(0)=0.
\]
The conjugation used in \eqref{def} now gives
$|(\partial_t+ilW-\nu T)B_\nu(t)p|_0\le C_p h^3 e^{-c_p(ht)^3}$.
Form $w^a=B_\nu(t)q+\int_0^t B_\nu(t-v)a(v)\dd v$. Its residual is $O(h^{5/2})$ in
$L^2_t L^2(\dd r)$ by Minkowski. The potential $T_D^{-1}w^a$ converges in $X$ to
the displayed limit. Indeed for each $p$, one integration by parts in the phase on
its supporting annulus gives
$\n{B_\nu(t)p}_{H^{-1}}\lesssim_p(1+t)^{-1}$
uniformly in $\nu$, since all fixed radial derivatives of the unmodulated
amplitude are bounded there. Use dominated convergence and the compact time
support of $a$.

It remains to impose the slope. The slope $m=(T_D^{-1}w^a)'(1)$ has bounded
$L^2_t$ norm by the same argument, since the moment kernel is smooth on the
annulus. Extend by zero to negative time. In the time Fourier transform the
difference $w_\nu-w^a$ has no initial point mass in its equation. It is the sum of
the clamped solution for the negative residual and the homogeneous wall term
$-\widehat m\, U_b/V_b'(1)$ of \CM{}, Lemma~14.4, where $V_b=T_D^{-1}U_b$. The
former costs $O(\nu^{-1/2}h^{5/2})=O(h)$ in potential norm by Proposition~17.1.
For the latter, Steps~1 and 3 of Lemma~14.4 give, uniformly on the line,
\[
 |V_b'(1)|\gtrsim A_b^{-1},\qquad J(V_b)\lesssim A_b^{-3/2},
 \qquad A_b\gtrsim\nu^{-1/3}
\]
with their wall parameter denoted by $A_b$. Thus the potential costs
$O(\nu^{1/6})$ by Plancherel. This argument only estimates the difference of two
known evolutions and requires no separate causality assertion about an approximate
boundary correction.
\end{proof}

\subsection{The inviscid solution and its trace in time frequency}
The flat coupled equations for a nonzero angular order, with sources denoted by
$a,\chi$, are
\begin{align}
 (\partial_t+ilW-\nu T)w&=-ilc\Phi-2\nu nlT o+a,\qquad w=T\Phi,\label{sw}\\
 (\partial_t+ilW-\nu S)o&=-2in\Phi/\kappa^2+2\nu nl w/\kappa^4+\chi,\label{so}
\end{align}
where $S=T+4l^2r\kappa^{-2}\partial_r$ and $\Phi(1)=\Phi'(1)=o(1)=0$. These are
\CM{}, (14.7), with the first equation multiplied by $-1$ and time differentiation
restored. The azimuthal velocity is $-n\Phi'/\kappa^2+lr o$.

For the inviscid problem \eqref{invODE}, the generator is bounded on $L^2(\dd r)$
and also on $L^2(r\,\dd r)$, using the regular inverse in the latter space. In the
latter norm, $W+cT_D^{-1}$ is self-adjoint because $T$ is symmetric with measure
$r\kappa^{-2}\dd r$ and $c=4n^2/\kappa^2$. The measures for the inverse and the
energy are equivalent at fixed mode. Thus the inviscid norm in $L^2(r\,\dd r)$ is
constant.

For each fixed physical initial mode, $\phi$ in \eqref{invODE} lies in $X$. To see
this without assuming scattering, take the unforced viscous system with these
initial data. By \CM{}, Lemma~19.4, $\Phi$ is bounded in $X$, and $\nu T o,\nu T
w$ tend to zero in distributions on finite time intervals in the open radial
interval. Indeed $\sqrt\nu\, D_k o$ and $\nu^{1/4}w$ are bounded in $L^2_tL^2(\dd
r)$. Test up to $t=0$, retaining $w_0$. Any weak $X$ limit $\phi_*$ then satisfies
\[
 T\phi_*(t)=e^{-ilWt}w_0-il\int_0^t e^{-ilW(t-v)}c\phi_*(v)\,\dd v
\]
in interior distributions. The right side is locally in time in $L^2(\dd r)$, and
the inverse is unique in $H^1_0(0,1)$ by the variational estimate above. Hence
$\phi_*=\phi$ by uniqueness of the bounded evolution. This argument retains the
zero potential, while the slope need not persist.

For $a\in X$ put
$\mathcal D a=\lim_{T_0\to\infty}\int_0^{T_0}e^{ilWt}a(t,r)\dd t$.
The limit exists in $L^2(r\,\dd r)$, with norm at most $C_l\n a_X$. In fact apply
Plancherel to the time transform of the truncation (extended by zero), use
$H^1_0(0,1)\subset C^0$, and change variables $\omega=-lW(r)$,
$|\dd\omega|=2|l|r\dd r$. This bounds any truncated integral by $C_l$ times the
$X$ norm on the truncation interval, proving the Cauchy assertion. In particular
\[
 w_+=w_0-il\mathcal D(c\phi).
\]
This proves existence and norm preservation in \eqref{scatform}. The coefficient
$1/(2n)$ there follows from the fact that in the inviscid unforced system $w-2nl
o$ is passively transported. We next check that the same outgoing amplitude
governs the viscous response on the mixing time scale.

\subsection{Strong convergence on the mixing scale}
For a mode $v$ write $(\mathcal U_\nu v)(\sigma,r)=e^{ilWt}v(t,r)$ at
$t=\sigma/h$. Write $Y_*=L^2(\dd\sigma\,\dd r)$, so $\n{\mathcal U_\nu
v}_{Y_*}=\nu^{1/6}\n v_{L^2(\dd t\,\dd r)}$. We will use two consequences of the
coupled estimates.

First, for zero initial data the norm $\n{\mathcal U_\nu V_\theta}_{Y_*}$ is bounded by
\begin{equation}\label{sourcecontrol}
 C_{n,l}\left[\n{a_s}_X+\n{\chi_s}_X+
 \nu^{-1/2}\n{(a_1,a_2/k,r\chi_r)}_{L^2(\dd t\,\dd r)}\right]
\end{equation}
for $a=a_s+\partial_r a_1+a_2$ and $\chi=\chi_s+\chi_r$. Indeed Lemma~14.15 of
\CM{} gives the same bound for $\n\Phi_X+\sqrt\nu\n{D_k o}_{L^2(\dd t\,\dd r)}$ by
Plancherel. The toroidal equation then uses the ordinary bound from Lemma~19.1 for
$\chi_r+2\nu nlw/\kappa^4$ (use the $\sqrt\nu\,kw$ part of the same estimate) and
the third term of Step~1 of Lemma~19.3 for $\chi_s-2in\Phi/\kappa^2$ as in the
proof of Lemma~\ref{split}. To justify the Fourier argument, at fixed mode and
viscosity realize
these sources by a velocity force as in Step~4 of Lemma~14.5 and Step~2
of Lemma~19.4. In fact $|a_s/k|_0+|r\kappa\chi_s|_0$ is controlled by
the two $J$ norms and the remaining components by the last norm in
\eqref{sourcecontrol}. First use smooth sources, then approximate in
the displayed norms.

Second, for a purely toroidal initial value $(0,p)$, let $v_\theta[p]$ be the
unforced full azimuthal solution. Then
\begin{equation}\label{torbd}
 \n{\mathcal U_\nu v_\theta[p]}_{Y_*}\lesssim_{n,l}
 |p|_0+\nu^{1/6}|r\kappa Sp|_0 .
\end{equation}
In fact subtract the passive toroidal solution $o^a$ of Lemma~19.2 of \CM{}. Its
energy satisfies
$\sqrt\nu\n{D_k o^a}_{L^2(\dd t\,\dd r)}\lesssim |p|_0$.
Test the equation for $\kappa o^a$ against itself in flat $\dd r$, using the
coercivity of $-\partial_r^2-r^{-1}\partial_r+k^2+P$ with $P\ge0$ as in
Lemma~19.1. The resulting additional inverse-square term is $-1/(2r^2)$, absorbed
since $|n|\ge1$. The forcing $-2\nu nlT o^a$ in the remainder thus costs
$C_{n,l}|p|_0$ in \eqref{sourcecontrol}, using the divergence decomposition of
Lemma~14.15. For the passive velocity, the explicit lift of Lemma~19.2 costs
$C_{n,l}|p|_0$ by the bound for $rG_0$ in the proof of Lemma~\ref{split}. Its
correction costs $C_{n,l}|r\kappa Sp|_0$ in the \emph{unscaled} space-time norm of
$lr o$ by Lemma~19.1, Step~4. This proves \eqref{torbd}.

For smooth annular $p$, the packet \eqref{packet} at angular order $n$ with
angular amplitude $lr p e^{in\theta}$ gives
\[
 \mathcal U_\nu v_\theta[p]\longrightarrow G lr p \quad\text{in }Y_*,
 \qquad G=\exp(-4l^2r^2\sigma^3/3).
\]
Indeed the initial axial component is $-np e^{in\theta}$, and the defect gives an
$O_p(h)$ error by \eqref{def} and the proof of \eqref{horizontal} for the flat
equation, using complex modes before taking real parts, as in \eqref{packetflat}.
By \eqref{torbd} this convergence holds also for varying $p_\nu\to p$ in $L^2(\dd
r)$ with $|r\kappa Sp_\nu|_0$ bounded. Fix a smooth interior approximation to $p$
first, let $\nu\to0$ and then improve the approximation. Here
\begin{equation}\label{gr}
 \n{G lr b}_{Y_*}^2=C_l\int_0^1 r^{4/3}|b|^2\,\dd r\lesssim_l\n b_{L^2(r\,\dd r)}^2 .
\end{equation}

Likewise for zero initial data, $a=0$, $\chi\in X$, the limiting azimuthal
velocity in these variables is $G lr\mathcal D\chi$. For $\chi(t,r)=\xi(t)p(r)$
with both factors smooth and compactly supported in the interior, Duhamel gives
the superposition of translates of $\mathcal U_\nu v_\theta[p]$ by $hv$ in
$\sigma$, multiplied by $\xi(v)e^{ilWv}$ and integrated in $v$. Extend by zero for
negative $\sigma$. Translation continuity and dominated convergence give the
formula. Finite sums are dense in $X$, and \eqref{sourcecontrol}, \eqref{gr} and
the trace bound for $\mathcal D$ pass to the limit.

We now combine the assertions for any sequence $g_\nu\rightharpoonup g$ weakly in
the initial $H^2$ space. At fixed mode $w_{0,\nu}\to w_0$ and $o_{0,\nu}\to o_0$
strongly in $L^2(\dd r)$, and $|r\kappa S o_{0,\nu}|_0$ is bounded. For the first
convergence, use $\Phi_0'=-n g_\theta-lr g_3$ as in \CM{}, Lemma~17.6. In
$T\Phi_0$ the only singular combination is
$-n(g_\theta-in g_r)/r$, controlled by the angular derivative of the Cartesian
horizontal field divided by $r$. Thus only first Cartesian derivatives are needed.
They converge strongly in flat $\dd r\,\dd\theta$ by compactness into each finite
$L^p(D)$ at fixed axial frequency and H\"older with $1/r\in L^q(D)$ for $1<q<2$.
The same holds for the undifferentiated data, and the last bound is Lemma~17.6.

Use Lemma~\ref{free} with $q=w_{0,\nu}$ and $a=-ilc\phi$ from the \emph{limiting}
inviscid solution. Its potential $\psi_\nu$ converges strongly to $\phi$ in $X$ by
\eqref{invODE}. Subtract $(w_\nu,\psi_\nu,0)$ of that lemma from the full viscous
solution. The remainder has pure toroidal initial value $o_{0,\nu}$ and sources
\[
  a=-ilc(\psi_\nu-\phi),\qquad
  \chi=-2in\psi_\nu/\kappa^2+2\nu nl w_\nu/\kappa^4 .
\]
The first source vanishes in $X$, and the viscous term costs $O_{n,l}(\nu^{1/4})$
in \eqref{sourcecontrol} by \eqref{freebd}. The strong toroidal source converges
in $X$. The subtracted potential contributes $O_{n,l}(\nu^{1/6})$ to the scaled
azimuthal velocity. By superposition,
\begin{equation}\label{modelimit}
 \mathcal U_\nu (V_\theta^0[g_\nu])_{n,l}
 \longrightarrow G lr\big[o_0+\mathcal D(-2in\phi/\kappa^2)\big]=G F_{n,l}
 \quad\text{in }Y_* .
\end{equation}
This uses no assumption about uniform decay of the inviscid velocity in a pointwise norm.

\subsection{Order zero, summation and attainment}
For $n=0$ use \CM{}, Lemma~18.4. Its correction to the explicit swirl costs
$O_l(1)$ in unscaled space-time $L^2(\dd t\,\dd r)$, hence vanishes in $Y_*$. On
each fixed $\sigma$ slice the demodulated multiplier in Step~1 of that lemma tends
uniformly in $r$ to $G$ by the Taylor expansion of $\tanh$ at zero. The heat
factor at time $\nu t=h^2\sigma$ converges to $(g_\theta)_{0,l}$ in flat $L^2(\dd
r)$. Indeed the $H^2$ graph bound and strong $L^2(D)$ convergence at these times
imply this by interpolation and the disk slice bound. For domination use the
uniform flat norm of the heat factor divided by
$r$ from Lemma~\ref{split}. The viscous multiplier $G_{\rm vis}$ there
satisfies $\sup_r r|G_{\rm vis}|\lesssim_l(1+\sigma^3)^{-1/2}$
by the two Gaussian bounds in \eqref{gauss}. In the late range use
$r\exp(-c\sqrt{L/\nu}\,r^2)\lesssim_l\nu^{1/4}$ and the exponential
in $\sqrt{\nu L}t$. This proves \eqref{modelimit} for $n=0$ as well.

Define the linear operator $\mathcal P_\nu$ by collecting the demodulated
coefficients on the left of \eqref{modelimit}, with target the square sum of $Y_*$
over all modes. Let $\mathcal P$ use the right side. For any bounded weakly
convergent sequence as above, \eqref{tails} and one angular derivative in the
proof of Lemma~\ref{split} give uniform square-summable tails in the sense that
the norm outside a finite rectangle tends uniformly to zero. The limit has the
same bounds by Fatou. Therefore
\[
 \mathcal P_\nu g_\nu\longrightarrow \mathcal P g
 \quad\text{strongly in the target space}.
\]
In particular $\mathcal P$ is compact. Indeed for any weakly convergent sequence
$g_j$ take $\nu_j\downarrow0$ so that $\n{\mathcal P_{\nu_j}g_j-\mathcal P
g_j}\le1/j$ by the fixed-input convergence. The displayed implication also gives
convergence in operator norm $\mathcal P_\nu\to\mathcal P$, by subsequences and
weak compactness of the initial ball.

Axial averaging of the square removes the demodulation factors exactly. For each
mode pair use the conjugate symmetry of a real solution (the use of $-i$ in $\Phi$
makes the potential anti-conjugate). More explicitly, write $A_l,B_l$ for the
angular series of
$(\mathcal P_\nu g_\nu)_l,(\mathcal P g)_l$ respectively. By
$H^1_\theta\subset L^\infty_\theta$ and Cauchy--Schwarz,
\begin{align*}
 \n{I_\nu^0[g_\nu]-I[g]}_{L^1_r L^2_\theta}
 &\lesssim
 \left(\sum_l\n{A_l-B_l}_{L^2_{\sigma,r,\theta}}^2\right)^{1/2}\\
 &\quad\times\left(\sum_l
   \n{(A_l,B_l)}_{L^2_{\sigma,r}H^1_\theta}^2\right)^{1/2}
 \longrightarrow0.
\end{align*}
The last factor is uniformly bounded by \eqref{tails} and Fatou. Thus
\eqref{Ifinal} is well defined, and the same argument gives convergence for weakly
converging directions under the limiting operator alone. The map from this
intensity space to the responses is bounded by \eqref{kernel} and the scalar heat
estimate. The response is continuous, vanishes at zero and tends to zero at
infinity by the integrable Stokes kernel and exponential heat decay. This proves
the claimed weak sequential continuity. Applying Proposition~\ref{flatthm} gives
\eqref{balllimit}.

Finally the closed unit ball has compact image in this space and the supremum is
strictly positive by Section~\ref{inverse}. Norm homogeneity forces an optimizer
to have unit norm. For any maximizing sequence, choose a weakly convergent
subsequence of directions. Uniform convergence of the response implies the
limiting direction has unit norm and the times stay away from zero and infinity.
Weak convergence is then strong and a subsequence of the times converges to a
maximizing time. The same reasoning applies by \eqref{balllimit} to the nonlinear
near-maximizers.
To prove the assertion about frequencies, decompose a real datum
$g=\sum_{l>0}g^{[l]}$ into real axial pairs. Formula~\eqref{Ifinal}
contains no cross terms between pairs, because of axial averaging.
Put $C_l=\sup_{s,g=g^{[l]},\,\n g_{H^2}=1}
\n{\mathfrak Q_s(g)}_{L^2(\Opipe)}$.
By \eqref{tails} and \eqref{kernel}, $C_l\lesssim L^{-2/3}$.
Hence
\[
 \sup_s\n{\mathfrak Q_s(g)}_{L^2(\Opipe)}
 \le\sum_{l>0} C_l\n{g^{[l]}}_{H^2}^2
 \le(\max_{l>0}C_l)\n g_{H^2}^2 .
\]
The reverse inequality between the suprema follows by restriction.
Each occupied pair in a maximizer must attain the global value at
the same time after its own normalization. This is possible only for
a fixed finite set of frequencies. This proves Theorem~\ref{constant}.
The value of $C_*$ is specified by the variational formula above.\par

\section{A single snapshot determines the leading response}\label{snap}
The slow response can be tested at any one positive slow time.
This gives a criterion for vanishing of the leading term that does
not require taking a supremum over time. Put $\mathcal H$ equal to the solenoidal
disk $L^2$ space with zero normal trace and no polar order zero, and $L^2_\perp$
equal to the scalars with zero angular mean at almost every radius.

\begin{theorem}\label{range}
For each fixed $s>0$, $\mathcal R_s:\mathcal H\to L^2_\perp$ is compact, injective
and has dense range. Thus the set of normalized limiting axial departures in
Theorem~\ref{wave} at this time is dense in $L^2_\perp$, even with $l$ fixed. Two
smooth annular waves at that frequency give the same limiting scalar field at this
one time exactly when their squared angular amplitudes differ by a radial
function.
\end{theorem}

\begin{proof}
Truncating the time integral away from zero proves compactness by the Stokes
spectral gap and compact resolvent, with norm error $O(\epsilon)$ at the omitted
end. For fixed angular order $n\ge1$ put $a_i=j_{n,i}$, $b_j=j_{n+1,j}$, the
positive Bessel zeros. In real phases paired by angular differentiation, the
matrix between $L^2$-normalized bases is, after signs,
\begin{equation}\label{snapshot}
 M_{ij}=\frac{4n b_j}{a_i}
 \frac{e^{-s a_i^2}-e^{-s b_j^2}}{(b_j^2-a_i^2)^2}.
\end{equation}
For clarity, the stream eigenfunction has radial factor $J_n(b_jr)-J_n(b_j)r^n$,
with gradient norm $b_j|J_n(b_j)|/\sqrt2$ using a normalized angular factor. It
satisfies both wall conditions by $J_{n+1}(b_j)=0$. Taking curl of the Stokes
eigenvalue equation and solving the regular radial ODE gives exactly these modes.
The scalar Dirichlet eigenfunction $\phi_i$ can be signed to have radial
derivative $\sqrt2 a_i$ at the wall. The normalizations follow by the Bessel
integral identity. Green's formula pairs the stream factor with $\phi_i$ to give
$J_n(b_j)\phi_i'(1)((b_j^2-a_i^2)^{-1}+a_i^{-2})$. The time integral and
$2\partial_\theta$ give \eqref{snapshot}.

We record the uniqueness argument explicitly. For either choice
$(u_i,v_j)=(a_i,b_j)$ or $(b_i,a_j)$, suppose
\[
 \sum_j c_j\frac{e^{-su_i^2}-e^{-sv_j^2}}{(u_i^2-v_j^2)^2}=0
 \quad\text{for every }i,\qquad |c_j|\lesssim(1+v_j)^{5/2}.
\]
For fixed order the two sequences grow linearly and have uniformly positive mutual
separation by the classical asymptotic $j_{n,k}=\pi(k+n/2-1/4)+O_n(k^{-1})$ and
the absence of common positive zeros \cite[Sec.~10.21]{DLMF}. The sum with the
first exponential is exponentially small times a polynomial, by splitting at
$v_j=2u_i$ (the tail is bounded by a constant times $\sum_{v_j>2u_i}v_j^{-3/2}$).
For the second sum split at $v_j=u_i/2$. Above this split the exponential beats
every power. Below it expand $(1-v_j^2/u_i^2)^{-2}$ to any fixed order $m$, giving
\[
 \sum_{k=0}^m (k+1)u_i^{-4-2k}
       \sum_j c_j e^{-s v_j^2} v_j^{2k}+O_{m,s}(u_i^{-6-2m}) .
\]
Successively multiplying by powers of $u_i$ and taking limits shows all the
displayed moments vanish. The analytic function $\sum_j c_j e^{-(s-z)v_j^2}$ on
$\Re z<s$ therefore vanishes identically. Taking $z\to-\infty$ on the real line
after isolating the smallest frequency, and repeating, proves $c_j=0$ for every
$j$.

Apply this argument first with $c_j=b_j f_j$ to the kernel, then with the
sequences interchanged and $c_i=g_i/a_i$ to the adjoint kernel. Both are trivial.
Orthogonality of angular orders completes the operator assertions. The last
statements follow by Corollary~\ref{design} and \eqref{curlforce}, using annular
support. Density allows the required input size to depend on the desired accuracy.
Compactness precludes a bounded inverse on this infinite-dimensional space.
\end{proof}

\begin{corollary}\label{diagnosis}
For any real zero-mean direction $g$ as in Theorem~\ref{constant} and
any $s_0>0$,
\[
 \mathfrak Q_{s_0}(g)=0
 \quad\Longleftrightarrow\quad
 \mathfrak Q_{(\cdot)}(g)=0
 \quad\Longleftrightarrow\quad
 I[g]\text{ is radial}.
\]
For families $h_0=d g_\nu$ on the ball of that theorem, the following
three conditions are equivalent as $\nu\downarrow0$.
\begin{enumerate}
 \item $\n{P_0u_3(s_0/\nu)-W}_{L^2(D)}=o(\mathcal B)$.
 \item $\sup_s\n{P_0u(s/\nu)-\Up}_2=o(\mathcal B)$.
 \item Every subsequential weak limit on the closed disk of
 \[
  \dd\mu_\nu(x)=\frac{\nu^{1/3}}{d^2}\int_0^\infty
 P_0\left((e_\theta(x)\cdot(\nn u)_h(t,x,z))^2\right)\dd t\,\dd x
 \]
 is rotation invariant.
\end{enumerate}
\end{corollary}

\begin{proof}
We extend the injectivity argument to the rough stress $I=I[g]$
in $L^1(\dd r;L^2_\theta)$. For normalized Stokes eigenvectors $v_j$
of fixed nonzero order, the coefficient
$|\langle f_I,v_j\rangle|$ is bounded by
$C\trc(Ie_\theta\otimes e_\theta)
\n{\D v_j}_2^{1/2}\n{\D v_j}_{H^1}^{1/2}\lesssim_I b_j^{3/2}$
by elliptic regularity. Formula~\eqref{snapshot} remains valid by first
integrating over $v\ge\epsilon$ in \eqref{map}, then taking
$\epsilon\downarrow0$ by \eqref{kernel} and absolute convergence of
each row, whose integrated tail is bounded at fixed $i,n,s$ by
$C\sum_{j>J} b_j^{-3/2}$. Thus $b_j\langle f_I,v_j\rangle$ obeys
the moment growth condition. If the snapshot vanishes, all these
coefficients vanish. Order zero is absent since $e_\theta\otimes e_\theta$
contracts to zero against the gradient of a swirl. Spectral convergence
in the Stokes domain implies convergence in $H^2$, so one may test with
smooth compactly supported solenoidal fields. It follows that
$\operatorname{curl} G_I=0$ in the open disk. By \eqref{curlforce} in
distributions on annuli, $r I_n$ is constant on $(0,1)$ for each nonzero
polar order $n$. Integrability in $\dd r$ excludes a nonzero constant.
Conversely a radial $I$ annihilates all Stokes tests by angular averaging.

For the family assertion consider any subsequence with
$g_\nu\rightharpoonup g$ in $H^2$. The normalized mean converges
uniformly to $e_3\mathfrak Q_{(\cdot)}(g)$ by Theorem~\ref{constant}.
We claim also $\mu_\nu\rightharpoonup I[g]\,\dd y$.
Indeed the measures have bounded mass by \eqref{horizontal}.
For smooth tensor tests the normalized time-integrated horizontal stress
$\overline T\,\dd y$ of Proposition~\ref{flatthm} converges to
$I[g]e_\theta\otimes e_\theta\,\dd y$ by the estimates there before
applying $K_s$, \eqref{flatapprox}, and the intensity convergence above.
For rough initial data the same estimates pass by positive-time restart.
At fixed $\nu,d$ the omitted initial time interval contributes $o(1)$
by continuity, and the flat intensities converge by the linear bound.
The tensor measures are positive semidefinite, so taking the trace gives
weak convergence of their total energy measures including mass at the
boundary. The limit has no atom at the axis. Consequently contraction
with $e_\theta\otimes e_\theta$ also passes to the limit by cutting out
a small disk. This proves the claim. The equivalence follows by weak
compactness of the initial ball and the fixed-direction assertion.
\end{proof}

\section{The nonlinear response at amplitude \texorpdfstring{$\nu^{2/3}$}{nu to the power two thirds}}\label{finiteintro}
We turn to a class on which the quadratic scale reaches order one.
In this part the estimates are uniform over all radial profiles in a
bounded $H^2$ set. The axial and angular frequency sets and the
annulus are fixed. This restriction will be used in estimating the
interaction with the radial velocity of the error. The evolution of
the mean will now retain its nonlinearity.

Set $h=\nu^{1/3}$. We use $H$ for the scalar mean remainder in
the moving coordinates and $G_X$ for the metric $G$ of
Section~\ref{coords}. The symbol $F_l$ below denotes a prescribed
wave profile. On a fixed closed annulus of positive width in $0<r<1$
take
\[
 P^0[F]=\sum_{l>0}\Re\left[e^{ilz}\left(0,F_l,\frac{i}{lr}\partial_\theta F_l\right)\right],
 \qquad F_l(r,\theta)=\sum_n F_{n,l}(r)e^{in\theta}.
\]
The sets of positive axial frequencies and of angular orders for each are finite
and fixed. The $H^2$ functions $F_{n,l}$ have support in the annulus. The velocity
is given in polar components. Let
\begin{align*}
 I_\sigma&=\tfrac12\sum_{l>0}e^{-8l^2r^2\sigma^3/3}|F_l|^2,\qquad
 I=\int_0^\infty I_\sigma\,\dd\sigma,\qquad
 f=-\pr\dv(I e_\theta\otimes e_\theta),
\end{align*}
with the disk Leray projection $\pr$. Let $\St$ and $\Ht$ denote the positive
no-slip Stokes and Dirichlet Laplace operators. Define the two-dimensional
evolution on slow time by
\begin{align}
 (\partial_s+\St)m_*&=-\pr\dv(m_*\otimes m_*),& m_*(0)&=\eps^2 f,\label{disk}\\
 (\partial_s+\Ht)q_*&=2y\cdot m_*-\dv(m_*q_*),& q_*(0)&=0.\nonumber
\end{align}
The initial transverse field in \eqref{disk} has zero normal trace. Its tangential
trace is allowed to be nonzero.

\begin{theorem}\label{finite}
Take $\n{P^0[F]}_{H^2(\OO)}\le1$, $0<\eps\le\eps_0$ and $0<\nu\le\nu_0$. Let
\[
 u(0)=\Up+\eps h^2 P^0[F]+g,\qquad P_0g=0,\qquad
 \n g_{H^2(\OO)}\le \eps\nu ,
\]
with $g$ solenoidal and no-slip. There is a unique global strong solution and,
uniformly over these inputs,
\begin{align}
 \n{\nn u(t)}_2&\le C\eps h^2 e^{-b_0\sqrt\nu t},\label{decay}\\
 \int_0^\infty\n{\nu^{-1}P_0 u_h(s/\nu)-m_*(s)}_{L^3(D)}\dd s
  +\sup_{s\ge0}\n{P_0u(s/\nu)-\Up-e_3q_*(s)}_2
   &=o(\eps^2).\label{goal}
\end{align}
On the subspace of all such $P^0[F]$ without the norm constraint, if some $l$
carries at least two distinct angular orders, the exponent in \CM{}, Definition
1.2 is $2/3$. For $0<d\le c\nu^{2/3}$ the supremal mean and full departures on the
$H^2$ ball in the subspace are comparable respectively to $d^2\nu^{-4/3}$ and
$d+d^2\nu^{-4/3}$.
\end{theorem}

Here $o(\eps^2)$ means $\eps^2$ times a quantity tending to zero
as $\nu\downarrow0$, uniformly even when $\eps$ depends on $\nu$.
The constant in the radius and all comparison constants may depend on
the annulus, the spectra and the axial period. The subspace is closed
and infinite dimensional by the finite Fourier representation and the
closed support condition on the radial $H^2$ coefficients.
No restriction is imposed on the frequencies, support or radial
velocity of the smaller remainder $g$.

The proof has three steps. First we gain a power of $h$ on certain
radial forces by working on the time Fourier line. Second we construct
the main wave and solve for the largest terms of its mean, including
the part produced at the wall. Third we prove uniform estimates on
the remainder and identify the resulting solution of \eqref{disk}.
This will also prove Theorem~\ref{example}.

\subsection{Estimates on the annulus}\label{setup}
Use the coordinates and spaces of Section~\ref{coords} on finite
intervals, with a small full energy $E_X$. The choice of the drift
will be modified in Section~\ref{tangent}, without changing the
principal operator. Use the weight $b=b_1\sqrt\nu$ as before, small
enough for the flat estimates at rate $4b$. Radial norms use $\dd r$
unless specified differently.
Let $\cE(U)$ be the sum of $\n{e^{b\tau}U}_{L^\infty_\tau\cX}$ and the $L^2_{2b}$ norm of
\[
 \sqrt\nu\n{\nabla U}_{\cX}+\nu^{5/6}\n{\nabla^2 U}_{\cY}
 +\n{rU_r}_{L^2_r H^1_\theta H^1_z}.
\]
Choose a fixed slightly larger interior annulus $\mathcal I$ containing all wave
supports in its interior. For a polar angular and axial Fourier mode $(n,l)$,
$l\ne0$, write $L=|l|$, $p=(1+n^2+L^2)^{1/2}$. Define
\begin{equation}\label{radnorm}
 \HH(U)^2=\sum_{n,l} Lp\int_0^T\!\!\int_{\mathcal I}
       (|\partial_r U_{r,n,l}|^2+p^2|U_{r,n,l}|^2)\dd r\,\dd\tau,\qquad
 \ZZ(U)=\cE(U)+\HH(U).
\end{equation}
Here a radial integral over an annulus uses its radial interval. Cutoffs and fixed
frequency shifts preserving nonzero axial frequencies change $p,L$ by at most
fixed factors.

The ordinary linear estimate for the left side of \eqref{veq} is
$\ZZ(U)\lesssim\n{U(0)}_{H^2}+\nu^{-1/2}\n{F_{\rm ord}}_{L^2_{2b}\cY}$.
Indeed apply Lemma~\ref{linlem} with the actual map as reference.
On this annulus $K\asymp p$ in \eqref{vrmodal}, giving the
additional $\HH$ bound. The same proof works at the full weight
for a flat solution.

\paragraph{Trace after modulation.}
Fix an input mode $(n',l')$, $l'\ne0$, with $L',p'$ comparable to $L,p$, and let
$z(\tau,r)$ be its radial component cut off smoothly in $\mathcal I$. Extend by
zero in time. Put
$D_z=\sqrt{Lp}\n{(\partial_r z,pz)}_{L^2(\dd\tau\,\dd r)}$.
For $z$ multiplied by any smooth factor uniformly bounded with one radial
derivative, one has
\begin{equation}\label{fttrace}
 \left\|\sup_r|\widehat z(\omega,r)|\right\|_{L^2_\omega}\lesssim \frac{D_z}{p\sqrt L}.
\end{equation}
Indeed apply the interval inequality $\sup |q|^2\le2\n q_2\n{q'}_2$ to the time
Fourier transform, then Cauchy--Schwarz and Plancherel. In particular the factor
may include $e^{4b\tau}$ times a polynomial in $h\tau$ times $e^{-c(h\tau)^3}$. If
$z^h$ denotes convolution in $r$ by a fixed smooth mollifier of radius $h$, with
the cutoff equal to one on the needed supports, then
\begin{align}
 \n{z-z^h}_{L^2_{\tau,r}}&\lesssim h D_z/\sqrt{Lp},\label{moll}\\
 \left\|\sup_r|\widehat{\beta\,\partial_r^j z^h}(\omega,r)|\right\|_{L^2_\omega}
 &\lesssim_j h^{-j}D_z/(p\sqrt L)\label{molltrace}
\end{align}
when $\beta,\partial_r\beta$ are uniformly bounded. For \eqref{molltrace} use
\eqref{fttrace} with the derivative placed on the mollifier, bounding the $L^2$
norms both of the function and of its first derivative by $C_jh^{-j}$ times the
corresponding input norms. These facts apply equally to data truncated at any
observation time.

\section{Modulated forcing at nonzero output}\label{special}
We use the following two types of force on the flat linearized equation with zero
initial data. All profiles below are supported in the fixed annulus. For the first
type let $m$ be a fixed nonzero axial frequency, let the output $l=l'+m$ be
nonzero, and likewise shift the angular order by a fixed integer. In each polar
component the force at this output is of the form
\begin{equation}\label{typeone}
 h e^{-imW\tau}\beta(h\tau,r) z(\tau,r).
\end{equation}
At $\sigma=h\tau$, require
$h^j\partial_r^j\beta$ and its first radial derivative to be bounded by
$C_j e^{-c\sigma^3}$ for $0\le j\le 4$. Profiles may depend on $h$. A finite sum
of such shifts is allowed. For the second type the output orders are fixed,
$l\ne0$, and the only component is radial, with value $g$. Define $D_g$ by
\begin{equation}\label{typetwo}
 \n{(g,h\partial_r g)}_{L^2_{4b}L^2_r}\le h^{1/2}D_g .
\end{equation}
For a single mode let $\LL$ consist of the flat estimates for $U$ with weight
$4b$, namely its $L^\infty\cX_l$ norm, the $L^2$ norm of $\nu^{-1/2}\mathcal
G_l(U)$ from \CM{}, (20.6), and the weighted annular norm in \eqref{radnorm}. In
the low range the graph terms are
\[
 \sqrt\nu\n{\nabla_l U}_{\cX_l},\qquad
 \nu^{5/6}L^{2/3}\n{\nabla_l^2U}_{\cY_l},\qquad L\n{-ir U_r}_{Z_l},
\]
as on p.~319 of \CM{}. We take a square sum over modes for these estimates.

\begin{lemma}\label{speciallem}
For $\nu L^2\le2$ the flat output in $\LL$ is bounded by $C D_z$ for
\eqref{typeone} and $C D_g$ for \eqref{typetwo}. Estimates are uniform under
extension of the sources by zero outside the interval considered. At high axial
frequencies \eqref{typeone} is already bounded in $L^2_{4b}\cY_l$ by $C\sqrt\nu
D_z$.
\end{lemma}

\subsection{Reduction to two scalar equations}
We begin the proof of Lemma~\ref{speciallem}.
Use $Q=-4b+i(\omega+lW)$ on the time Fourier line after multiplication by
$e^{4b\tau}$. Below, estimates of stationary expressions in time mean $L^2_\omega$
norms, equivalently space-time norms by Plancherel. We specify the scalar facts we
need to allow for intermediate expressions that need not be causal.

For $n\ne0$ put $\kappa=(n^2+L^2r^2)^{1/2}$ and $k=\kappa/r$
as in Section~\ref{scatt}. Multiplying the first equation of
(14.7) of \CM{} by $-1$ gives the system
\[
 \begin{split}
 (Q-\nu T)w&=-ilc\Phi-2\nu nlT o+g_1'+g_2,\qquad w=T\Phi,\\
 (Q-\nu S)o&=-2in\Phi/\kappa^2+2\nu nl w/\kappa^4+\xi ,
 \end{split}
\]
where $T,S=\partial_r^2+(r^{-1}\mp2L^2r/\kappa^2)\partial_r-k^2$ respectively,
$c=4n^2/\kappa^2$. The potential $\Phi$ is clamped at the wall and $o$ is
Dirichlet. In terms of the velocity force $(A,C,H_3)$,
$g_1=-(n C+lr H_3)$, $g_2=(r^{-1}-2L^2r/\kappa^2)g_1+ir k^2 A$ and $\xi=(lr
C-nH_3)/\kappa^2$. In particular on the annulus
\begin{equation}\label{coupcost}
 |g_1|+p^{-1}|g_2|+p^2|\xi|
 \lesssim p|(A,C,H_3)|.
\end{equation}
For the poloidal vorticity define the graph quantity
\[
 M(w,\Phi)=(\nu L)^{1/4}\n w_s+\sqrt\nu\n{kw}_s
 +\nu^{5/6}L^{2/3}\n{w'}_s+\sqrt L\,J(\Phi),\qquad J(\Phi)=\n{\sqrt\kappa D_k\Phi}_s ,
\]
where locally $s=1/2$ is the spatial weight index of \CM{}, $\|\cdot\|_s=L^2(\dd
r)$, $D_k=(\partial_r,k)$. Put $\rho=\min(1,p(1-r))$. It suffices to bound the
four quantities below to control $\LL$.
\begin{equation}\label{suff}
 \n M_{L^2_\omega},\quad \n{\rho w}_{L^\infty_\tau L^2_s},\quad
 L\n{\kappa^2 o}_{L^\infty_\tau L^2_s},\quad
 \sqrt\nu L\n{\kappa^2D_k o}_{L^2_\omega L^2_s}
 +\nu^{5/6}L^{5/3}\n{r\kappa S o}_{L^2_\omega L^2_s}.
\end{equation}
The time suprema are taken on inverse transforms of weighted quantities. This is
Lemmas~5.9, 19.7 and (19.2) of \CM{}.

We use the following consequence of Lemmas~14.15 and 19.1--19.5 there. A
whole-line solution with square-integrable graph has \eqref{suff} bounded by
\begin{equation}\label{rough}
 C\nu^{-1/2}\n{(g_1,g_2/k,Lr\kappa\xi)}_{L^2_\omega L^2_s}
   + C\sqrt L\n{J(\Phi_a)}_{L^2_\omega}
\end{equation}
when the additional sources are $-ilc\Phi_a,-2in\Phi_a/\kappa^2$ for a given
zero-wall potential. Indeed, for $N=|n|$, the two additional costs
on the right of (14.13) are bounded pointwise in frequency by
\[
 \frac{J(ilc\Phi_a)}{N\sqrt L}
 +\frac{\sqrt L}{N}
   \n{\kappa^{5/2}D_k(2in\Phi_a/\kappa^2)}_s
 \lesssim \sqrt L\,J(\Phi_a).
\]
Here $|c|+|c'|/k\lesssim1$ and $|\kappa'|/\kappa\le k$.
Thus Lemma~14.15 bounds $M$ and the toroidal first derivative.
Apply Lemmas~19.1 and 19.3 to the ordinary toroidal sources and to
$-2in(\Phi+\Phi_a)/\kappa^2$ respectively. Their spatial estimates
use only the Fourier line. In Lemma~19.5 the extra pairing is bounded by
\[
 \left|\int ilc\Phi_a\,\rho^2\overline{T\Phi}\,\dd r\right|
   \lesssim L J(\Phi_a)J(\Phi).
\]
This follows by integration by parts using $|c'|+|\rho'|\lesssim k$ and the wall
factor. To justify the time suprema one may first truncate the weighted
Fourier transforms of all sources to $|\omega|\le R_0$. The same
truncation on the output solves the system, and time differentiation
is bounded on the truncated space. Apply the energy tests in
Lemmas~19.1, 19.3 and 19.5 on $(-T,t)$, with shift $4b$. At fixed
parameters the truncated spatial energies are integrable on the line
by the graph bounds. Choose $T\to\infty$ with their sum at $-T$
tending to zero. All estimates are independent of $R_0$, and applying
them to differences gives convergence of the time traces. Plancherel
identifies the limit with the original output. Thus no preservation of
time support under frequency localization is required.

For $n=0$ use $U_r=i\psi$, $w=B\psi$, $B=\partial_r^2+r^{-1}\partial_r-k^2$,
$k^2=r^{-2}+L^2$, $K=1+Lr$. Here
\[
 (Q-\nu B)w=il^2 A-l H_3'=g_1'+g_2,\qquad (Q-\nu B)U_\theta=C .
\]
The poloidal estimates use $L^2_a=L^2(r^2\dd r)$, $a=-1/2$, in place of $L^2_s$ in
$M$, and $J(\psi)=\n{\sqrt K D_k\psi}_a$. Replace $\rho$ by
$L(1-r^2)/(1+L(1-r^2))$, comparable to $\rho$. The $M$ and weighted vorticity
supremum suffice for the meridional part of $\LL$ by Lemma~18.2, Steps~4--5. For
annular errors $(f_1'+f_2)$ in the $w$ equation their cost is at most
$C\nu^{-1/2}\n{(f_1,f_2/p)}_{L^2_\omega L^2_r}$ by taking $H_3=-f_1/l$,
$A=f_2/(il^2)$. Swirl forcing costs $C\nu^{-1/2}\n{KC}_{L^2_\omega L^2_s}$ by
Lemma~18.3. For the axisymmetric swirl at fixed parameters the scalar bounds
needed for reconstruction are the supremum of $K^2 U_\theta/r$ in
$L^2_s$ and the space-time norms of $\sqrt\nu K^2 D_k U_\theta/r$
away from the axis and $\nu^{5/6} L^{2/3}K B U_\theta$.
In the first derivative bound at the axis use the combination
$(U_\theta/r)'$ of Lemma~5.10 of \CM{}.
The particular swirl constructed below is supported on the annulus.
For the ordinary remainder use Lemma~18.3 directly.
The same Fourier truncation applies. In particular for a rough annular
source one may translate compactly time-supported approximants to
positive time, use Lemmas~18.2--18.3, and then translate back on
the weighted line. Uniqueness there follows from the Dirichlet
resolvent and the nonvanishing wall moment in Lemmas~13.2--13.4.

\paragraph{Slope correction.}
For either order let $T_0$ stand for the poloidal elliptic operator,
$v=T_{0,D}^{-1}u$ its regular Dirichlet inverse on a candidate vorticity, and
$m_b=v'(1)$. A wall slope is removed by subtracting $m_b U_b/V_b'(1)$ from $u$,
where $(Q-\nu T_0)U_b=0$, $U_b(1)=1$, $V_b=T_{0,D}^{-1}U_b$. By \CM{}, Lemma~14.4
and the proof of Corollary~13.5, its cost in $M$ is bounded by
\begin{equation}\label{wall}
 B_b |m_b|,\quad
 B_b\lesssim \sqrt L+[(\nu L)^{1/4}+\sqrt\nu p]A_b^{1/2}
       +\nu^{5/6}L^{2/3} A_b^{3/2},\quad
 A_b=p+(L/\nu)^{1/3}+\sqrt{|\omega|/\nu}.
\end{equation}
In particular $B_b\le C(1+p)^C(1+|\omega|/L)^{3/4}$. Its weighted vorticity in the
spatial norm is bounded by $Cp A_b^{-1/2}|m_b|$. For $n\ne0$ this follows from
(14.6) and Step~2 of Lemma~14.4, using $\rho\le p(1-r)$ on the outer half and
exponential smallness on the inner half. For $n=0$ use (13.4). The moment kernel
for $m_b$ is exponentially small on the fixed annulus with its first derivative
bounded by $Cp e^{-c p}$, by Lemma~14.3, Step~1 and the corresponding
$I_1(Lr)/I_1(L)$ in Section~18. Factors polynomial in $p$ may be absorbed by
decreasing $c$.

\subsection{Near and away from the transport frequency}
We prove the first assertion of Lemma~\ref{speciallem}. Normalize $D_z=1$. Since
$\n{p z}_2\lesssim(pL)^{-1/2}$ on space-time, for $p\ge h^{-1}$ the ordinary
estimate suffices. This includes high axial frequencies. For $p<h^{-1}$ replace
$z$ by $z^h$ in \eqref{typeone}. The ordinary cost of the difference is at most $C
h^{-3/2}h^2\sqrt{p/L}\lesssim1$ by \eqref{moll}.

Denote the transformed force after smoothing and weighting by $F$. For $h\le y\le
1$ let the subscript $y$ denote restriction to $|\omega+lW|\le C L y$. We have for
$0\le j\le2$
\begin{equation}\label{band}
 \n{p\partial_r^j F}_{L^2_{\omega,r}(y)}
 \lesssim h^{1-j}\sqrt{y/L}.
\end{equation}
In fact the unmodulated transform is evaluated at $\omega'=\omega+mW(r)$. After
this change at fixed $r$, the radial set satisfies $|\omega'+l'W|\le C L y$, of
length at most $C y$ on the fixed annulus. Apply \eqref{molltrace}, placing powers
of $h\tau$ from phase derivatives into the bounded factors. Without restriction
the same estimate holds with $y=1$. The estimates also hold for
$(g_1,g_2/p,p^2\xi)$ in place of $pF$, by the modal formulas. For $n=0$ replace
$p^2\xi$ by $pC$.

Let $\chi_0$ be a smooth even cutoff equal to one on $[-1,1]$ and zero outside
$[-2,2]$. Set
\[
 \lambda=\omega+lW(r),\quad \alpha=\chi_0(\lambda/(Lh)),\qquad
 R=(1-\alpha)/Q .
\]
The portion $(\alpha g_1,\alpha g_2,\alpha\xi)$ costs $O(1)$ in \eqref{rough} by
\eqref{band} at $y=h$. When the derivative is taken on $\alpha$ the additional
term $\alpha' g_1$ must also be considered. We choose the vorticity particular
solution
\begin{equation}\label{part}
 u= R(g_1'+g_2)-\frac{\alpha' g_1}{Q}.
\end{equation}
Indeed $Qu=(g_1'+g_2)-[(\alpha g_1)'+\alpha g_2]$. The additional term in
\eqref{part} has the same band estimates as $R g_1'$ at $y\asymp h$. The toroidal
particular solution is $o^a=R\xi$, or $U_\theta^a=RC$ at order zero.

Split the high-pass multiplier smoothly into dyadic bands $|\lambda|\asymp Ly$,
$y\ge h$. Include a first band covering the support of $\alpha'$. Denote the
pieces by $u_y,o^a_y$. Put $d_y=\min(y,1)$. On each piece $|R|\lesssim1/(Ly)$,
each of the first two radial derivatives costs at most $C/d_y$ in this bound, and
$p\le h^{-1}$. Consequently
\begin{align}
 \n{u_y}_{L^2_{\omega,r}}+h\n{u_y'}_{L^2_{\omega,r}}
 &\lesssim \frac{\sqrt{d_y}}{L^{3/2} y},\label{uys}\\
 Lp^2\sum_{j=0}^2 h^j\n{\partial_r^j o^a_y}_{L^2_{\omega,r}}
 &\lesssim \frac{h\sqrt{d_y}}{\sqrt L\,y}.\label{oys}
\end{align}
For $n=0$ replace $Lp^2 o^a_y$ by $p^2 U_\theta^a$ in \eqref{oys}, using $p\asymp
L$ in that case.

For the poloidal part, \eqref{uys} sums to $C h^{-1/2}L^{-3/2}$, both for $u$ and
$h u'$. Thus the first three terms in $M$ and also
$\sqrt\nu\n{(u',pu)}_{L^2_{\omega,r}}$
are bounded. In particular the defect $\nu T_0 u$ costs $O(1)$ as a rough source
by writing its principal part as a derivative. To estimate the potential and the
slope we use the cancellation in $g_1'$ before taking norms. For either elliptic
operator, a test for $J(T_{0,D}^{-1}u)$ on the annulus has bounded supremum and
derivative of $L^2$ norm at most $C\sqrt p$. More explicitly, the duality of
\CM{}, Lemma~14.2 uses $\kappa z$ with $J(z)\le1$. For $n=0$ use $r^2 K z$ with
$J(z)\le1$ by testing the elliptic equation against $r K\bar v$ in $r\,\dd r$. The
conjugating weight $\sqrt{r K}$ has logarithmic derivative divided by $k$
uniformly smaller than one, since $(1+x/(1+x))/(2\sqrt{1+x^2})<1$ on $[0,\infty)$
and tends to zero. The annular estimates then follow from $J(z)$ and interval
interpolation. At each $\omega$ the radial support of the piece has length at most
$C d_y$. Integrating $g_1'$ by parts, using \eqref{band} and Cauchy--Schwarz in
$r$, gives
\begin{equation}\label{dualband}
 \sqrt L\n{J(T_{0,D}^{-1}u_y)}_{L^2_\omega}
 \lesssim \frac{h\sqrt{d_y}}{L y}
             \left(\sqrt p+\frac{\sqrt{d_y}}{y}+p\sqrt{d_y}\right).
\end{equation}
For the last term $g_2$, a sharper bound follows from the $L^2$ norm of the test,
at most $C/\sqrt p$ on the annulus. Thus $p\sqrt{d_y}$ there can be replaced by
$\sqrt p$. The resulting dyadic sum is bounded by $C(1+\sqrt{hp})/L$. The same
argument with the moment kernel yields a bound for the sum of
$\n{(1+|\omega|/L)^{3/4}m_b(u_y)}_{L^2_\omega}$ by $C e^{-cp}$. Indeed the
derivative and supremum of this kernel have exponential decay, and for $y>1$ the
tail after weighting is $O(y^{-1/4})$. It follows from \eqref{wall} that the
clamped correction has bounded $M$ norm and bounded weighted vorticity supremum,
the latter by Cauchy--Schwarz in $\omega$ since $(1+|\omega|/L)^{-3/4}$ has $L^2$
norm $C\sqrt L$. To see the summability explicitly, after using the
$L^2$ test for $g_2$ in \eqref{dualband} the two contributions for
$y\le 1$ are bounded by
$C(h\sqrt p\,y^{-1/2}+h y^{-1})/L$.
For $y>1$ they are bounded by $C(h\sqrt p\,y^{-1}+h y^{-2})/L$.
Here the derivative of the multiplier used in the integration by
parts satisfies $|\partial_r R_y|\lesssim 1/(Ly^2)$ also for $y>1$,
by $\partial_r\lambda=lW'$ and the band cutoff.

\paragraph{The supremum without a logarithm.}
For $u$ itself summing the $L^1_\omega$ bounds of all the pieces could lose a
logarithm. Instead use \eqref{part} before the dyadic split. The inverse time
kernel of
$(1-\chi_0(\lambda/(Lh)))/(-4b+i\lambda)$
as a function of $\lambda$ is uniformly bounded. To see this, the kernel for the
full reciprocal is a one-sided exponential of modulus at most one, and the
low-frequency cutoff is convolution by a kernel of bounded $L^1$ norm. The term
$\alpha'/Q$ has the same bound times $C/h$, since it is
$(l/L)W'h^{-1}\chi_0'(\lambda/(Lh))/(-4b+i\lambda)$.
All its $r$ dependence after the shift is confined to $(l/L)W'$. These
kernels may act on data extended to both sides of the interval.

Inverting at a fixed time $\tau$ and removing $e^{-ilW\tau}$ results in a sum of
expressions
\[
 p\,h^j\int e^{il'W v}\mathcal K(\tau-v)\beta_1(v,r)\partial_r^j z^h(v,r)\,\dd v,
 \qquad j=0,1,\qquad \n{\mathcal K}_\infty\lesssim1.
\]
Here $\beta_1$ and its first radial derivative are bounded uniformly. In $g_1'$
the phase derivative supplies $hv$, derivatives on $z^h$ retain $h$, and in $g_2$
the additional factor $ph$ is bounded. The weight $e^{4bv}$ is absorbed by the
profile. Apply \eqref{molltrace} with the bounded kernel included in the time
factor and evaluate the transform at $-l'W(r)$. Since $|l' W'|\gtrsim L$ on the
annulus, the $L^2_r$ norm of each expression is $O(1/L)$ uniformly in the
observation time. This proves the required supremum for the clamped vorticity.

For the toroidal term the dyadic sum itself suffices. At fixed $r$ the frequency
length is $O(L y)$, so \eqref{oys} gives an $L^\infty_\tau L^2_r$ bound for $Lp^2
o^a$ by $C\sum_{y\ge h}h\sqrt{d_y/y}\lesssim1$. In space-time \eqref{oys} sums to
$C\sqrt{h/L}$ for $Lp^2(o^a,h(o^a)',h^2(o^a)'')$. This bounds both graph terms in
\eqref{suff} and the ordinary error cost
$\sqrt\nu L\n{r\kappa S o^a}_{L^2_\omega L^2_s}\lesssim1$,
using $\nu=h^3$ and $p\ge L$. The axisymmetric swirl obeys the same assertions
with $p^2 U_\theta^a$ in place of $Lp^2o^a$, since its support stays in the fixed
annulus.

Subtract the clamped poloidal and toroidal particular solutions from the actual
flat output on the Fourier line. In addition to the low-pass and diffusion errors
just estimated, the new right sides contain $-ilc\Phi_a,-2in\Phi_a/\kappa^2$ from
the clamped particular potential and the two viscous couplings. The former are
covered by \eqref{dualband}, \eqref{wall} and \eqref{rough}. The latter cost at
most the first-derivative toroidal term and the $\sqrt\nu\,kw$ term of the
particular solutions, by \CM{}, Lemma~14.15, Step~1. The order zero equations have
no such couplings. This proves the assertion for \eqref{typeone}.

\subsection{A radial force on a fixed annulus}
Consider \eqref{typetwo}, with fixed orders. It produces only a poloidal source
$g_2=d(r)\widehat g$ with smooth coefficient on the annulus, where the hat
includes the weight. First solve the uncoupled equation without curvature for a
clamped potential. We give the estimates with
$G=\n{g_2}_{L^2_{\omega,r}}+h\n{\partial_r g_2}_{L^2_{\omega,r}}$, so $G\lesssim
h^{1/2}D_g$.

Take first frequencies for which the real critical radius $R$ defined by
$\omega+lW(R)=0$ lies in a fixed slightly enlarged closed interior annulus. For
the Dirichlet solution
$(Q-\nu T_0)u=g_2$, $u(1)=0$, write $U=\n u_j$ and $E=\n{D_k u}_j$, $j=s$ for
$n\ne0$ and $j=a$ otherwise. At each such frequency
\begin{equation}\label{air}
 U+h E\lesssim h^{-1}\n{g_2}_j .
\end{equation}
For $n=0$ this is Lemma~13.2 of \CM{}. For $n\ne0$ use the proof of Lemma~14.1
with an undifferentiated right side. The real part gives $\nu E^2\lesssim 4b
U^2+\n{g_2}_j U$. The signed imaginary part bounds $h$ times the squared norm
outside $|r-R|\le Ch$ by $C(\n{g_2}_j U+\nu E^2+\nu EU/h)$. Averaging from a
neighboring interval as in Step~3 there adds only $C h^3E^2$ to bound $hU^2$.
Absorb by Young's inequality and $b=o(h)$.

We claim
\begin{equation}\label{potnear}
 J(T_{0,D}^{-1}u)+|m_b(u)|\lesssim h^{-1/2}\n{g_2}_j .
\end{equation}
Use the dual tests for $J$ from \eqref{dualband}, or the smooth slope kernel. In
the band of width $O(h)$ around $R$ and in a wall strip of the same width, the
cost is $C\sqrt h U$. Outside, write $u=(g_2+\nu T_0 u)/Q$ and integrate by parts
on the latter term with smooth cutoffs. Near $R$ use the bounded supremum and
first derivative in $L^2$ of the test, $\n{1/Q}_2\lesssim h^{-1/2}$ and
$\n{\partial_r(1/Q)}_2\lesssim h^{-3/2}$ off the band. The cutoff derivatives cost
at most the latter power. The bound is
$C h^{-1/2}\n{g_2}_j+C\nu h^{-3/2}E\lesssim h^{-1/2}\n{g_2}_j$
by \eqref{air} and $\nu=h^3$. Away
from $R$ the multiplier and derivative are bounded, apart from the wall cutoff
which costs $O(h^{-1})$. At the axis the integration uses the weighted energy
forms. For $n\ne0$ the test is $\kappa z$ with $\n{D_k z}_s\lesssim1$, and the
slope kernel $a_T H_b$ has $a_T=p_T^2r/\kappa^2$ and $H_b=O(r^{|n|})$ as in
Lemma~14.3. Here $p_T^2=n^2+L^2$. For $n=0$ the tests are $r^2Kz$ or $r
I_1(Lr)/I_1(L)$, with $\n{D_k z}_a\lesssim1$. Dividing by the measure density
$r^2$ in the latter case gives functions bounded in the $D_k$ norm with weight
$r^2$, including the smooth slope test that is constant at zero. These bounds
justify the integration at the axis by density and prove \eqref{potnear}.

Apply the slope correction \eqref{wall}. The corrected $M$ norm in frequency is
$O(h^{-1/2}G)$ by \eqref{air}--\eqref{potnear}, since the orders and this
frequency interval are bounded. To get the time supremum for $u$, without the wall
term, test its transformed-back Dirichlet equation in the weighted norm, from a
sequence of times tending to $-\infty$. The bound on the squared supremum is
$C( b h^{-2}+h^{-1})G^2\lesssim h^{-1}G^2$ by \eqref{air}. The wall term in the
weighted vorticity supremum follows from \eqref{wall} and Cauchy--Schwarz on the
bounded frequency interval.

On the complementary frequencies $|Q|\gtrsim1+|\omega|$ on the support, taking the
enlarged annulus strictly larger than the supporting interval. Use the particular
vorticity $u=g_2/Q$ and its slope correction. Thus $\n{(1+|\omega|)(u,h
u')}_{L^2_{\omega,r}}\lesssim G$, which gives $M$ and weighted supremum bounds of
order $C G$ for this pair by \eqref{wall} and elliptic duality.
In fact $\|(1+|\omega|)m_b(u)\|_{L^2_\omega}\lesssim G$ by the
annular moment kernel. This covers the $3/4$ power of the frequency
in $B_b$ for the graph. For the supremum use
$p A_b^{-1/2}\lesssim 1$ at fixed orders and
$(1+|\omega|)^{-1}\in L^2_\omega$ for both terms. The diffusion
defect $\nu T_0 u$ costs $C\sqrt\nu h^{-1}G$ by its divergence form. Now subtract
the particular solutions from the coupled equation and use \eqref{rough} for the
curvature and viscous couplings as before. This proves \eqref{typetwo} and
finishes Lemma~\ref{speciallem}.

\section{Transfer to moving coordinates}\label{moving}
Use the smallness assumption $E_X\le k_0$ of \CM{}, p.~326, on the displacement
and amplitude only. For the linear left side of (23.7) the estimate
\begin{equation}\label{alllin}
 \ZZ(U)\lesssim \n{U(0)}_{H^2}+
   \nu^{-1/2}\n{F_{\rm ord}}_{L^2_{2b}\cY}
   +\left(\sum D_z^2\right)^{1/2}+\sum D_g
\end{equation}
holds for ordinary forces plus the forces in Lemma~\ref{speciallem}. The last sum
is over a fixed finite set. The constants are uniform when the profile bounds in
Section~\ref{special} and the frequency shifts are fixed. Multiplicative constants
on the special sources multiply their costs.

Here are details of the transfer. High axial outputs are ordinary. For the low
ones subtract the zero-data flat solution $U^f$ from Lemma~\ref{speciallem} for
the special forces $F^f$ alone, extended by zero after the observation interval.
In the projected equation, with the operators of \CM{}, Lemmas~20.8--20.9, the two
additional terms are
\[
  (\Pi_\tau-\Pi_0)F^f,\qquad (A_0-A_\tau)U^f .
\]
The second has $L^2_{2b}\cY$ cost at most $C\sqrt\nu\,\LL(U^f)$ by Step~2 of
Lemma~22.4, which uses only the flat graph at rate $4b$. For the first term the
projection identity and (20.2)--(20.3) give a multiplier of size $C
E_X((\nu\tau)^{3/4}+\nu\tau)$ in $\cY$. In losing
two weights $b$ the multiplier costs at most $C E_X\nu^{3/8}$.
In $L^2_{4b}\cY_l$ the two forces cost at most $C h D_z$ and
$C h^{1/2}D_g$ respectively by \eqref{radnorm} and \eqref{typetwo}.
Since $3/8+1/6>1/2$, both differences of projections have the required
bound. The projected terms belong to the common solenoidal range.
Apply the ordinary linear estimate to the remainder. This proves
\eqref{alllin} on every finite interval, by the same extension of
coefficients and uniqueness as for Lemma~\ref{linlem}.

\paragraph{Short-time bounds.}
For $M=\D\eta$ we record the following consequences of the full
energy with zero initial coordinates.
\begin{align}
 |M|_w+|a-1|&\lesssim E_X\min(1,\nu\tau),&
 \n M_{L^\infty_r H^1_\theta}&\lesssim E_X\min(1,(\nu\tau)^{3/4}),\label{smallm}\\
 |D_y M|_w &\lesssim E_X\min(1,(\nu\tau)^{1/2}),&
 |u|_w&=\n u_{L^2(\dd r;H^1_\theta)} .\label{smalldm}
\end{align}
These are the estimates in \eqref{m1} with no fast component,
using \eqref{interp} also on the first derivative in flat measure.
In particular the coefficients multiplying $\D V$ in $S_c$ are
bounded in $|\cdot|_w$ by $C\nu E_X\min(1,(\nu\tau)^{1/2})$ by
the dilation estimate in Section~\ref{closing}.
The zeroth-order coefficients cost $C\nu E_X$.

\section{Wave expansion and the two mean forces}\label{wavefinite}
For each signed input frequency and each nonzero sum of two signed
input frequencies use one index $j$ and denote that frequency by $l_j$.
Take $\sigma=h\tau$ and write
\[
 \begin{gathered}
 k_j=-l_j W'=2l_j r,\quad E_j=e^{il_j(z-W\tau)},\quad
 G_j=e^{-k_j^2\sigma^3/3},\\
 D_j=\partial_\sigma+k_j^2\sigma^2,\quad
 B_j=i\sigma(k_j'+k_j/r+2k_j\partial_r).\end{gathered}
\]

On positive input frequencies set $A_j=\eps G_j F_{l_j}/2$.
Use conjugates on negative input frequencies and zero on the remaining
outputs. Put $C_j=i\partial_\theta A_j/(l_jr)$.
The following two terms account for interactions with $l_a+l_b=l_j$,
written as $a+b=j$.
\[
 (N_{\theta,j},N_{3,j})=
  \sum_{a+b=j}
  (A_a r^{-1}\partial_\theta+i l_b C_a)(A_b,C_b).
\]

For the moment take smooth profiles and choose corrections $a_j,b_j$ by
\begin{align}
 D_j a_j&=B_j A_j-N_{\theta,j},\qquad a_j(0)=0,\nonumber\\
 2 b_j+\sigma D_j b_j&=
 \frac{l_j}{k_j}\left(N_{3,j}-\frac{i}{l_jr}\partial_\theta N_{\theta,j}\right)
       -\frac{2\sigma}{r^2}\partial_\theta A_j .\label{morecorr}
\end{align}
Use the bounded solution at zero. If the right side is $R_j$ then
$b_j=G_j\sigma^{-2}\int_0^\sigma v G_j(v)^{-1}R_j(v)\dd v$.

The analogous formula for $a_j$ has factor $G_j$ and integrand
$G_j(v)^{-1}$ times its right side. These preserve cubic exponential
decay, with a possibly smaller constant, by the bound on
$G_j(\sigma)/G_j(v)$ for $0\le v\le\sigma$. They also preserve the
required conjugate symmetry.
Our approximate fluctuation $P$ is the sum over $j$ of $E_j$ times
\begin{equation}\label{pack}
 \begin{split}
 P_{r,j}&=h^4 b_j,\qquad P_{\theta,j}=h^2 A_j+h^3 a_j,\\
 P_{3,j}&=\frac{i}{l_j r}\partial_\theta P_{\theta,j}
    -h^3\frac{k_j\sigma}{l_j} b_j
    +\frac{ih^4}{l_j}(\partial_r+r^{-1})b_j .
 \end{split}
\end{equation}

The formula for $P_{3,j}$ imposes solenoidality exactly. The field
is real and supported away from both endpoints in $r$.
Let $\mathcal L_0=\partial_\tau+W\partial_z-2r(\cdot)_r e_3-\nu\Delta$. We claim
\begin{equation}\label{packres}
 \mathcal L_0P+\nn(P\cdot\nabla P)
 = -h^4\nn\!\left[\frac{(\sum E_j A_j)^2}r\right]e_r
   +O_{\cY}(\eps h^5 e^{-c\sigma^3}).
\end{equation}

Indeed conjugation of scalar transport-diffusion by $E_j$ gives
$hD_j-h^2 B_j$ plus the ordinary spatial diffusion operator with
coefficient $-h^3$. Frame derivatives also have the factor $h^3$.
At order $h^4$, the angular equation is the first equation of
\eqref{morecorr}. The coefficient in the axial equation is
\[
 \frac{i}{l_j r}\partial_\theta(B_j A_j-N_{\theta,j})
 -B_j C_j-\frac{k_j}{l_j}(2b_j+\sigma D_j b_j)+N_{3,j}.
\]
The commutator of the first term with $B_j$ contributes
$-2k_j\sigma\partial_\theta A_j/(l_jr^2)$, so this vanishes by the
second equation of \eqref{morecorr}. Radial transport has a factor
$h^4$ from $P_r$ and the radial linear defect starts at order $h^5$.
The remaining order-$h^4$ radial term comes from differentiation
of $e_\theta$.

\paragraph{Two radial derivatives suffice.}
For general profiles keep $A_j,C_j$ unchanged in the velocity and
the mean force. Only in the right sides of \eqref{morecorr} use
profiles smoothed by convolution at radius $h$ after extension by
zero. Denote the corresponding leading amplitudes by $A_j^h,C_j^h$.
The supports remain in the interior of $\mathcal I$. For the radial
Sobolev norms, including any fixed angular derivatives and absorbing
polynomials in $\sigma$ into the exponential, we have
\[
 \begin{aligned}
 \n{A_j}_{H^2_r}+\n{C_j}_{H^2_r}
       &\lesssim\eps e^{-c\sigma^3},\\
 \n{A_j^h-A_j}_{H^1_r}+\n{C_j^h-C_j}_{H^1_r}
       &\lesssim\eps h e^{-c\sigma^3},\\
 \n{a_j}_{H^{1+d}_r}+\n{b_j}_{H^{2+d}_r}
       &\lesssim_d\eps h^{-d}e^{-c\sigma^3}\qquad(d=0,1,2).
 \end{aligned}
\]

These estimates hold also for one $\sigma$ derivative. They follow
from interval convolution, $H^1\subset L^\infty$, the product rule and
the integral formulas. In the second equation of \eqref{morecorr} the
linear term uses no radial derivative. At $\sigma=0$ the bound on $b_j$
has $\eps^2$ in place of $\eps$.
In particular
\[
 \n{P(0)-\eps h^2 P^0[F]}_{H^2}\lesssim\eps^2 h^3,\qquad
 \cE(P)\lesssim\eps h^2 .
\]
The first estimate allows a third derivative of $b_j$ in $h^4\partial_r b_j$.
For the second, one and two radial derivatives cost at most $h^{-1}$
and $h^{-2}$ on the velocity in radial $L^2$ and each time integral in
$L^2_{2b}$ costs $O(h^{-1/2})$.
The uncanceled $h^4$ coefficients from smoothing are $O(\eps h^5 e^{-c\sigma^3})$
in $\cY$ by the $H^1$ difference. The unmollified amplitudes cost only two
derivatives in their $h^5$ diffusion terms. In $h^3 a_j$ the largest cost is
$h^6\n{a_j}_{H^2_r}\lesssim\eps h^5 e^{-c\sigma^3}$. The same check on
$h^4\partial_r b_j$ uses $h^7\n{b_j}_{H^3_r}\lesssim\eps h^6 e^{-c\sigma^3}$.
Terms with one amplitude derivative and one phase derivative have the same or a
better bound by the displayed norms. This proves \eqref{packres} with the new
polarizations. The radial defect has \eqref{typetwo} with $D_g\lesssim\eps^2 h^3$.
Pointwise the packet and its radial derivative cost at most
$C\eps h^2 e^{-c\sigma^3}$ and $C\eps h e^{-c\sigma^3}$, respectively.
After extracting the leading radial phase derivative
$h\sum_j i k_j\sigma E_j(A_j e_\theta,C_j)$ the remaining first
derivative costs $C\eps h^2 e^{-c\sigma^3}$. Indeed
$h\n{a_j'}_\infty+h\n{b_j''}_\infty\lesssim\eps e^{-c\sigma^3}$.
All these pointwise statements allow fixed tangential derivatives.

\subsection{Mean sources and their norms}\label{meanwave}
Write $Z=V-P$, $R=\ZZ(Z)$. In the next sections $D$ acting on
a disk field means a Cartesian disk derivative. For convenience use
\[
 A_w(f)=|f|_w,\quad B_w(f)=\sum_{j=0}^2 |D^j f|_w,\quad
 I_w(f)=\n f_{L^2(D)}+\n{r^{-1/2}\Om Df}_{L^2(D)} .
\]

These norms agree with $|\cdot|_w,B_d,I$ of Section~\ref{coords}
up to constants. Set
\[
 \begin{gathered}
 U_v=\sup_\tau I_w(v)+\sqrt\nu\n{B_w(v)}_{L^2_\tau},\\
 U_H=\sup_\tau\n{D H}_{L^2(D)}
              +\sqrt\nu\n{D^2H}_{L^2_\tau L^2(D)}.\end{gathered}
\]

Thus $U_v$ omits the time derivative and the pressure of $E_v$.
For the scalar we use the unweighted disk energy here.

Denote the leading real amplitudes by $\mathfrak a=\sum E_j A_j$ and $\mathfrak
c=\sum E_j C_j$. In flat coordinates let
\begin{equation}\label{leadforces}
 (F_v^0,F_H^0)=-h^4 P_0\left[\left(\frac{\mathfrak a}r\partial_\theta+\mathfrak c\partial_z\right)
                    (\mathfrak a e_\theta,\mathfrak c)\right] .
\end{equation}
In the horizontal expression the angular derivative acts on the frame too. Both
outputs depend on time only through $\sigma$, with profiles bounded in radial
$H^2$ with all fixed angular derivatives by $C\eps^2 h^4 e^{-c\sigma^3}$. Since
$r^{-1}\partial_\theta\mathfrak a+\partial_z\mathfrak c=0$,
\[
 F_v^0=-h^4\dv\big[(P_0\mathfrak a^2)e_\theta\otimes e_\theta\big].
\]

The intensity is $P_0\mathfrak a^2=\eps^2 I_\sigma$. To see why the
wall matters, take $G=-\dv(J_0e_\theta\otimes e_\theta)$ for an
annular intensity $J_0$ and $H_n=r^ne^{-in\theta}$ for $n\ge1$. Then
\[
 \int_D G\cdot D H_n
 =\int_D J_0 e_\theta^T D^2H_n e_\theta
 =-2\pi n(n-1)\int_0^1 r^{n-1}(J_0)_n(r)\dd r .
\]

Here $G=\pr G+D\pi$, so the left side equals
$\int_{\partial D}\pi\,\partial_{\bf n} H_n$.
On the wall collar $\pi$ is harmonic with zero normal derivative.
Consequently $\pr G$ vanishes there exactly when all the displayed
moments vanish for $n\ge2$, by the harmonic radial equation and
the absence of an order-zero swirl. This is automatic when each
positive axial frequency carries at most two adjacent angular orders.
For general finite sets we will have to allow a tangential trace.

There is a second, time-oscillatory source with one factor from the remainder,
\begin{equation}\label{crossmean}
 (F_v^1,F_H^1)=-P_0\left[ Z_r\,
     h\sum_j i k_j \sigma E_j(A_j^h e_\theta,C_j^h)\right].
\end{equation}
It is a fixed finite sum as regards the input axial frequencies, with arbitrary
input angular orders. Its structure agrees with \eqref{typeone} except that the
axial
output is zero, so it needs a separate estimate. Write
\[
 D_0=\eps^2 h^3,\qquad D_1=\eps R .
\]

The use of smoothed amplitudes in \eqref{crossmean} and in
\eqref{typeone} costs at most $C\eps R$ in the ordinary estimate.
In fact their differences from the original amplitudes cost
$C\eps h e^{-c\sigma^3}$ in supremum by the $H^1$ estimate.
Multiplying by $h$ and using $\HH(Z)$ gives the result even after
multiplication by $\nu^{-1/2}$. In the smoothed profiles the scaled
derivatives $h^d\partial_r^d$, $0\le d\le4$, are bounded with one
further derivative by $C_d\eps e^{-c\sigma^3}$, since the initial
first derivatives are uniformly bounded. This justifies the hypothesis
on $\beta$ in \eqref{typeone} and the use of \eqref{molltrace} below.
Put $\omega(\tau)=\min(1,(\nu\tau)^{3/4})$.

\subsection{Removing the oscillatory mean source}
The source \eqref{crossmean} involves the unknown error. We use its time
oscillation to estimate
a primitive with one full factor of $h$.
\begin{lemma}\label{meanlift}
There are no-slip fields $v^1,H^1$ and a pressure $\pi^1$, with zero
initial velocities and $\dv v^1=0$, such that
\begin{align}
 U_v(v^1)+U_H(H^1)&\lesssim D_1,\label{costmean}\\
 \n{A_w((\partial_\tau-\nu\Delta)(v^1,H^1)+(D\pi^1,0)-(F_v^1,F_H^1))}
     _{L^2_\tau}&\lesssim \sqrt\nu D_1,\label{defmean}\\
 \n{\omega A_w(\partial_\tau v^1,D\pi^1)}_{L^2_\tau}
 &\lesssim\sqrt\nu D_1 .\label{timecost}
\end{align}
There is also a solenoidal no-slip displacement $\eta^1$, with
zero initial value and time derivative, satisfying
\begin{equation}\label{etaest}
 E_X(\eta^1,0)+\cV((\partial_\tau-\nu\Delta)\eta^1+v^1)
 \lesssim D_1/\nu ,
\end{equation}
where $\cV$ is defined in \eqref{invcost}.
\end{lemma}
\begin{proof}
For a time-dependent field use $J_\lambda b(\tau)=\int_0^\tau
e^{-\lambda(\tau-v)}b(v)\dd v$.
We give details of the construction for \eqref{crossmean}. Keep input orders
$p'\le h^{-1}$ and smooth $Z_r$ on the annulus to $z^h$ as in \eqref{moll}. Write
the modified source as $(B_v,B_H)$. The discarded force in $L^2_\tau A_w$ is
$O(h^{3/2}D_1)$. Indeed the angular factor costs $C p'$ and $L'$ is fixed. The
tail uses $h/\sqrt{p'}\le h^{3/2}$, and for the smoothing error $h^2\sqrt{p'}\le
h^{3/2}$. The finite shifts are harmless. In addition
\begin{equation}\label{binst}
 \left\|e^{h\tau} A_w(B_v,B_H)\right\|_{L^2_\tau}\lesssim h D_1 .
\end{equation}
Put $Y=J_h(B_v,B_H)$. We claim
\begin{equation}\label{prim}
 |D^j Y(\tau)|_w\lesssim_j h^{1-j}D_1 e^{-h\tau},\qquad 0\le j\le4 .
\end{equation}
For each fixed $\tau$, multiply by $e^{h\tau}$ and integrate to that time. The
radial derivatives either cost $h^{-1}$ by \eqref{molltrace} or introduce factors
of $v=h^{-1}(hv)$ from the phase, absorbed by the profile. For a term before
spatial differentiation, the integral is $h$ times the time Fourier transform of
the truncated, unmodulated product evaluated at $mW(r)$ with $m$ one of the fixed
nonzero frequencies. The change of variables has derivative bounded below on the
annulus. Thus \eqref{molltrace} gives $C h^{1-j}D_z/p'$ for $j$ radial
derivatives, times $\eps$. A further angular derivative in $A_w$ costs $C p'$, and
any angular derivatives in $D^j$ cost $C h^{-1}$ apiece. Sum the squares to get
\eqref{prim}. This gain uses the spatial derivative of the radial component in
\eqref{radnorm}.

We must make $Y_v$ solenoidal without creating a large boundary error. For an
annular field $B$ write $\pr B=\nabla^\perp\psi_B$ with $\psi_B=0$ on the wall.
Define
\[
 \mathcal C_h B=\nabla^\perp\big[\vartheta((1-r)/h)\psi_B\big]
\]
where $\vartheta$ is zero near zero and one on $[2,\infty)$. For $0\le j\le4$ we have
\begin{align}
 |D^j\pr B|_w+|D^j(1-\pr)B|_w &\lesssim_j \sum_{i\le j}|D^i B|_w,\label{projb}\\
 |D^j(\mathcal C_h-\pr)B|_w &\lesssim_j h^{1/2-j}|B|_w .\label{cutb}
\end{align}
Indeed the Neumann projection is bounded on ordinary $H^j$ by disk elliptic
regularity and commutes with simultaneous rotations of field and argument. Apply
this also to its rotation derivative, which differs from $\Om$ by a constant
matrix, commuting ordinary derivatives as needed. Near the axis and wall the
projected field is harmonic, with derivatives on smaller collars bounded in
supremum by $C_j\n B_2$ by interior and homogeneous Neumann estimates. This
handles the singular weight at zero. On the wall strip $|\psi_B|\lesssim h\n B_2$
and the same bound holds for its angular derivatives by the zero boundary value.
The product rule and the square root of the strip width give \eqref{cutb}.

Choose
\[
 v^1=\mathcal C_h Y_v,\qquad H^1=Y_H,\qquad
 D\pi^1=(1-\pr)B_v,\qquad \eta^1=-J_h v^1 .
\]
Then for $0\le j\le4$,
\[
 |D^j(v^1,H^1)|_w+|D^j\eta_\tau^1|_w+h|D^j\eta^1|_w
 \lesssim h^{1-j}D_1 e^{-h\tau/2}.
\]
These estimates give \eqref{costmean}. In \eqref{defmean} the extra terms are the
discarded source, $(\mathcal C_h-\pr)B_v$, and $-(h+\nu\Delta)(v^1,H^1)$. The
first has already been estimated, the second uses \eqref{binst} and \eqref{cutb},
and the last costs $O(h^{3/2}D_1)$ as well. Equation \eqref{timecost} follows from
\eqref{binst} and the identity $v_\tau^1=\mathcal C_h B_v-hv^1$. Finally
$\eta_\tau^1+v^1=-h\eta^1$. The source $-(h+\nu\Delta)\eta^1$ has $j$-derivative
bounds $C h^{1-j} D_1e^{-h\tau/2}$ through order two, and its time derivative
costs $C h^2 D_1 e^{-h\tau/2}$ in $A_w$. Substitution into \eqref{etaest} proves
that estimate.
\end{proof}

\section{A disk impulse with a tangential trace}\label{lift}
It remains to treat the leading source \eqref{leadforces}. Its
solenoidal projection can have a tangential trace. Transporting
the entire resulting layer in the displacement equation would
require a uniform bound on its radial derivative. Instead we will
remove a tangential part from the transport. The removed field
annihilates the radial profile $W$.

Write $|b|_j=\sum_{k\le j}A_w(D^k b)$ for $0\le j\le2$, so $|b|_2=B_w(b)$ and
$I_w(b)\lesssim |b|_1$. In the present section we work in slow coordinate time,
with $d\ge0$ denoting a time delay. Take $f_0$ a solenoidal disk field with zero
normal trace, finite prescribed angular orders, $|f_0|_2\le1$, harmonic and
uniformly smooth in collars of the axis and wall. Assume the tangential boundary
trace has no angular order zero, as holds for the projected forces below.
Constants may use the collar bounds. Write $c_n$ for its tangential coefficients
at the wall. Choose a smooth radial cutoff $\chi$ equal to one near the wall,
supported strictly outside a slightly enlarged annulus of the packets. Write
$x=1-r$, $\delta=(d+h^4)^{1/2}$, and
\[
 Q(x,d)=\operatorname{erfc}(x/(2\delta)),\qquad
 P(x,d)=\int_x^\infty Q(v,d)\dd v,\qquad p_0(d)=P(0,d)=2\delta/\sqrt\pi .
\]
Then $P_d=P_{xx}$, $\partial_r P=Q$. Let $\beta(d)$ be a smooth cutoff equal to
one near zero and supported in $0\le d\le d_0$. Take $d_0$ and then $h$ small
enough that $|n|p_0\le1/2$ on this support. For $N=|n|\ge1$ set
\[
 H_n=r^Ne^{in\theta},\qquad
 a_n=(1-Np_0)^{-1},\qquad
 L_n=a_n[\chi P e^{in\theta}-p_0 H_n].
\]
Use $\nabla^\perp=(-\partial_2,\partial_1)$, with radial and tangential components
$(-r^{-1}\partial_\theta,\partial_r)$. Then $L_n(1)=0$ and $\partial_r
L_n(1)=e^{in\theta}$. Define
\begin{align}
 W_d f_0&=\beta(d)\left[f_0-\sum_n c_n\nabla^\perp L_n\right],\label{Wd}\\
 b_d f_0&=\beta(d)\sum_n c_n \chi(1-Q)e^{in\theta}e_\theta,\qquad
 U_d=W_d-b_d,\label{bd}\\
 D\pi_d[f_0]&=-\sum_n c_n\partial_d(\beta a_n p_0)\nabla^\perp H_n .\label{pressure}
\end{align}
All fields are set to zero past the cutoff. The last expression is a gradient by
harmonicity and simple connectivity. The field $W_d f_0$ is solenoidal and
no-slip, $b_d f_0$ is tangential and no-slip. The regular part $U_d f_0$ need not
be solenoidal.

\begin{lemma}\label{kern}
On the support of the cutoff the following estimates hold. In the formulas
involving operators the input is $f_0$ and may be suppressed.
\begin{align}
 |W_0 f_0-f_0|_0&\lesssim h,\qquad
 |(\partial_d-\Delta)W_d f_0+D\pi_d[f_0]|_0\lesssim 1+\delta^{-1/2},\label{res}\\
 |D\pi_d|_0&\lesssim 1+\delta^{-1},\quad
 |W_d|_2\lesssim 1+\delta^{-3/2},\quad |W_d|_1+|b_d|_1\lesssim1+\delta^{-1/2},\label{der}\\
 |U_d|_1&\lesssim1,\quad |U_d|_2\lesssim 1+\delta^{-1/2},\quad
 |\partial_d U_d|_1\lesssim1+\delta^{-3/2}.\label{ureg}
\end{align}
Moreover $W_d,b_d$ in $L^\infty_r H^j_\theta$ and $(1-r)\partial_r b_d$ in the
same norm are uniformly bounded for any fixed $j$.
\end{lemma}
\begin{proof}
For fixed $j,k$ the derivatives $\partial_r^j\partial_d^k Q$ cost
$C\delta^{-j-2k}e^{-c x^2/\delta^2}$, and those of $P$ have one extra factor
$\delta$. The flat radial $L^2$ cost of a Gaussian contributes $\delta^{1/2}$.
Since $\delta(0)=h^2$, the leading initial mismatch has norm $O(h)$, and the
harmonic correction is $O(h^2)$. The harmonic velocity in $W_d$ has time
derivative canceled by \eqref{pressure}. For the other stream term commute
$\nabla^\perp$ with the Cartesian Laplacian and use $P_d=P_{xx}$. The largest
remaining terms are a differentiated coefficient $a_n'=O(\delta^{-1})$ times $Q$,
and the radial derivative of $r^{-1}\partial_r P$ on the collar. Each costs
$C\delta^{-1/2}$ in $A_w$. The cutoff derivatives in $r$ act away from the
boundary. This proves \eqref{res}, and direct differentiation gives \eqref{der}.

For \eqref{ureg} the order-one tangential layer with factor $Q$ cancels, leaving
$(1-a_n)\chi Q$ with $1-a_n=O(\delta)$, terms with $P$, and the harmonic part with
coefficient $O(\delta)$. Thus the localized terms of $U_d$ have the derivative
bounds just stated for $P$, together with bounded smooth terms independent of
$\delta$. The harmonic time derivative costs $O(\delta^{-1})$. This proves
\eqref{ureg}. The stated supremum bounds follow from $x\delta^{-1}e^{-c
x^2/\delta^2}\lesssim1$.
\end{proof}

\subsection{Time convolution}\label{time}
Set $a_0(v)=\pr F_v^0(v)$ in coordinate time.
By \eqref{leadforces}, \eqref{projb} and the harmonic collar bounds,
$a_0(v)$ satisfies the hypotheses of Lemma~\ref{kern} with right
sides multiplied by
\[
 M_0(v)=C\eps^2 h^4 e^{-c(hv)^3}.
\]
In particular the trace has no order zero, since the axisymmetric part of the
force is radial. The finite angular projection cannot create a swirl from it. We
have $\n{M_0}_1\lesssim D_0$, $\n{M_0}_2\lesssim h^{1/2}D_0$ in $\dd v$. Define
\begin{align}
 (v^0,\Vb)(\tau)&=\int_0^\tau (W_{\nu(\tau-v)},b_{\nu(\tau-v)}) a_0(v)\dd v,\quad u^0=v^0-\Vb,\label{conv}\\
 D\pi^0(\tau)&=(1-\pr)F_v^0(\tau)
        +\nu\int_0^\tau D\pi_{\nu(\tau-v)}[a_0(v)]\dd v .
\end{align}

The scalar part is $H^0=J_\nu F_H^0$, using the time convolution
in the proof of Lemma~\ref{meanlift}. Its spatial norms $|H^0|_2$ are bounded by
$C D_0 e^{-c\nu\tau}$ since $\int M_0\lesssim D_0$ with the same
bound after multiplication by $e^{c\nu\tau}$. Thus $U_H(H^0)\lesssim D_0$
and the defect $-\nu(1+\Delta)H^0$ costs at most $C\sqrt\nu D_0$
in $L^2_\tau L^2(D)$. For the horizontal field we have
\begin{align}
 \n{A_w((\partial_\tau-\nu\Delta)v^0+D\pi^0-F_v^0)}_{L^2_\tau}
     &\lesssim\sqrt\nu D_0,\label{rconv}\\
 \sup_\tau |u^0|_1+\sqrt\nu\n{B_w(u^0)}_{L^2_\tau}
     +\int_0^\infty|\partial_\tau u^0|_1\dd\tau
     &\lesssim D_0,\label{rreg}\\
 \sqrt\nu\n{|v^0|_1+|\Vb|_1+\omega B_w(v^0)}_{L^2_\tau}
    +\nu^{-1/2}\n{\omega A_w(D\pi^0)}_{L^2_\tau}&\lesssim D_0,\label{rweight}\\
 \sup_{\tau,r}\n{(v^0,\Vb,(1-r)\partial_r\Vb)}_{H^j_\theta}
     &\lesssim_j D_0 .\label{rsup}
\end{align}
Indeed \eqref{rconv} uses $h\n{M_0}_2\lesssim\sqrt\nu D_0$ for the initial
mismatch from $W_0$, and Young's inequality with $\nu(1+\delta^{-1/2})$ on the
finite support in delay, of $L^2_\tau$ norm $O(\sqrt\nu)$. In \eqref{rreg} the
derivative uses the upper endpoint and the integrability in $d$ of
$1+\delta^{-3/2}$. For \eqref{rweight} split $\omega(\tau)\lesssim(\nu
v)^{3/4}+d^{3/4}$ with $d=\nu(\tau-v)$. The second term leaves all kernels
uniformly in $L^2(\dd d)$ by \eqref{der}. For the first use
\[
 \int_0^\infty(\nu v)^{3/4}M_0(v)\dd v\lesssim h^{3/2}D_0,\qquad
 \n{\delta^{-1}+\delta^{-3/2}}_{L^2(0,d_0)}\lesssim h^{-1}.
\]
The instantaneous pressure part uses $\n{\omega M_0}_2\lesssim h^2 D_0$. Finally
\eqref{rsup} follows from the supremum bounds in Lemma~\ref{kern}.

\paragraph{A variant of the linear coordinate estimate.}
For a vector source $g$ in slow coordinate time $s=\nu\tau$ consider (C.1) of
\CM{} with viscosity one and scalar source zero. Write $\mathcal E_c$ for its
displacement and amplitude energy, equal under rescaling to $E_X$ in coordinate
time. With $g(0)=0$ and $g|_{\partial D}=0$ we claim
\begin{equation}\label{wallcoord}
 \mathcal E_c\lesssim \n{B_w(g)}_{L^2_s}+\int_0^\infty |\partial_s g(s)|_1\dd s .
\end{equation}
We need this inequality only for sources smooth in time at fixed parameters and of
finite ordinary source norm in (C.2).

To prove it let $S_s=e^{-s\Ht}$ act on each Cartesian component. We first record
\begin{equation}\label{wallheat}
 \sup_s I_w(S_s b)+
 \n{B_w(S_s b)+A_w(\partial_s S_s b)}_{L^2_s}
 \lesssim |b|_1 ,\qquad b|_{\partial D}=0 .
\end{equation}

For the gradient and Hessian bounds one can use Lemma~C.2 of
\CM{} and (23.6) there. In fact $I_w(b)\lesssim|b|_1$, the
higher weighted derivatives are exactly those in that lemma,
and the lower ones follow by the disk estimate of Section~\ref{coords}
and the ordinary spectral gap. The equation controls
$A_w(\partial_s S_s b)$.
Let $Z_b=(\eta_b,\alpha_b)$ be the zero-data linear coordinate response
to $(S_s b,0)$. For smooth compactly supported $b$ subtract the reference
pair $(s e^{-s}b,0)$. Its derivative at zero is $(b,0)$, so the remaining
source vanishes at zero and Proposition~C.1 applies. On the original
pair, (C.2), the scalar equation and \eqref{wallheat} give
$\mathcal E_c(Z_b)\lesssim |b|_1$. Also
\[
 \|A_w(\partial_s^2\eta_b)\|_{L^2_s}
 \lesssim \|A_w(\partial_s S_s b)\|_{L^2_s}+\mathcal E_c(Z_b)
 \lesssim |b|_1 .
\]
Differentiate the displacement equation and use the center estimate of
\eqref{tame2} on $\partial_s D\eta_b$ and the dilation bound on
$\cT\dv\partial_s\eta_b$. These estimates extend by approximation to
the $b=g'(v)$ used here. Indeed the fields have zero wall values,
including their rotations, and are smooth near the center with finite
angular support. Cut off in a wall collar using Hardy's inequality,
then smooth by a rotation-invariant mollifier. The traces converge by
the estimates just proved and the time trace embedding of
Section~\ref{continue}.

Now split
\[
 g_1(s)=\int_0^s S_{s-v}g'(v)\dd v,\qquad g_2=g-g_1 .
\]
The pair $Z_1(s)=\int_0^s Z_{g'(v)}(s-v)\dd v$ solves the linear system
for $(g_1,0)$, with $\mathcal E_c(Z_1)\lesssim\int |g'|_1$ by Minkowski.
Indeed the translated pairs have zero initial values, so their first
distributional derivatives have no point mass. To check the solution
class in Proposition~C.1, note that $\partial_s\eta_b(0)=b$.
Consequently the displacement component of $Z_1$ satisfies
\[
 \partial_s^2\eta_1(s)=g'(s)+
 \int_0^s (\partial_s^2\eta_{g'(v)})(s-v)\dd v .
\]
The integral has $L^2_s A_w$ norm bounded by $C\int|g'|_1$.
The first term belongs to $L^2_s A_w$ at fixed parameters by hypothesis.
This last membership is needed only for identification by uniqueness.
The traces of $Z_1$ and its first derivative are continuous by dominated
convergence, since for a fixed observation time the possible jump occurs
only at one integration point.

Finally $\partial_s g_2=-\Delta g_1$, so its $L^2_s A_w$ norm is bounded
by \eqref{wallheat} and $\int|g'|_1$. The $B_w$ and $I_w$ bounds of $g_2$
follow from the corresponding bounds for $g$, using $g(0)=0$, and
\eqref{wallheat}. Apply Proposition~C.1 to $(g_2,0)$ and add $Z_1$.
This proves \eqref{wallcoord}.

By \eqref{rreg}, the choice $g(s)=-u^0(s/\nu)/\nu$ gives a linear
coordinate pair $(\eta^0,\alpha^0)$ with $E_X$ cost $C D_0/\nu$.
In applying this argument at fixed viscosity, the source has the
ordinary finite norm of \eqref{inv}, and the split gives the same
solution by uniqueness. No compatibility of the projected impulse
itself with a zero tangential trace was used.

\section{Freedom in the choice of the transport map}\label{tangent}
With $g_X=\operatorname{tr}G_X$ the coordinate equations of \CM{}, (23.1), give
\[
 a_\tau=4\nu/a-2\nu g_X(0),\qquad
 \gamma=(\nu/a)\left[\int_0^1 D g_X(qy)\dd q+
                      (g_X(0)-2/a)y\right].
\]
The equation that removes the residual of $aW$ specifies only $y\cdot\gamma$, as
seen on p.~325 there. Use instead
\begin{equation}\label{new}
 \widehat\gamma=\gamma+B,\qquad B=J\Vb/a,\qquad
 \eta_\tau-(\nu/a)G_X:D^2\eta
       =(DX)\gamma-C_X(v-\Vb)/a .
\end{equation}
Indeed $(DX)B=C_X\Vb/a$ and $y\cdot B=0$. Here $\Vb$ is the prescribed function of
$\tau,y$ in \eqref{conv}. The map is still the identity on the wall. This is the
only change to the coordinate choice. Throughout, $v$ is the full solenoidal mean
in coordinate components and the actual change of variables is exactly as in
Section~\ref{coords}.

For clarity, in the algebra on pp.~330--332 and 338--339 of \CM{} use
$\widehat\gamma$ wherever $\gamma$ occurs. The identity for the drift of $X$ is
still
$(\partial_\tau+\widehat\gamma\cdot D-(\nu/a)G_X:D^2)X=C_Xv/a$.
Thus the terms added to the horizontal equations, for $Y=V_h$ or $v$, the axial
fluctuation equation, and the scalar equation for $H$ are respectively
\begin{equation}\label{driftterms}
 \mathcal B_h(Y)=-B\cdot DY+[DB-(\dv B)I]Y,\quad
 \mathcal B_3(V_3)=-\dv(B V_3),\quad
 \mathcal B_H(H)=-B\cdot D H.
\end{equation}
All divergences in \eqref{driftterms} are horizontal. In particular no term
differentiates $\Vb$ in time. The principal operator for the nonzero modes is
unchanged.

\subsection{Construction and restart with the new drift}
We detail why the coordinate existence argument survives \eqref{new}. At fixed
viscosity the function $\Vb$ is spatially smooth, zero on the wall, and smooth in
time up to the initial time at which it vanishes. This follows from the positive
regularization $h^4$ in $\delta^2$ and the finite angular traces of $a_0$, smooth
in time by their annular moment formulas. Uniform bounds on high derivatives of
$\Vb$ are unnecessary for local existence. In physical time the additional vector
source in (C.12) of \CM{} is
\[
 M_b(Z)(t,y)=C_X(t,y)\Vb\left(\tau_0+\int_{t_0}^t a(v)\dd v,y\right)
\]
on each short interval starting at $t_0$. Here $Z=(\eta,a-1)$ and $\tau_0$ is the
elapsed coordinate time from the preceding interval.

For the contraction of Proposition~C.10 of \CM{}, with the same solution and force
norms $\mathcal E,\mathcal F$ as in Appendix C, on intervals of length $d\le1$ the
additional source has, on pairs with equal initial traces and derivatives,
\begin{equation}\label{local}
 \n{M_b(Z_1)-M_b(Z_2)}_{\mathcal F}\le C_{\nu,\Vb}\sqrt d\,\n{Z_1-Z_2}_{\mathcal E}.
\end{equation}
In fact put $K=D\eta$ and use $\Delta$ for a difference in this paragraph only.
The supremum of $|\Delta K|_0+|D\Delta K|_0$ is at most $C_\nu\sqrt d\n{\Delta
Z}_{\mathcal E}$ by integration of the first time derivative, using Lemma~20.1 for
gradients. The same gain holds for $\Delta K$ in $L^\infty_r H^1_\theta$ by the
interval inequality. Also $\sup|\Delta\tau|\le C d\n{\Delta Z}_{\mathcal E}$. Thus
the $I_w$ supremum in the source norm has the gain by the product rule. The $B_w$
time norm needs at most $D^2 K$ in $A_w$ and $D K$ in $L^\infty_r H^1_\theta$,
available in supremum by (23.6). The time derivative in $A_w$ needs $K_t$ in $A_w$
and $a$ in supremum. Their differences are controlled in the same norms by
$\n{\Delta Z}_{\mathcal E}$ using Lemma~20.1 again. Both integral terms therefore
have the $\sqrt d$ gain. This proves \eqref{local} with unchanged scalar source.

The estimate for the differentiated source used in Lemma~C.8 is also finite by the
same product rule, so the continuous traces at a finite endpoint and the
construction of a reference pair are unchanged. The new term vanishes on the wall,
and at the original initial time it vanishes identically. The contraction and
continuation of Proposition~C.10 now follow with a possibly shorter local
interval. They still require only the same fixed smallness of the coordinate norm
at restart. The proof of Lemma~C.11, Step~3, uses the full left side of (23.7) on
approximating maps and imposes no map equation on them. Its limit therefore
supplies the original sources plus \eqref{driftterms} at fixed $\nu$. This also
justifies the use of \eqref{alllin} on energy coordinates. Those estimates use
only the map bounds.

\section{Nonlinear estimates for the finite spectra}\label{boot}
Use the coordinate equation \eqref{new} and set
$v^a=v^0+v^1$ with the same convention for $H^a$ and $\pi^a$.
Define
\[
 B_* = U_H(H-H^a)+E_v(v-v^a,\pi-\pi^a),\qquad
 B_\Sigma=B_*+D_0+D_1=B_*+\eps^2\nu+\eps R .
\]
The estimates of Lemma~\ref{meanlift} and \eqref{rreg}--\eqref{rsup}
give
\begin{equation}\label{sum}
 \begin{split}
 &\sup_\tau\big[I_w(v-\Vb)+\n v_{L^\infty_r H^1_\theta}\big]
       +\sqrt\nu\n{ |v|_1+B_w(v-\Vb)+\omega B_w(v)}_{L^2_\tau}
       +U_H(H)\lesssim B_\Sigma,\\
 &\sqrt\nu\n{|\Vb|_1}_{L^2_\tau}
 +\sup_{\tau,r}\n{(\Vb,(1-r)\partial_r\Vb)}_{H^2_\theta}
       \lesssim D_0 .
 \end{split}
\end{equation}

Only the regular difference in $E_v$ is charged the full time derivative.
We will prove
\begin{align}
 R&\lesssim \eps h^3(1+E_X+B_\Sigma/\nu)
       +(\eps+E_X+B_\Sigma/\nu)R+\nu^{-1}R^2,\label{bootz}\\
 B_*&\lesssim \eps^2 h^3+\eps R+\nu^{-1}R^2+
       E_X B_\Sigma+B_\Sigma^2/\nu,\label{bootm}\\
 E_X&\lesssim B_\Sigma/\nu+(B_\Sigma/\nu+E_X)E_X .\label{boote}
\end{align}
We allow an additive $C\delta_a$ in \eqref{bootm} for an initial mean perturbation
of $H^2$ norm $\delta_a$, and use $\n{Z(0)}_{H^2}\le 3\eps h^3$ in \eqref{bootz}.

\subsection{Fluctuation error}
Apply \eqref{alllin} to \eqref{veq} with \eqref{driftterms},
subtracting $P$ with zero pressure. The defect in \eqref{packres} costs
$C\eps h^3$ by Lemma~\ref{speciallem} for the radial force, and
by the following inequality for all other components,
\begin{equation}\label{normscale}
 \nu^{-1/2}\n{e^{2b\tau} h^j(1+\sigma)^N e^{-c\sigma^3}}_{L^2_\tau}
       \lesssim_{N,c}h^{j-2}.
\end{equation}

On the packet, the difference of the principal diffusion from
the flat one costs $C\eps E_X h^3(\nu\tau)e^{-c\sigma^3}$ in
$\cY$ for the terms with two radial phase derivatives or one such
derivative. Use \eqref{smallm} in flat $L^2_r H^1_\theta$ and
the pointwise bounds in Section~\ref{wavefinite}. With both
derivatives on the amplitudes instead, use the bounded coefficient
and the radial $L^2$ estimates there, giving
$C\eps E_X h^5 e^{-c\sigma^3}$.
In $S_c(P)$ the first derivatives cost $C\eps h e^{-c\sigma^3}$ and their
coefficients cost $C\nu E_X(\nu\tau)^{1/2}$ by \eqref{smalldm}. The zeroth-order
products cost $C\eps h^2\nu E_X e^{-c\sigma^3}$. As $\nu\tau=h^2\sigma$, all three
contributions cost $C\eps h^3 E_X$ after \eqref{normscale}. For $S_m(P)$ formula
(23.8) gives the spatial cost $C\eps h^2 e^{-c\sigma^3} B_\Sigma$ since the only
derivatives on $P$ are axial and $P$ stays in the annulus. The horizontal mean
factors use $I_w(v-\Vb)$ and (23.6), and the scalar factors use $U_H$ and
Poincar\'e on the disk. The corresponding sources on $Z$ cost
$C(E_X+B_\Sigma/\nu)R$ by \CM{}, Lemma~23.4, since $\zeta=H/J$ and $J^{-1}$ has
bounded first derivatives. Neither estimate uses the full time derivative of $v$.

Here $S_m$ was first estimated with $v-\Vb$ in place of $v$,
and $S_c$ with the original $\gamma$. The multiplier estimates
of Lemma~23.4 do not require $v-\Vb$ to be solenoidal.
To estimate the remaining part $(Z_h\cdot D)(C_X\Vb)$ and
\eqref{driftterms} on $Z$, use the collar inequality
\begin{equation}\label{hardy}
 \n{(1,\Om,\partial_z)(Z_r/(1-r))}_{L^2(\text{collar}\times\T_{L_z})}\lesssim\n Z_{\cX}.
\end{equation}
Indeed apply the one-dimensional Hardy inequality from the wall and use
$\partial_r Z_r=-r^{-1}e_\theta\cdot\Om Z_h-\partial_z Z_3$.
The tangential derivatives of the right side are controlled by $\cX$ there,
including $\Om\partial_z Z_h$ by interpolation on the tangential torus.
More explicitly, for $b_\theta=e_\theta\cdot B$,
\[
 (DB)Z_h=Z_r\partial_r B+r^{-1}Z_\theta\Om B,\qquad
 \dv B=r^{-1}\partial_\theta b_\theta,\qquad
 B\cdot D=r^{-1} b_\theta\Om .
\]
The identical decomposition of the directional derivative applies to
$D(C_X\Vb)Z_h$. Whenever $\partial_r\Vb$ occurs, put $1-r$ on this
coefficient in \eqref{sum} and $(1-r)^{-1}$ on $Z_r$ in \eqref{hardy}.
The remaining factors $D J,D C_X$ are bounded in $\co\cdot$ by
Lemma~23.3. The angular products use $\Om^2 Z_h$ horizontally and
$\Om\partial_z Z$ in the differentiated term. Thus the $\cY$ cost
of all additional terms is at most $C D_0\n Z_{\cX}$. Their ordinary linear cost is at
most $C(D_0/\nu)R$ by axial Poincar\'e and the weighted gradient term of $\cE$. On
$P$ the additional coefficients vanish by separation of supports. The estimates
for the wave with $v-\Vb$ instead of $v$ therefore suffice.

For the quadratic source (23.9) the part containing two errors costs
$C\nu^{-1}R^2$ by \CM{}, Lemmas~23.5--23.6. For the part containing two waves
subtract the flat convection already in \eqref{packres}. The products without a
derivative on the wave carry a factor $D^2\eta$ or $D J$, hence cost $C\eps^2 E_X
h^4(\nu\tau)^{1/2}e^{-c\sigma^3}$ in $\cY$. The difference in front of convection
itself costs $C\eps^2 E_X h^4(\nu\tau)e^{-c\sigma^3}$ since $P_r=O(\eps h^4
e^{-c\sigma^3})$. These contribute at most $C\eps^2 E_X h^3$.

The leading cross force
\[
 -\nn\left[Z_r\,h\sum_j i k_j\sigma E_j(A_j^h e_\theta,C_j^h)\right]
\]
has cost $C\eps\HH(Z)$ by \eqref{alllin}. To bound its coefficient error from
$J/a-1$ as an ordinary source, use $C E_X(\nu\tau)^{3/4}$ in $L^\infty_r
H^1_\theta$, $\n{pZ_r}_{L^2_{\tau,r}}$ modewise from \eqref{radnorm}, and
$h(\nu\tau)^{3/4}e^{-c\sigma^3}\lesssim h^{5/2} e^{-c'\sigma^3}$. In all other
cross products with a derivative on $P$, its cost is $C\eps h^2 e^{-c\sigma^3}$ or
smaller. For tangential derivatives on $Z$ the annular $\cX$ norm controls $\Om^2
Z_h,\Om\partial_z Z,\partial_z^2 Z$ and lower needed derivatives. The axial output
of $\cY$ requires only $\partial_z$. Hence these terms and coefficient products
use \eqref{normscale} with $j=2$ and cost $C\eps R$. Finally $P_r\partial_r Z$
costs $C\eps h^4\nu^{-1}R=C\eps hR$. This proves \eqref{bootz}.
\subsection{Mean and coordinates}
In the mean equations on pp.~338--340 of \CM{}, use $L^2_\tau A_w$ on horizontal
forces and $L^2_\tau L^2(D)$ on scalar forces. The common factor in the estimates
is $\nu^{-1/2}$ by Lemma~23.8 and the Dirichlet heat estimate obtained by testing
with $-\Delta H$. With
$\mathcal S=P_0(V_h\otimes V_h)$ and $\mathcal S_3=P_0(V_h V_3)$,
the external forces are
\[
 -a^{-1} A_X\dv(C_X\mathcal S),\qquad -(J/a)\dv(J\mathcal S_3).
\]
Their flat parts equal the averaged negative convection by solenoidality. The
two-error contribution costs $C\nu^{-1}R^2$ after the common factor by \CM{},
Lemma~23.7 and the stress terms in the proof of Lemma~23.9. The wave-wave and
cross contributions, after subtracting \eqref{leadforces} and \eqref{crossmean},
cost $C(\eps^2 h^3+\eps R)$. Indeed this is the preceding product argument with
axial averaging, the two leading terms now retained for the lifts. All terms with
$P_r$ are lower order as before. The axial mean force needs no angular derivative,
so $P_\theta\partial_\theta Z_3$ is controlled by $\cX$. The differentiated
coefficients in the divergence formulas cost $C|D^2\eta|_w$ for two smooth waves
and $C E_X$ in $L^\infty_rH^1_\theta$ for mixed products by Lemma~23.3.

Subtract the fields $v^a,H^a$ and their pressures. By
\eqref{defmean}, \eqref{rconv} and the scalar estimate in
Section~\ref{time} the remaining external cost is bounded by
$C(D_0+D_1+\nu^{-1}R^2)$.
For the pressure coefficient use
\[
 |(I-G_X/(aJ))D\pi|_w
 \lesssim E_X |D(\pi-\pi^a)|_w
     +C E_X\min(1,(\nu\tau)^{3/4}) |D\pi^a|_w .
\]

Apply \eqref{timecost} and \eqref{rweight}.
In the terms containing $D^2 v$ the coefficient is $\nu(G_X/a-I)$, bounded in
$L^\infty_r H^1_\theta$ by $C\nu E_X\omega(\tau)$ by \eqref{smallm}. Thus
\eqref{sum} gives the cost $C E_X B_\Sigma$ after multiplication by $\nu^{-1/2}$.
Terms with $D v$ use its unweighted time integral in \eqref{sum}. In terms with no
derivative on $v$ one may use $\sup_r\n v_{H^1_\theta}\lesssim |v|_1$ in the time
integral by radial embedding. In particular
\[
 |A_X[D(C_X v)]v|_w\lesssim \n v_{L^\infty_r H^1_\theta}|v|_1,\qquad
 |\mathcal B_h(v)|_w\lesssim D_0 |v|_1+
       |\Vb|_1\n v_{L^\infty_r H^1_\theta}.
\]
Hence these nonlinear terms cost at most $C B_\Sigma^2/\nu$. The extra scalar
drift has cost bounded by $C(D_0/\nu)U_H$ by Poincar\'e. This proves
\eqref{bootm}.

\paragraph{Coordinate equation.}
The velocity source in the linearized coordinate equation is now
$-(v-\Vb)-(C_X/a-I)(v-\Vb)$. Subtract the full linear pair
$(\eta^0,\alpha^0)$ constructed for $-u^0$ and the pair $(\eta^1,0)$
of Lemma~\ref{meanlift}. The remaining linear velocity source is
\[
 -(v-v^a)-[(\partial_\tau-\nu\Delta)\eta^1+v^1] .
\]
Its cost in $\cV$ is at most $C B_\Sigma/\nu$ by \eqref{etaest}.
For the pure coordinate residuals use the estimate $C E_X^2$
as in \eqref{rest} for a small full map. For the mixed product
use the spatial norms of \eqref{sum} in the argument for
\eqref{bootx}. The differentiated coefficient uses $E_X$.
When the derivative falls on the velocity use $E_v$ on the regular
difference and \eqref{timecost} on $v^1$. For $u^0$ we have
\begin{equation}\label{timeu}
 \n{\omega A_w(\partial_\tau u^0)}_{L^2_\tau}\lesssim\sqrt\nu D_0 .
\end{equation}

The upper-endpoint term in \eqref{conv} uses $\n{\omega M_0}_2$.
For the integral use \eqref{ureg} with the same splitting of the
weight as for \eqref{rweight}. In particular, writing $K_1=C_X/a-I$
and $u=v-\Vb=(v-v^a)+v^1+u^0$, the Leibniz rule gives
\begin{align*}
 \|A_w(\partial_\tau(K_1 u))\|_{L^2_\tau}
 &\lesssim \|A_w(\partial_\tau K_1)\|_{L^2_\tau}\sup_\tau\co u
    + E_X\|\omega A_w(\partial_\tau u)\|_{L^2_\tau}\\
 &\lesssim \sqrt\nu E_X B_\Sigma .
\end{align*}
Here the first factor uses $E_X$ and the wall Poincar\'e bound on
$M_\tau$. The multiplier in the second term follows from \eqref{smallm}.
After the factor $\nu^{-3/2}$ in \eqref{invcost}, the mixed product has
cost $C E_X B_\Sigma/\nu$. Both subtracted displacements
and their time derivatives vanish initially, preserving compatibility.
Apply \eqref{inv} and add back their energies. This gives \eqref{boote}.

\subsection{Continuation}
Bootstrap $E_X+B_\Sigma/\nu\le k$ and $R\le M\eps h^3$ for fixed small $k$ and
large $M$. Indeed
\[
 \nu^{-1}R\le M\eps,\qquad
 \nu^{-1}R^2/\nu\le M^2\eps^2.
\]
Choose $k$ small enough to absorb the terms linear in $R,B_\Sigma,E_X$ with
coefficient $O(k)$ in the corresponding inequalities. Choose $M$ large and then
$\eps$ small. Equation \eqref{bootz} improves the $R$ bound, \eqref{bootm} gives
$B_\Sigma/\nu\lesssim_M\eps^2+\delta_a/\nu$, and \eqref{boote} gives the same
bound on $E_X$. For $\delta_a\le \eps^2\nu$ the bootstrap improves strictly. All
quantities are continuous on smooth finite intervals. The mollifications, time
primitives and projections in the mean lifts use only the past, and the estimates
with extensions by zero use constants independent of the interval.

At each fixed viscosity the full $E_v$ of the known lifts is finite
by their formulas, including the regularization in $Q$. For the
oscillatory lift this follows from \eqref{binst} and the formula
for $v_\tau^1$. Thus the physical velocity has finite $L^2_t L^\infty$
norm up to any finite endpoint by the bounds on $\cE(P),\cE(Z)$
and $U_H$, as in Section~\ref{continue}. Use
Section~\ref{tangent} for coordinate restart. The prescribed
profiles need only two radial derivatives, since $P$ is supported on
an annulus with finite tangential modes and all terms in its equation
are in the indicated spaces. Subtraction and the linear estimates
are valid by approximation at fixed viscosity. We obtain \eqref{decay}
from $a\ge1/2$ and the bounded Jacobians. We will pass to general
initial data after the physical comparison.

\section{Limit on the viscous time scale}\label{limitdisk}
We finish the proof of Theorem~\ref{finite}. The limiting velocity
receives an initial impulse. In general its transverse part cannot satisfy
the no-slip condition at the initial instant. We first give estimates
that are uniform up to this instant.

\subsection{The small disk evolution}
We verify the disk estimates needed for the comparison because in general $f$ in
\eqref{disk} is not in the domain of $\St$. We have
\begin{equation}\label{diskbds}
 \sup_s\n{m_*}_6\lesssim\eps^2,\qquad
 \sup_s\n{q_*}_{H^{7/4}}\lesssim\eps^2 .
\end{equation}
Here and below norms of a scalar Dirichlet solution in $H^{7/4}$ can be bounded
using the domain of $\Ht^{7/8}$. For the first estimate use the explicit lift
$w(s)=W_s f$ of \eqref{Wd} with $\delta=\sqrt s$, i.e. without the $h^4$
regularization, at positive $s$. The initial $L^2$ trace is $f$ by Gaussian
localization. The field is bounded in $L^\infty_{s,y}$, its gradient is in $L^2_s
L^3$ since the layer has $L^3$ gradient cost at most $C s^{-1/3}$, and its defect
in \eqref{res} is in $L^2_s L^2$. It vanishes beyond $d_0$. These bounds are
uniform for the prescribed directions.

Write $m_*=\eps^2 w+b_*$ and solve for $b_*$ with zero initial data in $L^\infty_s
H^1_0\cap L^2_s H^2$. The Stokes estimate for forcing in $L^2_s L^2$ follows by
testing against $\St b_*$ and the elliptic estimate. The known forcing has cost
$O(\eps^2)$. The product $w\cdot D b_*$ uses the supremum on $w$, and $b_*\cdot D
w$ uses $L^\infty_s L^6$ and $L^2_s L^3$. In $b_*\cdot D b_*$ use $L^2_s L^\infty$
and $L^\infty_s L^2$. These estimates give contraction for small $\eps$ and yield
the first bound in \eqref{diskbds}, with $O(\eps^4)$ difference in $L^\infty_s
L^6$ from the linear solution $\eps^2e^{-s\St}f$. The mild equation follows by
taking the initial $L^2$ trace from positive times. For the scalar equation
$m_*\cdot D q_*$ is bounded in $L^2$ by $\n{m_*}_6\n{D q_*}_3$. Use the integrable
kernel $Cs^{-7/8}e^{-cs}$ into $D(\Ht^{7/8})$ and the embedding into $W^{1,6}$ to
get the second bound and the corresponding $O(\eps^4)$ error of linearization.

\subsection{Convergence of the mean}
Use the physical quantities of \eqref{mh}--\eqref{mq}. First suppose
the physical initial data are smooth and compatible. We allow a
small restarted mean in the estimates as in \eqref{bootm}, with
$\delta_a\le\eps^2\nu$. By \eqref{sum},
$\sup_s\n m_\infty\lesssim\eps^2$.
We claim that, uniformly over the specified directions and errors,
\begin{align}
 \n{\nu^{-2}\int_0^\infty T(s)\dd s-\eps^2 I e_\theta\otimes e_\theta}_{L^2(D)}
      &=o(\eps^2),\label{Tlim}\\
 \nu^{-2}\int_0^\infty \n{T(s)}_2\dd s&\lesssim\eps^2,\qquad
 \nu^{-2}\int_{s_0}^\infty\n{T(s)}_2\dd s=o(\eps^2)
       \quad(s_0>0),\nonumber\\
 \nu^{-1}\n{T_3}_{L^2_s L^2(D)}&=o(\eps^2).\label{T3lim}
\end{align}
In coordinate time the scale in the first line is $\nu^{-1}=h^{-3}$ with the
additional bounded factor $1/a$. The products of two errors are negligible even at
this scale. In fact by \CM{}, (23.3)--(23.4), with $A=\n Z_{\cX}$, $B=\n{\nabla
Z}_{\cX}$,
\[
 \int_0^\infty\n{P_0(Z\otimes Z)}_{L^2(D)}\dd\tau
 \lesssim\int_0^\infty A B\dd\tau
 \lesssim \nu^{-3/4}R^2=o(\eps^2 h^3)
\]
by H\"older and the exponential weight. Products with just one error cost $C\eps h
R=o(\eps^2 h^3)$ by the pointwise wave bounds. All these estimates survive the
coordinate multipliers and the change to the physical disk. For the wave square
use $\dd\tau=h^{-1}\dd\sigma$ and \eqref{pack}. Only the leading angular
amplitudes survive. Axial averaging removes the phase, giving
$\eps^2 h^4 I_\sigma e_\theta\otimes e_\theta$. For bounded $\sigma$ the maps and
coefficients
converge uniformly to identity by \eqref{smallm}, since $\nu\tau=h^2\sigma$.
After division by $\eps^2$ the amplitude products are uniformly
Lipschitz in space there, and the tails have a uniform cubic exponential
bound. This proves \eqref{Tlim} and the two mass statements. For
\eqref{T3lim} the product in $L^2_\tau L^2$ costs at most
$C\nu^{-1/2}\cE(V)^2$ by \eqref{angular} and the radial trace from
the wall. Thus the left side is $O(\nu^{-1}\eps^2 h^4)=o(\eps^2)$.

The second bound in \eqref{kernel} is integrable in operator norm
and translations are continuous in this $L^1$ norm by truncation and
differentiation away from zero. Extend the forces by zero. From
\eqref{Tlim} and the mass bounds we obtain
\[
 \n{\nu^{-2}K*T-e^{-s\St}\eps^2 f}_{L^1_sL^3}=o(\eps^2).
\]
Indeed the difference between a translate of $K$ and $K$ is uniformly
small for small shifts, and the mass of the large shifts is negligible.
Use \eqref{diskbds} and
\[
 \n{m\otimes m-m_*\otimes m_*}_2
   \le(\n m_6+\n{m_*}_6)\n{m-m_*}_3 .
\]

Subtract the mild equations for the transverse velocities and absorb
the convection difference in $L^1_sL^3$ on finite intervals with
uniform constants. The homogeneous term from a restarted mean has
cost $C\delta_a/\nu$ by Stokes smoothing and the gap. Thus
\[
 \n{m-m_*}_{L^1_sL^3}\le o(\eps^2)+C\delta_a/\nu .
\]
In the scalar difference transport by $m$ cancels in the energy.
The remaining forces are $-(m-m_*)\cdot\nabla(W+q_*)$ and
$-\nu^{-1}\dv T_3$. Use $\sup_s\n{\nabla(W+q_*)}_6\lesssim1$,
\eqref{T3lim} and the same argument as in \eqref{p}.
The bound on $\sup_s\n{q-q_*}_2$ is again $o(\eps^2)+C\delta_a/\nu$.
Also $\sup_s \nu\n m_2\lesssim\nu\eps^2$.

For general initial data start at positive times tending to zero
at fixed $\nu,\eps$ with the map reset to the identity. Keep the
reference wave fixed. Continuity in $H^2$ gives
$\delta_a\to0$ and $\n{Z(0)}_{H^2}\le 3\eps h^3$ for sufficiently
late members of the sequence, by the initial estimate for $P$.
The preceding bounds apply uniformly. Pass at each physical time
by uniqueness and continuity, using Fatou for the integral, to obtain
\eqref{decay} and \eqref{goal}. This argument makes no assertion
of compactness for a unit sphere in $H^2$.

\subsection{The exponent on the stated subspaces}
Finally choose two distinct allowed orders $n_1,n_2$ at the same $l$ and take a
nonzero smooth real annular bump times $e^{in_1\theta}+e^{in_2\theta}$. The
nonconstant harmonic of $I$ is compactly supported and nonzero, so
$-r^{-2}\partial_\theta\partial_r(rI)\ne0$. This is the curl of the force, and $f$
has no circular swirl. Consequently $y\cdot f\ne0$. The linear term
$2\eps^2\int_0^s e^{-(s-v)\Ht}(y\cdot e^{-v\St}f)\dd v$
divided by $s\eps^2$ tends to $2y\cdot f$ in $L^2$ as $s\downarrow0$. With the
error estimate in \eqref{diskbds}, there is a fixed observation time giving a
lower bound $c\eps^2$. For the upper bounds take
$\eps=d/h^2$, $g=0$ and use \eqref{goal}, \eqref{decay} and
\eqref{diskbds}. For the lower bounds use the example just given,
normalized to unit $H^2$ norm, and also evaluate at the initial time.
This gives the two comparison laws. They imply uniform convergence
for data of size $o(\nu^{2/3})$. A fixed $\eps>0$ small enough gives
failure for every smaller exponent. This proves Theorem~\ref{finite}.

In particular, take the two orders $0,1$ of Theorem~\ref{example}.
Write $H_{\rm in}$ for the initial direction called $H$ there.
With $C_H=\max(1,\n{H_{\rm in}}_{H^2})$, apply Theorem~\ref{finite} to
$H_{\rm in}/C_H$ with parameter $C_H\eps$. The impulse is quadratic,
so the two factors of $C_H$ cancel in the initial condition of
\eqref{disk}. The allowed remainder includes that of Theorem~\ref{example}. By
\eqref{goal}, choose
$\eps_0$ and then $\nu_0$ sufficiently small so the uniform errors
are below half the linear lower bound. This proves
Theorem~\ref{example} with its stated quantifiers.

\subsection{Which side of the pipe speeds up?}
There is a pressure-free calculation for the example in Theorem~\ref{example}. It
identifies a signed observable at any fixed positive slow time. Write
$I=j(r)(1+\cos\theta)$ for its unscaled impulse, where $j\ge0$ is smooth, nonzero
and supported in the interior annulus. Then
\[
 f_r=u_0(r)\cos\theta,\quad f_\theta=-(r u_0)'\sin\theta,\qquad
 u_0(r)=\int_r^1 j(t)t^{-2}\dd t .
\]
Indeed this field is solenoidal and vanishes near the wall. Its curl is
$-r^{-2}(r^3u_0')'\sin\theta=r^{-2}(rj)'\sin\theta$, precisely the curl of the
centrifugal force. The difference is a gradient on the disk.

Let $S_d(s)$ denote the radial Dirichlet heat semigroup on the unit ball in
$\R^d$. The coefficient of $\eps^2$ in $q_*$ is
\begin{equation}\label{positive}
 q^{(2)}(s,y)=2 y_1\int_0^s S_4(s-v)\left[
      \int_r^1 t\big(S_6(v)(j/r^3)\big)(t)\dd t\right](r)\dd v .
\end{equation}
To see this, the Stokes evolution from $f$ has the same polar form with radial
factor $u(s,r)$. The radial factor of the vector Laplacian is $u''+3u'/r$. The
pressure is harmonic of order one, so only a constant in $r$ enters the radial
evolution equation. Thus $-u'/r$ satisfies the radial heat equation in six
dimensions, with zero boundary value from both no-slip conditions and initial
value $j/r^3$. Regularity at zero follows from smoothness and the order-one
symmetry. Integrate back from the wall to get $u$. The scalar identity $\Delta(y_1
b(r))=y_1(b''+3b'/r)$ gives \eqref{positive}. Both heat kernels preserve strict
positivity in the interior at positive times. Therefore $y_1 q^{(2)}(s,y)>0$ off
the diameter $y_1=0$ for $s>0$ and $r<1$.

For example at any fixed $s>0$, taking $\eps$ sufficiently small depending on $s$
and then $\nu$ small, the actual signed first moment of the axial departure
satisfies
\[
 \int_D y_1(P_0u_3(s/\nu)-W)\dd y
 \ \ge\ \tfrac12\eps^2\int_D y_1 q^{(2)}(s,y)\dd y\ >0.
\]
Indeed \eqref{goal} and the linearization in \eqref{diskbds} give an
error $o_{\nu\to0}(\eps^2)+O(\eps^4)$ in this pairing. The sign
statement for the three-dimensional solution concerns the integral.

\section{Exact optimization with an initial mean}\label{exact}
We now return to the general ball \eqref{size}. An initial mean
crossflow can change the axial velocity by an amount linear in
$\delta_a/\nu$. The issue in Theorem~\ref{opt} is whether a small
fraction of the initial norm can be spent profitably on fluctuations.
For this question an asymptotic equivalence of suprema is insufficient.
We will compare the gain from the fluctuations with the loss caused
by reducing the size of the mean, uniformly even when that reduction
is arbitrarily small.

We prove Theorem~\ref{opt}. Use the Hilbert space of axially independent data
$F=(f,g)$ with the prescribed constraints, normed by $H^2(\mathcal O)$. For unit
$F$ and $0\le r\le c$ let
\[
 Y_\nu(r,F;s)=(\nu m_a(s),q_a(s)),\qquad
 (m_a(0),q_a(0))=(rf,\nu rg).
\]
In this section $r$ denotes amplitude. Write $\cM_\nu(r)$ for the supremum of
$\n{Y_\nu}_{L^2(\mathcal O)}$ over directions, times and amplitudes at most $r$.
It is attained for $r>0$ by compactness of the closed data ball in $Z$ from
Section~\ref{physical}, continuity in that topology, and uniform exponential
decay. The mean-only bounds above give uniformly for each $F,s$
\begin{equation}\label{diff}
 \n{Y_\nu(r,F;s)}_2\le C r,\quad
 \n{Y_\nu(r,F;s)-rL_\nu(F;s)}_2\le Cr^2,\quad
 \n{\partial_r Y_\nu(r,F;s)-L_\nu(F;s)}_2\le Cr,
\end{equation}
where $L_\nu$ is the linearized response. Choose a smooth compactly supported
transverse solenoidal $f$ with $y\cdot f\not\equiv0$ (take a perpendicular
gradient of a nonradial bump), normalize it, and take $g=0$. The scalar linear
response has derivative $2y\cdot f$ at $s=0$ and is independent of $\nu$. At some
fixed positive time it has strictly positive norm. By reducing $c$, this gives
$\cM_\nu(r)\ge k r$ with $k>0$ uniform.

In fact for $0\le r_1<r_2\le c$,
\begin{equation}\label{slope}
 \cM_\nu(r_2)^2-\cM_\nu(r_1)^2\ge k_1(r_2^2-r_1^2)
\end{equation}
for a fixed $k_1>0$. For $r_1>0$ take a maximizer at amplitude $r_*\le r_1$,
direction $F$ and time $s$. It has $r_*>0$, and $\n{L_\nu(F;s)}_2\ge k-Cc$ by
\eqref{diff}. Along this same direction and time,
$\partial_r\n{Y_\nu}^2=2r\n{L_\nu}^2+O(r^2)\ge2k_1 r$ up to $c$. Integrate from
$r_*$ to $r_2$. For $r_1=0$ use the lower bound. The argument also shows every
mean maximizer uses the full radius.

For any admissible full datum let $r_1=\delta_a/\nu$ and $x=\delta_n/\lambda$. By
orthogonality in physical $L^2$ and \eqref{comparison},
\begin{align*}
 \sup_t\n{u(t)-\Up}_2^2
 &\le \big(\cM_\nu(r_1)+C\nu^{-4/3}\lambda^2 x^2\big)^2+C\lambda^2 x^2\\
 &\le \cM_\nu(d)^2-k_1(d^2-r_1^2)+C'\nu^{5/12}x^2 .
\end{align*}
Here $\nu^{-4/3}\lambda^2\le\nu^{5/12}$, $d^2-r_1^2\ge x^2$ and the constants are
independent of $d$. For sufficiently small $\nu$ the inequality is strict relative
to $\cM_\nu(d)^2$ unless $x=0$ and $r_1=d$. This proves Theorem~\ref{opt}.

\paragraph{Minimal seeds.}
For each fixed sufficiently small target $a_*>0$, the least $H^2$ size producing
departure at least $a_*$ is exactly $\nu r_\nu$, where $\cM_\nu(r_\nu)=a_*$.
Indeed choose $a_*<kc$, use continuity and \eqref{slope}, and apply
Theorem~\ref{opt} with $\lambda=\nu$. Every minimizing seed is axially
independent. Moreover $r_\nu$ converges to the unique root of $\cM_0(r)=a_*$,
where $\cM_0$ is defined by the same disk problem with zero initial scalar and
only the scalar output. This follows from uniform convergence by the Lipschitz
bound on the mean-only map and \eqref{slope}. This result concerns small
prescribed targets. No assertion about larger targets or sustained turbulence
follows.

\section{Selection of the optimal seed and peak time}\label{selection}
The next conclusion uses a small interval calculation. All preceding results are
independent of that calculation.
\begin{theorem}\label{unique}
For sufficiently small positive $d,\nu$, the maximizing pair of data and time in
Theorem~\ref{opt} is unique modulo rotations about the pipe axis. The pair can be
chosen real analytic in $(d,\nu)$ near $(0,0)$ in the variables $(h_0/(d\nu),s=\nu
t)$. Its limiting datum is transverse with polar angular order one. Write $s_*$
for its limiting slow time and $K_*$ for the limit of $\cM_\nu(d)/d$. Then
\[
 0.04942<s_*<0.04943,\qquad
 0.00031266075<K_*<0.00031266077 .
\]
The norm here includes the zeroth, first and full second derivative tensors. In
particular $K_*$ multiplies the norm of the input to give a velocity norm in the
rescaled linear problem.
\end{theorem}

\subsection{Linearization and disk harmonics}
By Theorem~\ref{opt} we need only maximize $\n{Y_\nu(d,F;s)/d}_2^2$ on the unit
sphere. At $(d,\nu)=(0,0)$ the continuous extension sends $(f,g)$ to the scalar
\begin{equation}\label{linear}
 T_s f=2\int_0^s e^{-(s-t)\mathcal L}\big(y\cdot e^{-t\mathcal A} f\big)\,\dd t .
\end{equation}
The period factors in the data and output norms cancel. The scalar input $g$ and
the swirl of order zero are in the kernel. Polar components of distinct angular
orders are orthogonal in both norms by simultaneous rotations of arguments and
vector values.

For order $n\ge1$, write $f=-\nabla^\perp\psi$ so $y\cdot f=\partial_\theta\psi$,
with the convention of \eqref{Wd}. The stream function has clamped boundary
values. Put $a_i=j_{n,i}$ and $b_j=j_{n+1,j}$, the positive Bessel zeros in
increasing order. The Dirichlet scalar eigenvalues are $a_i^2$ and Stokes
eigenvalues $b_j^2$. Indeed the curl of the Stokes equation gives
$\Delta(\Delta+b^2)\psi=0$, so the regular clamped radial factor is
$J_n(br)-J_n(b)r^n$ with $b J_n'(b)=nJ_n(b)$, equivalent to $J_{n+1}(b)=0$.
Conversely curl-free residuals are gradients on the disk. Completeness follows by
the compact self-adjoint spectral theorem.

For a single order, with $\omega=\operatorname{curl} f$, we have
\begin{equation}\label{fullnorm}
 \n{D^2 f}_2^2=\n{\mathcal A f}_2^2+(n-1)\n{\omega}_{L^2(\partial D)}^2 .
\end{equation}
In fact scalar integration by parts on the unit disk with Dirichlet data gives
$\n{\Delta f}^2-\n{D^2f}^2=\int_{\partial D}|\partial_n f|^2$ componentwise (the
boundary tangential Hessian is the normal derivative). The normal component of
$\partial_n f$ vanishes by incompressibility and the tangential one equals the
vorticity up to sign. Since $\Delta f$ is the rotated gradient of $\omega$ up to
sign, its gradient projection is the rotated gradient of the harmonic extension of
$\omega|_{\partial D}$ with the same sign. The remaining stream function has zero
trace. The squared norm of the gradient part is $n\n{\omega}_{L^2(\partial D)}^2$
by integration by parts. Density or $H^2$ traces give \eqref{fullnorm}.

For $n\ge2$, since $\n{\psi}_2\le a_1^{-1}\n f_2$ and $b_1>a_1$, the norm in
\eqref{linear} is bounded by
\[
 \frac{2n}{a_1 b_1^2}\sup_{s\ge0}s e^{-a_1^2s}=\frac{2n}{e a_1^3 b_1^2}.
\]
It is below $0.00028$ for $n=2,3$ by $j_{2,1}>5.13$, $j_{3,1}>6.38$,
$j_{4,1}>7.58$. For $4\le n\le7$ use $a_1>7.58$ and $b_1>8.77$ by monotonicity
in order in the radial Rayleigh quotient and the bound on $j_{5,1}$.
For $n\ge8$ use $a_1\ge n$ by the angular energy and $b_1>8.77$.

For $n=1$ equality in \eqref{fullnorm} with just the first term makes the input
diagonal. With $x=20s$, $c_0=0.00031$, the matrix of $T_s/c_0$ in either real
phase, choosing signs, is
\begin{equation}\label{mat}
 B_{ij}(x)=\frac{4b_j}{c_0a_i(b_j^2-a_i^2)^2\sqrt{1+b_j^2+b_j^4}}\,
 \big(e^{-a_i^2x/20}-e^{-b_j^2x/20}\big).
\end{equation}
Indeed the $L^2$ matrix is \eqref{snapshot}. In the present
input norm each Stokes basis vector has the additional normalization
factor $(1+b_j^2+b_j^4)^{-1/2}$, by \eqref{fullnorm} and the
Stokes quadratic form. This gives \eqref{mat}.

\subsection{A simple peak with a gap}
Let $l=B_{11}$, $E=B-l e_1 e_1^T$. The interval checks below give
\begin{align}
 &\sup_{x\ge0}\n E_{\rm HS}<0.182,\quad \n{B(1)e_1}>1.006,\quad
 \sup_{x\notin[0.8,1.2],\,x\ge0}l(x)<0.984,\label{loc}\\
 & l>0.97,\qquad l''<-0.61,\qquad
 \n{B'}_{\rm HS}<0.28,\qquad \n{E''}_{\rm HS}<0.23
 \quad(0.8\le x\le1.2).\label{cur}
\end{align}
Outside this interval $\n{B}^2\le l^2+\n E_{\rm HS}^2<1.006^2$. Inside, the top
singular value $\sigma$ is simple in one phase since the second is at most
$0.182$. Use the self-adjoint dilation
$S=\left(\begin{smallmatrix}0&B\\B^T&0\end{smallmatrix}\right)$ and write
$S=lD+R$, where $D$ is the dilation of $e_1e_1^T$. For a unit top eigenvector $v$,
projection off the $+1$ eigenspace of $D$ has norm at most $0.182/0.97$ by the
eigenvalue equation. Hence $\langle Dv,v\rangle\ge1-2(0.182/0.97)^2$.
Differentiating the eigenvalue equation on the orthogonal complement, with gap at
least $0.788$, yields
\[
 \sigma''\le -0.61\big(1-2(0.182/0.97)^2\big)+0.23+2(0.28)^2/0.788<-0.13 .
\]
This proves a unique nondegenerate maximizing time. The two real phases give
exactly a circle of maximizers under rotation.

\paragraph{Infinite tails and reproducible checks.}
The supplementary program \texttt{checks/certify.py} uses Arb intervals via
Python-FLINT 0.9.0, 192 bits. All comparisons are interval decisions. The printed
decimal diagnostics do not enter the proof. The transformed Bessel solution $\sqrt
t J_n(t)$ has equation with potential $1-(n^2-1/4)t^{-2}<1$, so successive zeros,
including the first measured from zero, are spaced by at least $\pi$ by the
interval Poincar\'e inequality. The script brackets zeros by opposite signs on
successive intervals of length $3.14$, then bisects 70 times. For orders $3,4,5$
it checks positivity also at $6.28$ to exclude an earlier root. All positive zeros
are simple by ODE uniqueness.

Truncate to $N=24$ rows and columns. The Hilbert--Schmidt norm omitted, uniformly
in time, is at most
\begin{equation}\label{tail}
 \tau_N=\frac{2}{c_0}\left(\frac{1}{3\cdot3^4\sqrt{7N^7}}+
 \frac{\sqrt{5^{-4}+1/(9\cdot5^3)}}{(3(N+1))^3}\right)<0.001.
\end{equation}
Indeed column $j$ has norm at most $2/(c_0 a_1 b_j^4)$ by integrating the Stokes
exponential in \eqref{linear}. Its projection above row $N$ has norm at most
$2/(c_0 a_{N+1}^3 b_j^2)$ by Poincar\'e on the projected stream function and
integration of the heat exponential. Sum squares using $a_i>3i$, $b_j>5+3(j-1)$
and the integral test. For derivatives write each entry as a signed constant times
$x\int_0^1 e^{-x\gamma(t)}\dd t$ where $\gamma$ interpolates $a_i^2/20$ and
$b_j^2/20$. Comparing with the absolute value of the entry at $x/2$, the
derivative ratios are bounded by $3$ and $13$ for $x\ge0.8$ using
$2|1-y|e^{-y/2}/x$ and $2|y^2-2y|e^{-y/2}/x^2$ for $y\ge0$.
For instance $|1-y|e^{-y/2}\le1$ by differentiation, and
$|y^2-2y|e^{-y/2}\le16/e^2+4/e<4$. This gives the tail bounds used in \eqref{cur}
and also justifies termwise differentiation.

For \eqref{loc} each absolute entry achieves its maximum at $\log(v/u)/(v-u)$ with
$u=a_i^2/20,v=b_j^2/20$. Sum the squared individual maxima except $(1,1)$, take
the square root and add \eqref{tail}. The leading entry has its maximum in the
stated interval, so its endpoint values suffice for localization and its lower
bound. For \eqref{cur} the script encloses derivatives on 200 adjacent closed
intervals of length $0.002$.

\paragraph{Refined value.}
At $x_0=0.988493$ split the omitted block into pairs with one index at most $12$
and the rest. In the first set the smaller frequency is at most $0.54$ times the
larger by the checked zeros. Thus each absolute entry is bounded by $8/(c_0
a_i^5b_j)$ if $i>N$, or $8/(c_0 a_i b_j^5)$ if $j>N$. For the other pairs compare
the integral at $x_0/2$ as above. The total omitted norm is bounded by
\[
 \frac8{c_0}\sqrt{\frac4{81\cdot3^{10}N^9}}
 +2e^{-x_0(3\cdot13)^2/40}\tau_N <0.000015
\]
using $\sum j^{-2}<2$. For instance, for $i>N$ and $j\le12$
sum $a_i^{-10}b_j^{-2}$ using the integral test for the first
factor and $b_j>3j$ for the second. Interchange the indices for
the other block. Six iterations, each applying the matrix and then its transpose
with normalization after each multiplication, start from $e_1$
and give left and right unit vectors. Concatenate and divide by $\sqrt2$, padding
by zeros, to obtain $z$. The script checks
\[
 1.00858308<q=\langle Sz,z\rangle<1.00858310,\quad
 |\langle S'z,z\rangle|<10^{-6},\quad
 \n{(S-q)z}<0.0000151
\]
where the last bound includes the tail. By the spectral theorem
$0\le\sigma-q\le\n{(S-q)z}^2/(q-0.182)$
(apply $(\sigma-S)(S-0.182 I)\le0$), and the sine of the angle to the top
eigenspace is at most $\n{(S-q)z}/(q-0.182)$. Thus $|\sigma'(x_0)|<0.000012$ by
the trace norm of the difference of the two rank-one projections, twice the sine.
The peak lies within $0.000012/0.13$ of $x_0$ and gains at most
$0.000012^2/(2\cdot0.13)$ over $\sigma(x_0)$. Dividing time by $20$ and
multiplying gain by $c_0$ proves the numerical enclosures.

\subsection{Persistence of the optimizer}
Here we give the argument transferring simplicity to the nonlinear problem. Let
$F_*$ be a limiting unit maximizer and $F_\perp$ its quarter turn. Intersect the
unit sphere with $\langle F,F_\perp\rangle_{H^2}=0$, $\langle
F,F_*\rangle_{H^2}>0$. Every orbit sufficiently close to the limiting orbit meets
this slice exactly once since projection onto the limiting two-plane intertwines
rotations with the ordinary order-one action.

On the slice the Hessian in the data of the limiting squared response at $s_*$ is
strictly negative with a bounded inverse on the tangent space. In fact it is
$2(T_{s_*}^*T_{s_*}-K_*^2 I)$ there, extending the map by zero on scalar input.
The spectral gap follows from the other angular bounds and simplicity in one
phase. The implicit function theorem therefore eliminates the data variable
locally for nearby times. The reduced function at zero parameters is exactly
$c_0^2\sigma(20s)^2$, since its simple radial singular vector varies continuously
and can be put in the slice. Its second derivative is negative at the maximum.
Equivalently the full Hessian on the slice times the time line is invertible by
its Schur complement.

For clarity the joint analytic dependence required here holds in the $H^2$ input
topology. On the normalized interval $0\le t\le1$ write the mild equations for
\eqref{mean} at time $st$, with semigroups $e^{-stL}$ and Duhamel kernels $s
e^{-s(t-u)L}$. For complex $s$ near $s_*>0$ the same spectral estimates give an
integrable bound $C(t-u)^{-\alpha}$ into the fractional domains, uniformly on a
complex neighborhood. Holomorphic dependence follows by the spectral theorem and
dominated integration (for the initial term use $H^2$ input). The contraction
argument in $C([0,1];Z)$ thus gives analytic dependence on time parameter and
data. Division by $d$ is removable since the response at $d=0$ vanishes
identically. The real squared norm and its gradient in local Hilbert sphere
coordinates are real analytic. The implicit function theorem yields a unique
nearby critical pair on the slice.

Finally all maximizers lie in this neighborhood modulo rotations for small
$d,\nu$. The normalized responses converge uniformly on the full sphere and all
times to \eqref{linear} with error $O(d+\nu)$ by \eqref{diff} and the linear
scalar initial term. Thus maximizing times approach $s_*$ by \eqref{loc}, strict
concavity, and the gap for other orders. The limiting operator is norm continuous
there by the semigroup argument. Its spectral gap forces the projections of the
unit maximizers onto the limiting two-plane to have norm tending to one. Rotating
into the slice proves the claim and completes Theorem~\ref{unique}. In particular
the angular order assertion is about the limiting seed only. The nonlinear branch
need not be a single harmonic.

\paragraph{An explicit approximation to the limiting seed.}
Choose the phase so the stream function has angular factor $\sin\theta$. In
full-period norm an orthonormal input basis is the transverse velocity generated
by
\[
 \psi_j=\frac{\sqrt2\sin\theta}{\sqrt{\pi L_z}\, b_j J_1(b_j)\sqrt{1+b_j^2+b_j^4}}
 \big(J_1(b_jr)-J_1(b_j)r\big).
\]
The signed denominator $J_1(b_j)$ gives the column signs in \eqref{mat}. The
limiting unit datum in this phase, with overall sign chosen by the first
coefficient, differs in $H^2$ by less than $0.0002$ from the transverse field with
stream function $\sum_{j=1}^8 c_j\psi_j$ and zero axial component, where
\[
 10^8(c_1,\ldots,c_8)=(99854423,5306969,924433,254711,92628,40213,19742,10613).
\]
Indeed the test vector's residual with scalar $q$ at the true peak is below
$0.0000151+0.28(0.000012/0.13)$. Divide by $0.82$ to bound the sine as before.
Multiplying by two bounds the error in the right unit vector, including the
$\sqrt2$ for extracting one component of the dilation. The remaining rounding and
truncation error is below $0.00008$ by the certificate.

\paragraph{Symmetry and the size of the correction.}
The optimized squared gain divided by $d^2$ and the optimal slow time extend
analytically near zero and are even in both variables separately. Changing the
sign of $d$ can be offset by replacing $F$ by $-F$. Changing the sign of the
formal parameter $\nu$ in the disk optimization can be offset by replacing $(f,g)$
by $(f,-g)$, with only the horizontal output sign reversed. These are symmetries
of the full optimization sphere, and the local branch gives its optimum for either
sign by the same compactness argument. Hence
\[
 \cM_\nu(d)=d\big(K_*+O(d^2+\nu^2)\big),\qquad
 \nu t_{\mathrm{peak}}=s_*+O(d^2+\nu^2).
\]
This concerns the joint small-radius and small-viscosity limit. At a fixed small
target the radius in the minimal-seed result instead satisfies
$r_\nu=r_0+O(\nu^2)$ by \eqref{slope} and evenness in $\nu$.

\section{Concluding remarks}\label{concluding}
The initial mean and the mean generated by fluctuations give different
optimization problems. For an unrestricted ball of size $d\nu$, even a
small diversion of the initial norm into fluctuations reduces the
maximal response. When the initial mean is zero, the first significant
mean response is quadratic and its leading constant is determined by
the outgoing azimuthal amplitudes. The single-time criterion shows
that a nonradial limiting intensity cannot be hidden by observing at
a different positive slow time.

The uniform stability and comparison estimates close at
$c\nu^{7/8}$ without a logarithmic loss. A separate construction on
annular subspaces reaches $c\nu^{2/3}$, where the mean retains its
nonlinear transport. Its constants use fixed tangential spectra and
separation of the support from the axis and wall. The construction
therefore leaves the sharp exponent for general zero-mean
$H^2$ data in the interval $[2/3,7/8]$. The departure considered throughout is a transient
velocity difference from a fixed profile.

\section*{Supplementary material}
The interval certificate in \texttt{checks/certify.py} accompanies
Section~\ref{selection}. The three other scripts in \texttt{checks/}
test differential identities, selected radial weight comparisons
and exponent calculations.
They are independent of the proof of the partial differential
equation estimates. No experimental data are used.

\section*{Contribution and use of AI}
Wentao Meng is the human contributor. OpenAI Codex was used extensively
for mathematical reasoning, computational checks and preparation of
the manuscript. The text is primarily AI-generated. No independent
peer review or formal verification is claimed.


\begin{thebibliography}{CMWZ}
\bibitem[BGIY]{BGIY}
D. Bian, E. Grenier, G. Iooss and Z. Yang,
\emph{On the turbulence threshold for Couette and Poiseuille flows},
\href{https://arxiv.org/abs/2612.46018v1}{arXiv:2612.46018v1} (2026).

\bibitem[CMWZ]{CMWZ}
Q. Chen, N. Masmoudi, D. Wei and Z. Zhang,
\emph{Transition threshold conjecture for the pipe Poiseuille flow},
\href{https://arxiv.org/abs/2612.46348v1}{arXiv:2612.46348v1} (2026).

\bibitem[CWZ]{CWZ}
Q. Chen, D. Wei and Z. Zhang,
\emph{Linear stability of pipe Poiseuille flow at high Reynolds number regime},
\href{https://doi.org/10.1002/cpa.22054}{Comm. Pure Appl. Math. \textbf{76} (2023), 1868--1964}.

\bibitem[DLMF]{DLMF}
F. W. J. Olver et al., eds.,
\emph{NIST Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/10.21}{Chapter 10, Section 10.21, Zeros}.

\bibitem[G]{Goel}
D. Goel,
\emph{Laminar 3D periodic pipe flow resists turbulence below a power-law
threshold at high Reynolds number},
\href{https://hexagonmath.org/2612.09807v1}{Hexagon 2612.09807v1} (2026).

\bibitem[PWK]{PWK}
C. C. T. Pringle, A. P. Willis and R. R. Kerswell,
\emph{Fully localised nonlinear energy growth optimals in pipe flow},
\href{https://doi.org/10.1063/1.4922183}{Phys. Fluids \textbf{27} (2015), 064102}.

\bibitem[SH]{SH}
P. J. Schmid and D. S. Henningson,
\emph{Optimal energy density growth in Hagen--Poiseuille flow},
\href{https://doi.org/10.1017/S0022112094002739}{J. Fluid Mech. \textbf{277} (1994), 197--225}.
\end{thebibliography}
\end{document}